\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=22mm,top=20mm,bottom=21mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{165267}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Full BSD for cubic and quartic twists ordered by conductor},
pdfauthor={Yilin Liu},pdfkeywords={Birch and Swinnerton-Dyer conjecture, cubic twists, quartic twists, Selmer groups, Cassels-Tate pairing, sums of rational cubes}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Sha}{\operatorname{Sha}}\newcommand{\Sel}{\operatorname{Sel}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\one}{\mathbf 1}\newcommand{\im}{\operatorname{im}}

\DeclareMathOperator{\coker}{coker}
\allowdisplaybreaks[1]
\title{Full BSD for cubic and quartic twists\\ordered by conductor}
\author{Yilin Liu}
\date{26 December 2026}
\makeatletter
\def\@maketitle{\begin{center}\vspace*{-.65em}%
  {\LARGE\@title\par}\vskip .48em
  {\large\@author\par}\vskip .15em
  {\small\@date\par}\end{center}\vspace{-.55em}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
We prove the full Birch--Swinnerton-Dyer formula for almost
all cubic and quartic twists ordered by conductor. Ranks zero and
one each have density one half. We bound the higher ranks and give
the joint law of the primary Tate--Shafarevich groups of each
isogenous pair, including the pairings and isogenies. We also give
weighted rank bounds for quadratic twists of curves without a
rational cyclic four-isogeny. The positive integers $n$ for which
both $n$ and $n^2$ are sums of two positive rational cubes have
density $9/26$. We determine the density of every finite pattern
and construct long runs of simultaneous representations.
\end{abstract}

\section{The result}
For $d\in\Z\setminus\{0\}$ fixed, consider
\[
       C_{d,n}:y^2=x^3+dn^2,\qquad
       G_D:y^2=x^3-Dx.
\]
Here $n$ ranges over positive cube-free integers, and $D$ over
signed nonzero fourth-power-free integers. These representatives
count each rational isomorphism class once in its family.
Write $r$ for the rank, $w$ for the global root number, and
$r_0=(1-w)/2$.

\begin{theorem}\label{main}
Count curves of conductor at most $X$ in either family.
Then
\[
 \PP\{r=r_0\text{ and full BSD holds}\}\longrightarrow1,\qquad
 \PP(r=0),\ \PP(r=1)\longrightarrow\tfrac12 .
\]
This holds after prescribing attainable local twist classes at
finitely many places, including the real sign. Moreover
$\E e^{t r}\to(1+e^t)/2$ for every real $t$. For each fixed integer
$k\ge2$ and $L=\log\log X$,
\begin{equation}\label{rate}
          \PP(r\ge k)\le L^{-\rho\binom k2+o(1)} .
\end{equation}
In conductor and integer order take $\rho=1/4$ for
quartics and $\rho=(\log_2 3)/5$ for cubics. If $d,-3d$ are
both nonsquares, the cubic bound improves to $\exp(-c_k L/\log L)$.
For cubics the integer order uses $n=m$ or $m^2$ with $1\le m\le X$,
retaining multiplicities. For quartics it uses $0<|D|\le X$
fourth-power-free. In either order the absolute probability
of the event $r\ne r_0$ or failure of full BSD, intersected with
the positive or negative sign, is at most
$L^{-\rho+o(1)}$ or $L^{-3\rho+o(1)}$, respectively.
\end{theorem}

Here full BSD includes equality of algebraic and analytic ranks,
finiteness of $\Sha$, and the identity with N\'eron period
over all real components
\[
 \frac{L^{(r)}(E,1)}{r!}=
 \frac{\Omega_E\operatorname{Reg}_E\,\#\Sha(E/\Q)
                  \prod_p c_p(E)}{(\#E(\Q)_{\rm tors})^2}.
\]
OpenAI's rank and finiteness theorems \cite{Dec} give
$(-1)^r=w$ and identify each $p^\infty$-Selmer corank with $r$.
The low-corank theorem \cite{Low} gives the formula for $r\le1$.
It remains to bound $\PP(r\ge2)$.

For the Fermat cubic, work of Alp\"oge, Bhargava and Shnidman
\cite{ABS} and Koymans and Smith \cite{KS} gives positive
proportions in integer order. Koymans \cite[slide 14]{Bonn}
announced the density-one rank bound in that order in joint
work with Smith. Theorem~\ref{T:cubes} gives the joint table
for $n,n^2$, and Theorem~\ref{T:words} treats arbitrary patterns.
Corollary~\ref{C:runs} gives runs of length
$(1-o(1))\log X/\log\log X$, even with either power chosen
independently at each position.

\paragraph{Proof strategy.}
Rational points give kernel vectors of a single matrix on the
Tate module. We vary primes that affect only its Galois action
when such primes exist. Otherwise we hold one face of a cube
fixed to isolate the highest differences. A triangular count
bounds the rank. Appendix~\ref{sec:exact} identifies the same
kernel at each finite depth, giving the joint law
(Theorem~\ref{T:joint}) and sharp tails for large elementary
divisors (Corollary~\ref{C:deepmass}).
\section{A triangular count of columns}\label{sec:columns}
Let $X=X^0\supset X^1\supset X^2=pX$ be a free $\Z_p$-lattice
of rank $b$ with a two-step filtration, extended by
$X^{i+2}=pX^i$. Use the dual lattice $Y$ with
$Y^1=p(X^1)^*$ inside $Y=Y^0=X^*$. In an adapted basis a vector
of weight $a=0,1$ thus pairs with a row of weight $1-a$.
A map has order at least $d$ if it sends each $X^i$ into
$Y^{i+d}$. For arbitrary filtered source and target, an entry
$t$ from weight $a$ to weight $a'$ has order $2v_p(t)+a'-a$.

Let $M:X\to Y$ be random of order at least one. Fix $s\ge1$ and
$1\le k\le b$, the bound being trivial if $k>b$. In every
ordered adapted basis $x_i$ of weights $a_i$ assume every
nontrivial additive character of
\begin{equation}\label{eq:columns}
 \big(p^{-\max(a_i,a_j)}x_j^tMx_i\bmod p^s\big)_{1\le i\le k,\ i<j\le b}
\end{equation}
has mean of modulus at most $\eta$. The indicated powers remove
exactly the forced divisibility.

\begin{lemma}\label{lem:columns}
Put $c_p=\prod_{j\ge1}(1-p^{-j})$. Let $H_a$ be the image of
$\{x\in X^a:Mx\in Y^{a+2s+1}\}$ in $X^a/X^{a+1}$. Then
\[
 \PP(\dim_{\Q_p}\ker M\ge k)\le
 \PP(\dim H_0+\dim H_1\ge k)\le
 (k+1)c_p^{-2}\big(p^{-s\binom k2}+p^{skb}\eta\big).
\]
With only one weight the prefactor is $c_p^{-1}$. In particular
ordinary matrices use weight zero and $H_0$ consists of first
digits liftable to the kernel modulo $p^s$.
\end{lemma}
\begin{proof}
The first inequality follows by intersecting the rational kernel
with the filtered lattice. For the second fix $k_0+k_1=k$ and
take a source with $k_a$ columns of weight $a$. Count maps
of order at least zero modulo order $2s$, injective on both
graded pieces, whose composite with $M$ has order at least $2s+1$.
There are at most $p^{skb}$ candidates since each entry has
$s$ digits. Complete the columns of any lift to an adapted basis.
For their survival it is necessary that \eqref{eq:columns}
vanish, at cost at most $p^{-s(kb-\binom{k+1}2)}+\eta$ by
Fourier inversion.

If $\dim H_a\ge k_a$ for both grades, there is such a map.
It has a filtered left inverse, so precomposition by filtered
automorphisms gives at least $c_p^2p^{sk^2}$ distinct choices.
Indeed only the two graded diagonal blocks must be invertible.
Divide and sum over the splits, omitting empty blocks.
\end{proof}

\paragraph{Elimination.}
For a filtered comparison map write $\Delta=D+Z$ in bases
lifting splittings of the two graded maps. Here $D$ identifies
matched coordinates and vanishes elsewhere, so $Z$ has order
at least one. With $G$ the partial inverse of $D$, inclusion
$\iota$ of unmatched columns and projection $\mathrm{pr}$
to unmatched rows, put
\begin{equation}\label{eq:elim}
       F=\mathrm{pr}\,Z(1+GZ)^{-1}\iota
          =\mathrm{pr}\,Z\sum_{\nu\ge0}(-GZ)^\nu\iota .
\end{equation}
The series converges by order. A solution with unmatched
part $x$ must be $(1+GZ)^{-1}\iota x$, leaving just $Fx=0$.
This works rationally and modulo every filtration step.

The residual maps have kernels $K_a$ and cokernels
$K_{1-a}^*$, $a=0,1$. If just $K_a$ survives then $F$ has
input weight $a$ and output weight $1-a$, so $M=p^{-a}F$
is integral. Use Lemma~\ref{lem:columns} in both cases
except in the presence of rational three-torsion, where one
more application of \eqref{eq:elim} reduces its size.

\section{A uniform estimate on prime supports}\label{sec:support}
Fix a finite set $S_0$ containing infinity, two, three and the
coefficient primes. Fix the sign and exponents there.
Draw a squarefree $u\le T$ prime to $S_0$ with weight
$z^{\omega(u)}$, $z>0$ fixed and $\omega$ the number of prime
divisors. Assign exponents from $\{1,2\}$ or $\{1,2,3\}$ to
its primes in increasing order. The string may have any law
depending only on its length.

\begin{theorem}\label{unif}
Use this measure with $L=\log\log T$, or either integer
ordering of Theorem~\ref{main} with $L=\log\log X$.
For any integer $k\ge2$ put $Q=\log L$, $R=k Q^2$.
Choose $(p,B,\lambda)$ from the following table.
\[
\begin{array}{lccc}
\toprule
 &p&B&\lambda\\\midrule
\text{Cubic, both characters nontrivial}&3&\sqrt L R&4\\
\text{Cubic, rational three-torsion up to isogeny}&3&R&5\\
\text{Quartic, arbitrary strings}&2&\sqrt L R&3\\
\text{Quartic, positive proportion of twos}&2&\sqrt L R&2\\
\text{Quartic, integer order}&2&R^2&4\\
\text{Quartic, signed squares in the support measure}&2&R&2\\\bottomrule
\end{array}
\]
Uniformly whenever the displayed $s$ is positive,
\begin{equation}\label{uniform}
 \boxed{\quad
 s=\left\lfloor\frac1\lambda\log_2\frac{L}{BRQ^8}\right\rfloor,
 \qquad \PP(r\ge k)\ll (k+1)p^{-s\binom k2}.\quad}
\end{equation}
In the first row we may also use the largest positive depth
$s_*$ satisfying
\begin{equation}\label{eq:strong}
       s_* Q\le cL,\qquad k^2s_*\le cL
\end{equation}
for a sufficiently small constant $c>0$, whenever it exists.
\end{theorem}

In particular the fixed-$k$ exponents hold uniformly with an
$o(1)$ loss in the exponent per pair for $k=L^{o(1)}$.
For $k\le L^{\theta-\epsilon}$ the bound is
$\exp(-\Omega_\epsilon(k^2\log L))$, where $\theta$ is
$1/2,1/2,1/4,1/4,1/3,1/2$ in the six rows, using \eqref{eq:strong} in the first.
The fourth row includes independent identically distributed
exponents with positive mass at two by concentration. For
fixed $k$ the third row gives exponent $1/6$ per pair, the
last $1/2$ for the intersection with $D\in\pm\Q^{\times2}$.
In \eqref{uniform}, $s\ge1$ implies $R^2\ll L/Q^8$ and $B=o(L/Q^4)$.
Throughout the proof a negligible probability is $O(\exp(-cR^2))$
for some constant $c>0$. This is absorbed in \eqref{uniform}
since $R^2=k^2 Q^4$ and $s=O(Q)$. Constants can depend on
the fixed family, $S_0,z$.

\paragraph{Prime intervals.}
Write $Y=\exp(\exp(Q^2))$ and take $S$ to be $S_0$ together
with the prime divisors through $Y$. With negligible loss
\[
        |S|\ll R^2,\qquad
        \omega(u)=zL+O(\sqrt L R).
\]
Indeed the total mass $W_z(T)$ is asymptotic to a positive
constant times $T(\log T)^{z-1}$ by Wirsing's theorem, or
Selberg--Delange after extracting $\zeta(s)^z$. For squarefree
multiplicative weights $0\le f(p)\le 2z$ one has
\[
 \sum_{a\le T} f(a)\ll_z
       \frac{T}{\log T}\prod_{p\le T}(1+f(p)/p).
\]
Split at $\sqrt T$, and in the upper part sum $f(a)\log a$
over prime divisors using $\sum_{p\le t}\log p\ll t$.
Doubling the weights below $Y$ costs $\exp(O_z(Q^2))$.
For the second estimate replace $z$ by $z\exp(\pm c R/\sqrt L)$
and use the exponential moment bound.

Partition primes above $Y$ into intervals of ratio
$1+(\log T)^{-4}$. A repeated interval or a box meeting the
cutoff has negligible cost. For detail, bound the weight by
the number of ordered factorizations into $j=\lceil z\rceil$
factors. The mass of multiples of $pp'$ for distinct primes
is $\ll T(\log T)^{j-1}/(pp')$. Summing the reciprocals in a
single interval costs $O((\log T)^{-4}+1/Y)$ for each first
prime. At the boundary the relative width is $O(L(\log T)^{-4})$.
Choose a largest factor and fix the others. The product of
those others is $O(T^{1-1/j})$, absorbing the endpoint error.
Division by $W_z(T)$ costs at most $(\log T)^{j-z}$ beyond
these width estimates.

Fix the small part, intervals and exponent string.
The large primes are now independent and uniform in their
intervals, called slots. By the prime number theorem in fixed
progressions their residues are jointly uniform with error
smaller than every power of $1/\log T$. Counts for fixed
positive proportions concentrate within $O(\sqrt L R)$ by
the exponential bound. For quartics write $P,J$ for slots
of odd and even exponent, moving primes from $P$ in the main
proof and from $J$ in Appendix~\ref{sec:qeven}.
Appendix~\ref{sec:qsquare} treats signed squares.

\paragraph{Choice of pool for quartics.}
For nonsquare parameters write $j=|J|$. The effective
number $M_*$ of slots and dimension bound $B_{\rm eff}$ used
in the cancellation estimate are determined as follows.
Put $A=R^2Q^8$. When a positive proportion of exponents
are two, use the even pool, $M_*=L$, $B_{\rm eff}=\sqrt L R$.
In the general support law let $u=(LA)^{1/3}$.
For $j<\min(1,z/4)u^2$ use the odd pool, $M_*=L$,
$B_{\rm eff}=uR$. Otherwise use the even pool, $M_*=j$,
$B_{\rm eff}=\sqrt j R$. Indeed $A<\sqrt L$ and $j$ differs from
the full number of twos by $O(R^2)$. In each case the
pool has size $\gg M_*$ and $b=O(B_{\rm eff})$ by
Section~\ref{sec:Qshortres}. Put $\nu=4,2$ for the odd
and even pool respectively. Then
$2^{\nu s}\ll M_*/(B_{\rm eff} RQ^8)$.
For general strings this follows from
$2^{4s}\le L/(uA)$ and $2^{2s}\le u/A$.
In all other applications use $M_*=L$, $B_{\rm eff}=B$ and
$\nu=\lambda$.
\paragraph{Integer parameters.}
Write $m$ or $|D|$ as $Fw$ with $F$ powerful, $w$ squarefree
and $(w,F)=1$. Losing $O(Y^{-1})$ by summing $p^{-2}$, all
primes of $F$ are small. Keep $F\le\sqrt X$ and $\omega(F)\le R^2$
by convergence of $\sum_F2^{\omega(F)}F^{-2/3}$.
Use weight one through $X/F$ with unchanged $Y$ since
$\log\log(X/F)=L+O(1)$. Discard bad boxes at unrestricted
cost, impose coprimality on the small part and sum the errors
weighted by $X/F$. Large exponents are one, or two for $m^2$,
reducing small cubic exponents modulo three. Thus for quartics
$J=\varnothing$ and $|S|=O(R^2)$ including primes of $F$,
giving $|\tau|,b\ll R^2$ in Section~\ref{sec:Qshortres}.

\subsection{The independent entries of the prime table}\label{sec:edges}

Use disjoint prime intervals above $Y\ge\exp(\exp((\log L)^2))$, with
upper endpoints $H_i\le 2T$, where $L=\log\log T$. One may first
fix any group of primes, then partition the remaining slots by
individual data with $\exp(O(L^2))$ possible strings. Their
prime sets $X_i$ may be assumed to satisfy
$|X_i|\ge H_i\exp(-L^3)$.
Indeed each original interval has $\ge H_i\exp(-O(L))$ primes by
the prime number theorem with its classical error. A deficient
slot costs $\exp(-L^3+O(L))$ before summing over the strings and
$O(L)$ slots. This argument can be repeated for different partitions,
bounding each exceptional probability in the original measure.

In the quartic case the entry on $i,j$ is one Legendre bit,
the reverse bit being fixed by reciprocity. In the cubic case put
$F=\Q(\zeta_3,\sqrt d)$, $\Gamma=\operatorname{Gal}(F/\Q)$,
$\sigma_i=\operatorname{Frob}_{q_i}\in\Gamma$ and
$\omega=\chi_{-3}$. For every character $\chi$ of $\Gamma$ write
$\chi^*=\omega\chi$ and $M_\chi=\F_3(\chi)$. Use the elementary
classes $r_q^\chi$ and individual data specified below, with
inertia normalized by $\kappa(q)$, the cubic Kummer class.
For one orientation of each unordered pair take precisely
\begin{equation}\label{eq:edges}
 E_{ij}^{\chi}=r_{q_j}^{\chi}(\operatorname{Frob}_{q_i})
 \quad\text{for}\quad \chi(\sigma_i)=\chi^*(\sigma_j)=1 .
\end{equation}
This includes the trivial character when eligible. The reverse
coordinate $E_{ji}^{\chi^*}$ equals $E_{ij}^{\chi}$ up to a fixed
additive constant. Indeed in the reciprocity sum for
$r_{q_i}^{\chi^*}\cup r_{q_j}^{\chi}$ the terms at $i,j$ are the
two evaluations with opposite signs, by the unramified character
pairing with a uniformizer. The other terms are fixed by the
individual data.

\begin{lemma}\label{lem:edges}
In a retained product of prime sets the entries in one orientation
are independent uniform field elements up to relative error
$O(Y^{-c})$ on every atom, for some fixed $c>0$. The assertion
holds for any simple graph on $V$ copies of the
slots with $V^2=o(\log Y)$, each edge joining different slots. Copies within a slot
may be required to be distinct.
\end{lemma}

\begin{proof}
We use the following consequence of effective Chebotarev
\cite{LO,ERH} throughout. For extensions of bounded degree
and log discriminant $O(\log T)$ a bounded class function of
mean zero has sum $O(\sqrt H(\log T)^C)$ on unramified prime
ideals of norm at most $H\le2T$. This applies to the
bounded-degree extensions below ramified only at $S_0$ and
a bounded number of primes through $2T$, by the local different
bound.

For a nonzero edge frequency sum with arbitrary separate
weights of modulus at most one. In the cubic case set
$F_0=F^{\langle\sigma_i\rangle}$. At each choice $q$ of
slot $j$ the frequency gives a character
$\lambda_q=\sum_\chi a_\chi r_q^\chi$ on $G_{F_0}$, since
$\chi(\sigma_i)=1$. The edge tests this character on the
degree-one prime of $F_0$ below the chosen lift of $q_i$.
For $q\ne q'$ the difference $\lambda_q-\lambda_{q'}$
is nonzero even on $G_F$. On the $\Gamma$-conjugates of the
chosen inertia at $q$ its values are the nontrivial linear
combination $\sum_\chi a_\chi\chi(\gamma)$ of distinct
characters. The Legendre case is identical with $F_0=\Q$
and quadratic characters.

Apply Cauchy--Schwarz in $i$ and extend the second moment to
all prime ideals through $H_i$ in $F_0$ before expanding.
The diagonal is bounded trivially and the other terms by
Chebotarev. Thus the squared normalized mean is
\[
  \ll\frac{H_i}{|X_i||X_j|}+
             \frac{\sqrt{H_i}(\log T)^C}{|X_i|}
  \ll Y^{-c_0}
\]
for a fixed $c_0>0$. At ramified primes extend the respective
summands by zero.

Expand the edge indicators in characters. In a nonconstant term
keep one edge of nonzero frequency and freeze all other vertices.
Simplicity leaves separate weights on the two endpoints.
The saving absorbs the reciprocal of any atom probability,
since there are $\exp(O(V^2))$ atoms. Collisions
within one slot cost at most $O(V^2\exp(L^3)/Y)$
before conditioning.
\end{proof}

\subsection{A direct trilinear estimate}\label{sec:directtri}
We give the argument for the special R\'edei symbols needed
here, in the notation of \cite[Section 2]{KS}.
Take $p=3$ and $F$ as above, or $p=2$ and $F=\Q$,
$\Gamma=1$, $\omega=1$. Use three character lines over $\F_p$
whose characters multiply to $\omega$, identifying their tensor
product with $\mu_p$. For cocycles $a,b,d$ take a set of places
$\Sigma$ containing $S_0$ and their ramification at which at
least two inputs are locally zero at every place. Choose
$dc_{ab}=a\cup b$ with the primitive unramified outside
$\Sigma$. Indeed the cup is locally zero everywhere, hence
globally zero by restriction to $F$, Brauer injectivity and
corestriction. Outside $\Sigma$ any extra inertia of the
primitive is central over $F$, and can be removed by a character
line section as in Section~\ref{par:conedata}, or by a quadratic
character for $p=2$. More explicitly its value on inertia is
equivariant for the local group since both inputs are
unramified, so the required section is eligible.

In additive notation use
\begin{equation}\label{eq:directsymbol}
   [a,b,d]_p=[F:\Q]^{-1}\sum_{w\mid\Sigma}
        \operatorname{inv}_w(c_{ab}\cup d),
\end{equation}
identifying $1/p$ with $1$ and restricting to $F$, where the inputs are homomorphisms and
$c_{ab}$ is locally a homomorphism at the indicated places.
For $p=2$ write $[a,b,d]=(-1)^{[a,b,d]_2}$.
Reciprocity gives choice independence and hence additivity
on a common admissible set. The symbol changes by the sign
of a permutation. Indeed $c_{ab}\cup d+a\cup c_{bd}$ is
a global cocycle. Sum its local invariants and use skew
commutativity for the second term to cycle the inputs.
Interchanging $a,b$ changes the sign since
$d(a\cdot b)=-a\cup b-b\cup a$ and the pointwise product
vanishes locally over $F$ at the indicated places.

\begin{lemma}\label{lem:directtri}
Let a phase of modulus one be defined on the fixed table in
three varying primes $x,y,z$, with all others frozen.
Suppose that whenever all eight tables hold, its mixed ratio
over two choices per prime is the exponential of a fixed
nonzero linear combination of the symbols
\eqref{eq:directsymbol} on the three differences of sections.
Use distinct ordered triples of eligible character lines,
each section scaled by a fixed unit. At two use prime squareclasses.
Assume the differences are locally zero at $S_0$ and at
the other pairs. Then the mean, extended by zero off the table,
is $O(Y^{-c})$, also with separate bounded weights on $z$ and
$(x,y)$. Here the varying edges use \eqref{eq:edges} or
Legendre bits.

The same conclusion holds at two with the first difference
replaced by a fixed nontrivial squareclass $a$ supported off
the varying primes, square there and of conductor $T^{O(1)}$,
whenever the two-variable mixed ratio is this admissible symbol.
\end{lemma}
\begin{proof}
Apply box Cauchy--Schwarz in $x,y$ for each $z$ and Jensen,
using just $y$ for fixed $a$. We have to average a mixed
ratio on a rectangle $u=(x,x',y,y')$ or pair $u=(y,y')$,
with a bounded weight in $u$. Repetitions cost $O(e^{L^3}/Y)$.
For each $u$ admitting a completion compare two allowed
$z$ by \eqref{eq:directsymbol}. Take primitives for the first
two inputs ramified only at $S_0$ and their supports.
Only the two new primes contribute. Thus up to a constant
in $u$ the ratio is the exponential of the corresponding
linear combination of
\[
              f^{-1}c_{ab}(g^f),\qquad
 g=\operatorname{Frob}_z,\quad f=\operatorname{ord}(\sigma_z),
\]
absorbing the fixed inertia units. Indeed the contributions
over $F$ are conjugate and $g^f$ is its local Frobenius.
Here $a,b$ denote the first two differences or the fixed
argument and the second difference.

As in Lemma~\ref{lem:edges} use $F_0=F^{\langle\sigma_z\rangle}$.
Restrict $g$ to its given image $\sigma_z$ and impose the
edges to $u$, oriented towards evaluation at $z$. These
are character tests on $G_{F_0}$. We may require
$a(g^f)=b(g^f)=0$, as holds on all allowed primes.
This gives a class function on $G_{F_0}$, extended by zero
elsewhere. Indeed the product line of $a,b$ is trivial there
by eligibility of the third line. Tests involving only
$z$ and frozen data go into the prime set or weight.

For disjoint $u,u'$ the product of the first function with
the conjugate of the second has mean zero. On $G_F$ the
commutator of conjugates of inertia at $x,y$ translates
$c_{ab}$ by $\pm a(\tau_x)b(\tau_y)$, fixing every edge and
every primitive for $u'$. The translates detect any nonzero
frequency by character orthogonality on $\Gamma^2$, since
the first two lines determine the third. For fixed $a$ instead
commute inertia at $y$ with an element nontrivial on $a$.
Multiplying $g$ by this commutator adds the translation to
$f^{-1}c_{ab}(g^f)$ by the cup differential. All these
functions factor through a joint quotient of bounded order
and log discriminant $O(\log T)$, using the triangular action
defined by the two cocycles and their primitive.
The second moment of Lemma~\ref{lem:edges} in $z$ now gives
the result, counting overlaps trivially.
\end{proof}

\section{The residual data}
\subsection{One symmetric table for quartic twists}\label{sec:Qshortres}
Write $E=G_D$, $E'=G_{-4D}$ and $\phi:E\to E'$ for the
two-isogeny with kernel generated by $(0,0)$. For now exclude
$D\in\pm\Q^{\times2}$, treated in Appendix~\ref{sec:qsquare}.
The Kummer images $W_{0,v},W_{1,v}$ of $E(\Q_v),E'(\Q_v)$
under $\hat\phi,\phi$ are mutual annihilators in local
squareclasses by \cite{ADT}. The torsion classes are $-D,D$.

Let $P,J$ be the large primes of odd and even exponent,
respectively. At $P$ both spaces are lines generated by the
ramified torsion classes. At $q\in J$ put
$\delta_q=(D/q^2\mid q)$, the Legendre symbol of the unit part.
For $q\equiv1\bmod4$ both are ramified lines if $\delta_q=1$
and unramified lines otherwise. Call these sets $A,U$.
For $q\equiv3\bmod4$ the dimensions are $1+\delta_q,1-\delta_q$.
Write $F_a$ for the full set on side $a$, thus the zero set
on the opposite side. Indeed a nonsquare unit gives the
unramified torsion class, and a square among $D,-D$ gives
respectively the ramified class of $\sqrt D$ or $2\sqrt{-D}$
at a point with $y=0$. The dimensions sum to two.

\paragraph{The table.}
Write $[d/p]$ for a Legendre bit. Record fourth-power classes
at $S$, including residues modulo $16$, for each large prime.
On a cross edge $p\in P$, $q\in J$ with $q\equiv1\bmod4$
record the full fourth-power class $\theta_q(p)$, using any
fixed character of order four modulo $q$. Record also
$\theta_q(D_S)$ as individual data at $q$, where $D_S$
is the signed small part of $D$. All other edges use Legendre bits.

Lemma~\ref{lem:edges} holds unchanged for this enlarged table.
Indeed in a nontrivial edge frequency apply Cauchy--Schwarz in
$p$ and extend the resulting second moment to all primes through
$H_p$. The diagonal costs $O(H_p H_q)$ and each pair $q\ne q'$
gives a nonprincipal Dirichlet character, costing
$O(\sqrt{H_p}\log^2(2T))$ under \cite{ERH}. This gives the same
power saving with arbitrary separate weights. The same proof allows arbitrary
subgraphs in the face test of Lemma~\ref{lem:sampling}.

Choose the anchor $\ell$ in $P$ if possible, otherwise any
prime of odd valuation in $S$, possibly two. Normalize both
Selmer groups by setting its valuation bit to zero, removing
the torsion line. Set
$C=(P\setminus\{\ell\})\cup A,\ T_a=C\cup F_a$.
Use $P\setminus\{\ell\}$ or $A$ as the moving pool $B_*$
as specified in Section~\ref{sec:support}, fixing $I\subset B_*$ of size $\lfloor|B_*|/4\rfloor$
by slot order, and $I'=B_*\setminus I$.

\paragraph{Individual estimates.}
When $P$ is nonempty each $\delta_q$ fixes just one column
parity, absorbed by the anchor edge. Thus conditional on all
individual data these signs are independent and fair. Otherwise
the characters of $-1,D_S$ are independent. In either case
the four types in $J$ have sizes $|J|/4+O(\sqrt{|J|}\,R)$,
and half the slots in $P$ are $3\bmod4$ up to $O(\sqrt{|P|}\,R)$,
outside negligible probability. In particular $|B_*|\gg M_*$ and
\[
 \tau_S=\sum_{v\in S}(\dim W_{0,v}-1),\qquad
 \tau=\tau_S+|F_0|-|F_1|=O(R^2+\sqrt{|J|}\,R).
\]
On each $T_a\setminus I$ the Legendre evaluations detect
every nonzero normalized class $d$ supported on $S$.
For the odd pool use $I'$. For the even pool
use $F_a$ of size $\gg M_*$. Indeed $-1$ is detected throughout $F_a$ and
every other such $d$ is independent of $-1$, and also of
$-1,D_S$ together when $P$ is empty, by normalization.
For these estimates use the prime sum bound under \cite{ERH}
before fixing individual data. All relevant conductors have
logarithm $O(\log T)$, so the signs are nearly fair even on
the chosen intervals. Use independence and sum over
$2^{|S|}$ classes, using $|S|+|\tau|=o(M_*)$ by the pool
choice in Section~\ref{sec:support}.

\paragraph{One random matrix.}
Condition only on individual data and types. A candidate on
side $a$ is $d\prod_{q\in T_a}q^{x_q}$. The conditions at $S$
are fixed linear equations. The other unit tests are on
$T_{1-a}$, omitting the anchor by reciprocity against the
opposite torsion class if it lies in $P$. Their variable part
is
\begin{equation}\label{eq:Qtable}
                  (M x)|_{T_{1-a}},
\end{equation}
extending $x$ by zero, for the \emph{same} uniform symmetric
matrix on $C\cup F_0\cup F_1$ on both sides.
Indeed all off-diagonal entries are the corresponding Legendre
bits up to fixed reciprocity shifts. The diagonals at
$P\setminus\{\ell\}$ come from dividing by the local torsion
generator and use independent anchor bits. At $q\in A$ both
generators have the same class since $2i=(1+i)^2$ locally.
The unit bit of $\sqrt D/q$ is
\[
             \sum_{l\in J\setminus\{q\}}[l/q]
               +[\sqrt{D^\circ}/q],\qquad
             D^\circ=D/\prod_{l\in J}l^2 ,
\]
where the last bit denotes the Legendre bit of either local
square root. Its sign is $\theta_q(D^\circ)$. When $\ell\in P$
this is independently fair given all Legendre bits, using the
free upper bit of $\theta_q(\ell)$. Otherwise
the independent edges from $A$ to one slot in $U$ supply the
diagonals, and $|U|\gg L$. Unused matrix entries may be
completed independently.

There are exactly $2^{|T_a|+(-1)^a\tau_S}$ normalized
candidates satisfying the $S$ conditions. Indeed before
normalization the dual cokernel of localization modulo $W_a$
consists of opposite classes supported on $S$ and square on
$T_a$, by self-annihilation of the $S$-classes and reciprocity.
Self-annihilation follows from valuations, sign and the local
dimension sum $2|S|$. If $\ell\in P$ this cokernel is zero
by detection. Otherwise it is exactly the opposite torsion
line, since that class is square at $A\cup F_a$ and normalization
leaves zero. Normalizing in this case also removes one
dimension from the kernel. This proves the count.

Every nonzero $x$ costs $2^{-|T_{1-a}|}$, while $x=0$ allows
only the trivial solution by detection. For the normalized
kernels $K_a$ this gives
\[
    \E(2^{\dim K_a}-1)\le 2^{(-1)^a\tau},\qquad
    b=\dim K_0+\dim K_1\le|\tau|+O(R^2),
\]
the first estimate in the bit model, the second outside
negligible probability by Markov.

\paragraph{Inverse and distance.}
No nonzero candidate satisfying the exterior conditions has
both label and defect on $B_*$ supported on $I$, outside
negligible probability. For $x=0$ use detection. Otherwise
the union bound costs
$2^{|S|+|T_a|-|B_*|+2|I|-|T_{1-a}|}$.
Likewise a single nonzero label with prescribed restriction
to $B_*$ costs $2^{-|B_*|+O(|S|+|\tau|)}$. Two independent labels
with prescribed sum there cost at most
$2^{2|S|+1-|B_*|}$,
since two independent columns of a symmetric matrix have
just one compatibility relation. Equal nonzero labels are
supported on $C$ and prescribe one column on the whole union.
Furthermore adding their unit tests at $p\in P\setminus\{\ell\}$
gives $[d_0d_1/p]=x_p[-1/p]$, fixing $x_p$ for $p\equiv3\bmod4$.
Their cost is therefore
$2^{2|S|-|F_0|-|F_1|-|P|/2+o(L)}$.
A union over two small Hamming balls now gives an embedding of
$K_0\oplus K_1$ on $B_*$ of distance $\gg M_*$ from both constants.

\paragraph{Returning to the slots.}
Now fix the whole good table and the actual primes outside
$B_*$. Edges to these fixed primes become individual
conditions, with $\exp(O(L^2))$ possible strings. Discard
thin sets as in Section~\ref{sec:edges}, summing over pool
choices if necessary. Inside the pool only Legendre edges
remain. When moving odd exponents the cross data fix every
fourth-power class at $J$, including at $q\equiv3\bmod4$
where the Legendre bit suffices. When moving $A$, equality
of the Legendre bits makes every ratio a square at the other
slots, sufficient for twists of exponent two. Thus the table
is preserved by the replacements. Use the following comparison
for the odd pool and Appendix~\ref{sec:qeven} for $A$.

\subsection{Cubic characters and one-prime data}\label{par:conedata}
Write $E:y^2=x^3+dn^2$, $E':y^2=x^3-27dn^2$ and
$\phi:E\to E'$ for the isogeny with kernel generated by
$(0,n\sqrt d)$. Put
\[
 F=\Q(\sqrt d,\zeta_3),\quad \Gamma=\operatorname{Gal}(F/\Q),
 \quad \omega=\chi_{-3},\quad \alpha=\chi_d,\quad \beta=\alpha\omega.
\]
We may interchange the curves, replacing $d$ by $-27d$, since
the next curve is isomorphic to $E$. If either character is trivial
put the rational kernel on $E$ and absorb the fixed square factor
into $n$ to use $d=1$. For a sign character $\chi$ of $\Gamma$
put $M_\chi=\F_3(\chi)$ and $\chi^*=\chi\omega$.
Write $\kappa$ for the cubic Kummer map, identifying $M_\omega=\mu_3$.

Let $S_0$ contain $\infty,2,3$ and the coefficient primes,
enlarged to kill the $S_0$-class group of $F$, and let $S$
also contain the small primes as above. Fix a lift of each
large prime $q_i$ to $F$, with Frobenius $\sigma_i\in\Gamma$.
Normalize tame inertia by $\kappa(q_i)(\tau_i)=1$ and take an
arithmetic Frobenius lift with $\kappa(q_i)=0$ on it.
For $\chi^*(\sigma_i)=1$ choose once and for all a section
$r_{q_i}^\chi\in H^1(\Q,M_\chi)$ unramified off $S_0,q_i$
with value one at $\tau_i$, taking $r_{q_i}^\omega=\kappa(q_i)$.
Indeed over $F$ these classes correspond to $\chi^*$-parts of
cube classes. The valuation map on the enlarged unit group
onto the coordinates above $q_i$ is onto by the class group
choice, and remains so in each character by averaging.
The coordinate one at the chosen prime extends equivariantly
precisely for the indicated characters.

Let $F(S)$ be the maximal abelian exponent-three extension of
$F$ unramified outside $S$. Record Frobenius in $F(S)/\Q$
with a chosen lift, the sections at $S$ and, at completely
split primes, their own unramified coordinates. This determines
the evaluations of $H^1_S(\Q,M_\chi)$ in coinvariants, since
restriction to $F$ gives homomorphisms through $F(S)$ and residue
degrees are prime to three. With \eqref{eq:edges} this fixes the
residual equations and the twist at $S$. Section differences
vanish locally at $S$ and at candidates of other slots by equality
of cross entries or vanishing of unramified coinvariants.

Bounded local dimensions and Kummer theory give
$[F(S):F]=3^{O(|S|)}$ and $\exp(O(|S|))$ possible records.
Except with exponentially small probability each
nonzero class in any $H^1_S(\Q,M_\chi)$ has nonzero evaluation
at $\gg L$ completely split slots. Its restriction cuts out a
cyclic cubic extension of $F$, Galois over $\Q$ of degree
at most twelve and log discriminant $O(|S|\log Y)$ by tame
ramification outside $S_0$. Thus nonidentity Frobenius over
the identity of $\Gamma$ has probability $2/(3|\Gamma|)+o(1)$
on each interval by \cite{ERH,LO}. Concentration and a union over
$3^{O(|S|)}$ classes cost $O(e^{-cL})$.

\section{One comparison on the Tate module}\label{sec:Qshortmatrix}
\label{sec:acompare}

Use $p=2$ and the odd pool for quartics, $p=3$ for cubics.
Write $S'=S\cup J$ in the first case and $S'=S$ in the second.
All other active primes are called large in this comparison.
Let $T=T_p E$, $V=T\otimes\Q_p$, $\Lambda_j=\pi^j T$ with
$\pi=1+i$ or $1-\zeta_3$ respectively. The CM lattice has
rank one, and with $C_0=E,C_1=E'$,
$\psi_0=\hat\phi,\psi_1=\phi$ indexed periodically,
\[
 \Lambda_1=\hat\phi T_p E',\quad\Lambda_{j+2}=p\Lambda_j,\quad
 \Lambda_j/\Lambda_{j+1}=C_{j+1}[\psi_j]=M_{\chi_j}.
\]
Indeed $\Lambda_1/pT=E[\phi]$. The characters are trivial for
quartics and $(\beta,\alpha)$ for cubics.

\paragraph{Free coordinates.}
Include all candidates and $S'$ in $\Sigma$. Use the maximal
pro-$p$ quotient over $F$ unramified outside $\Sigma$, taking
$F=\Q$ for quartics. The extension over $\Q$ splits as
$\mathcal P\rtimes\Gamma$ by Schur--Zassenhaus. Use the same
construction locally, with complements inside $\Gamma$ by
conjugacy. The action $\rho$ over $F$ is pro-$p$ by the
filtration. Integral Kummer cocycles factor through these
groups by unramifiedness and the joint homomorphism $(f,\rho)$.
Normalize by averaging to vanish on complements.

Use a free pro-$p$ group on lifts of a Frattini basis of
$\mathcal P$ and choose words for local generators. For $p=2$
take one generator per place, inertia at odd primes, conjugation
at infinity and at two an element detecting $2$ alone among
$-1,2,5$. These are dual to $-1,2$ and the odd primes.
Locally add Frobenius at odd primes and the other two generators
at two. For $p=3$ take large inertia generators and conjugates
with stabilizer sign $\omega$, then a basis dual to old classes
and annihilating the sections $r_q^\delta$ for every character
$\delta$ of $\Gamma$. This is a basis by the valuation surjection
of Section~\ref{par:conedata}. The sign on inertia is the tame action.
Choose the other lifts, local generators and words equivariantly
up to inversion. Indeed coprime actions lift fixed points by
conjugacy of complements in the kernel extension. For a negative
sign first lift the square root fixed by its kernel to $g$,
then take $g\gamma(g)^{-1}$ for $\gamma$ of negative sign.

Write $u_g=f(g)$ at two and $u_g=\rho(g)^{-1/2}f(g)$ at three
on a pro-$p$ generator. Half powers exist in the pro-three
group. Since $f(g^{-1})=-\rho(g)^{-1}f(g)$, arbitrary values
in the stabilizer eigenspaces on orbit representatives give
exactly the free normalized cocycles. In each residual grade
they all descend by the Frattini basis.

\paragraph{Local equations.}
At $S'$ adjoin local normalized integral Kummer cocycles as
variables. Filter by values in $\Lambda_j$. The graded variables
are the isogeny Kummer images. Indeed the Kummer condition is
saturated since its cohomological quotient $T_pH^1(\Q_v,E)$
is torsion free. Its rational space is unchanged by isogeny,
points lift integrally and normalized residual coboundaries vanish.
At a large prime $q$ the inertia action $A=\rho(\tau_q)$ is
$\pm i$ or a nontrivial cube root. Its value $u=u_{\tau_q}$
determines the local Kummer cocycle
\begin{equation}\label{eq:Qshortlocal}
 f_q(g)=(\rho(g)-1)(A-1)^{-1}A^\epsilon u,\qquad
          \epsilon=0\ (p=2),\quad 1/2\ (p=3).
\end{equation}
Indeed away from $p$ the class is a rational coboundary. The
cobounding vector is fixed by the complement by the inertia
sign. On the pro-$p$ group the numerator gains the step lost
by the inverse, so saturation gives the converse.

Compare the free and local coordinates on the local generators,
eliminating the matched inertias. At unused candidates set
inertia to zero and impose no row. For quartics at $S'$ use the local
variable to set the value on the original generator, comparing
only on the added words. At large primes compare on Frobenius
of $F_w$ fixed by the complement. Indeed locally the Frattini
quotient has only the inertia line and the unramified quotient.
Choose an invariant splitting and lift by coprime action.
Pair the unramified defect first with opposite inertia by the
local invariant over $\Q_q$, including the inverse residue degree
for Frobenius over $F_w$.

Before normalization each graded system is thus localization
minus the local Kummer variables, up to identity blocks.
Its kernel is $\Sel_{\psi_a}(C_{a+1})$ in grade $a$.
Its cokernel is dual to the opposite kernel. Indeed global
images are mutual annihilators by \cite[Theorem I.4.10(b)]{ADT},
as are the local Kummer images by isogeny duality.
Localization here is injective on global classes supported on
$S'$ and the active primes. A locally trivial class gives
an everywhere unramified character over $F$ split above $S'$,
excluded by the class group choice.

\paragraph{Normalization.}
In the quartic case take the anchor $\ell$ of
Section~\ref{sec:Qshortres}. In the cubic case take an inert
large anchor $\rho_0$ only when $d=1$. Set anchor inertia to
zero and omit that Frobenius row. In each affected source grade
the removed coordinate detects the rational torsion class,
namely $-D,D$ for quartics or $\kappa(2n)$ in grade zero
for cubics, by evaluating $y-n$ at $(0,-n)$. Thus the image
is unchanged. In the opposite grade a defect supported on the
deleted row is zero by pairing with that same class. This gives
a square filtered matrix $\Delta$ and graded maps $D_a$ with
\[
       \ker D_a=K_a,\quad\coker D_a=K_{1-a}^*,\qquad
       \rank E(\Q)\le\dim_{\Q_p}\ker\Delta_{\Q_p},
\]
where $K_0=K,K_1=J$ for cubics. Squareness follows by adding
graded dimensions. For the inequality normalize rational Kummer
classes on $\Gamma$ and subtract the anchor coboundary
\eqref{eq:Qshortlocal} globally when present. This fixes the
representative uniquely since $A-1$ is invertible over $\Q_p$,
and without an anchor $V^\Gamma=0$. The generator values
determine it and solve every retained equation.

For quartics the large block $R_a$ of any graded inverse satisfies
$\rank R_a[I',I]\ge|I|-b$. Indeed an input solving for a defect
supported on $I$ is detected by its labels on $I'$ by the support
test. Membership in the image costs at most $b$ dimensions.
All graded splittings use only the table.

\subsection{The common third difference}\label{sec:Qshortdiff}\label{sec:adiff}
On a replacement cube use the same generators and words and
switch between $q_i^0,q_i^1$ of exponent $e_i$ by a bit $s_i$.
Normalize inertia values by dividing by $e_i$ and use dual rows.
For cubics move completely split primes, allowing inert ones
also from grade zero when $d=1$. Put
\[
 z_i=e_i\kappa(q_i^1/q_i^0),\qquad
 b_i^\chi=e_i(r_{q_i^1}^\chi-r_{q_i^0}^\chi).
\]
For quartics use $z_i=b_i^\chi$ equal to the character
of $h_i=q_i^0q_i^1$. In both cases keep the anchor fixed.

Identify Tate modules by taking cube or fourth roots of the
twist ratios. At three choose roots fixed by the complement
by averaging. For quartics use embeddings at $S'$ placing the
fourth roots in the local field, possible by the table and
independence over $\Q(i)$ by valuations. The local lattices
at $S'$ are now constant, since a normalized cubic difference
class locally zero vanishes there as a cocycle. On a common
lattice
$\rho_s(g)=\prod_i\theta_i(g)^{s_i}\rho_0(g)$
with $\theta_i$ the corresponding CM unit. Each difference
gains one filtration step. On a fixed word the cocycle is a
sum of translates of generator values, affine in the bits
since only a candidate's own switch affects its assigned value
and action there. Thus one step can be lost, also on inverse
letters and by continuity on pro-$p$ words. Selecting and
centering the active Frobenius costs at most one more.
In \eqref{eq:Qshortlocal} other switches have no effect for
cubics and act by signs on Frobenius for quartics, gaining
two steps each. Since the graded maps are fixed, the signed
integral coefficients satisfy
\begin{equation}\label{eq:adeg}
 \operatorname{ord}\Delta_I\ge\max(1,|I|-2)
           \qquad(\varnothing\ne I,\quad\Delta_s=\sum_I\Delta_I\prod_{i\in I}s_i).
\end{equation}

Write $E_i$ for the normalized inertia covector in grade $a$,
$\chi=\chi_a$ and $u\wedge v=uv^t-vu^t$. In dual rows the
order-one part on three slots is
\begin{equation}\label{eq:atriple}
 B^a_{ijk}=k_a\sum_{\rm cyc(i,j,k)}
        [z_i,b_j^\chi,b_k^\chi]_p\,E_j\wedge E_k,
                   \qquad k_a\in\F_p^\times .
\end{equation}
In particular if $b_i^\chi=z_i$ it is
$k_a[z_i,z_j,z_k]_p(E_i-E_k)\wedge(E_j-E_k)$.
This includes both quartic grades and cubic grade zero for $d=1$.

Indeed for input $x$ the leading change on a fixed word is
$x_j b_j^\chi$ by generator values, where $x_j=E_j(x)$.
The first action change is $k_a z_i(g)\chi(g)$ by the nonzero
linear term of a primitive CM root minus one. Thus the order-one
double difference vanishes on generators and has differential
$-k_a(x_j z_i\cup b_j^\chi+x_i z_j\cup b_i^\chi)$ by the cocycle
identity. For $a'=z_i,b'=b_j^\chi$ take the primitive $c_{a'b'}$
of Section~\ref{sec:directtri} and kill its restriction to
the complement by a coboundary. On each generator at least one
input vanishes, so inversion negates its value and the stabilizer
sign is correct. A residual cocycle can cancel all these values
by the Frattini basis. Uniqueness on free words now gives
\[
        -k_a(x_j c_{z_i b_j^\chi}+x_i c_{z_j b_i^\chi})
\]
for the double difference. At the two candidates of $k$ these
primitives are unramified. Pairing their Frobenius differences
with the third inertia gives the symbols in
\eqref{eq:directsymbol}, since the third input vanishes at the
other comparison places. A fixed-word triple difference already
has order two. Thus only switching the selected row can contribute.
Cycling the three rows gives \eqref{eq:atriple}.

For cubics write $A:K\to K^*$ for the first induced defect,
lifting through one further step. For $d=1$ this is the alternating Cassels--Tate form by Proposition~\ref{P:exact}, also before removing torsion. Its
third difference is $B^0_{ijk}$ restricted to $K\times K$.

\subsection{The cubic residual kernels}\label{sec:aresidual}
Let $m$ be the number of large primes,
normally $m\sim zL$, $|S|\ll R^2$. By Lemma~\ref{lem:edges} use independent
uniform entries in one orientation. For character $\chi$ put
\[
 I=\{i:\chi(\sigma_i)=1\},\qquad
 J_\chi=\{i:\chi^*(\sigma_i)=1\}.
\]
The first set indexes the large equations, the second the
inertia variables. Before any deletion a global class is
$w_0+\sum_{j\in J_\chi}e_j x_j r_{q_j}^\chi$ with
$w_0\in H^1_S(\Q,M_\chi)$. Set missing variables to zero.
Up to nonzero row scalings, the equation at $i\in I$ has the form
\begin{equation}\label{eq:arow}
 L_i=\text{fixed part}+
        \sum_{j\ne i}e_j(x_j E_{ij}^\chi-x_i E_{ij}^\omega)=0
\end{equation}
with missing terms omitted. Indeed a purely unramified row
requires zero evaluation. At a completely split slot the local
Kummer line is generated by $\kappa(-4dn^2)$, since the
preimages of a nonzero point on the opposite kernel have
$x$-coordinate with cube $-4dn^2$, and replacing $d$ by $-27d$
changes this by a cube. Its inertia is $-e_i$ modulo three.
Subtracting the class matching inertia gives \eqref{eq:arow}.
The local dimensions are also given in \cite[(4.5)]{KS}.
A class with all $x_j=0$ is excluded by the one-prime test
even after omitting $o(L)$ rows, unless it is zero.

\paragraph{Both characters nontrivial.}
All large off-diagonal entries in one grade are independent,
even conditional on the diagonal. Indeed the two orientations
use coordinates $\chi,\chi^*$ in one orientation, while the
diagonal uses only $1,\omega$. For fixed $w_0$ and nonzero $x$,
all but at most one row therefore impose independent uniform
conditions. The number of candidates satisfying the conditions at $S$
alone is exactly
\[
          3^{|I|+\tau_\chi},\qquad
          \tau_{\chi_a}=\dim K_a-\dim K_{1-a}.
\]
Indeed the comparison to the local quotients at $S$ is onto.
By global duality an annihilator extended by zero at the large
primes comes from an opposite global class, supported on $S$
and locally zero at every large prime. The one-prime test kills
it. Thus before imposing the $|I|$ remaining equations the
dimension is $|I|$ plus the index of the full comparison.
Consequently on each retained individual record
\begin{equation}\label{eq:cubicmoment}
        \E(3^{\dim K_a}-1)\ll 3^{1+\tau_{\chi_a}},
        \qquad
        \PP(\min_a\dim K_a\ge j)\ll3^{-j}\quad(j\ge1).
\end{equation}
Here and below the relative error of the prime table is harmless.

By counting both dimensions with all support primes outside
$S_0$ treated as large, we have
\[
 \tau=\tau_{\chi_0}
      =\tfrac12\sum_{q\mid u}(\alpha(q)-\beta(q))+O(1).
\]
Hence $|\tau|\ll\sqrt L R$ outside probability $O(e^{-c_1R^2})$
for $R\le c_2\sqrt L$. Indeed in Section~\ref{sec:support}
multiply each weight by $\exp(\pm t(\alpha(q)-\beta(q))/2)$,
$t=c_3 R/\sqrt L$. The moment is $\ll\exp(O(t^2L))$ by
Mertens in fixed progressions. In integer order the powerful
part adds $O(R^2)$ outside the same error. Thus by
\eqref{eq:cubicmoment} we may take $b=\sum_a\dim K_a\ll\sqrt L R$.

On either of two disjoint lists of $N=\lfloor zL/16\rfloor$
completely split slots chosen from individual data, the sum
of the two normalized label maps is injective on $K_0\oplus K_1$
outside exponentially small probability. For a single nonzero
side count raw candidates ignoring the $S$ conditions. Vanishing
on this list costs $3^{O(|S|)+|J_\chi|-|I|-N}$ by the row test.
Here and in Section~\ref{sec:silent} we take $|S|/L$ sufficiently
small and $\big||J_\chi|-|I|\big|\le N/4$ by concentration.

For two nonzero sides fix the $1,\omega$ entries. On raw
inertia labels $x\in\F_3^{J_\chi},y\in\F_3^I$,
now including the factors $e_i$, the random parts are
$Mx,M^t y$ by reciprocity, independent off the common diagonal
in $M$. A row dependence satisfies
$u_i x_j+y_i v_j=0$ for $i\ne j$. For $x_{j_0}y_{i_0}\ne0$,
$v_{j_0}$ determines $u$ except at $j_0$, and $u_{i_0}$
determines $v$ except at $i_0$. Hence the probability per pair
is at most $3^{3-|I|-|J_\chi|}$. The normalized sums
$(x_i+y_i)/e_i$ on the list are independent uniform for random
strings, so the union bound costs $3^{O(|S|)-N}$.

\paragraph{Rational three-torsion.}
Write $s$ for the number of split slots, $s\sim m/2$.
For the trivial character relax the conditions at any set $B$
of at most $b_L$ slots, where $b_L=o(L)$ is prescribed. There are still only $s$ inertia variables.
For fixed nonzero $x$ expand the remaining equations by Fourier
inversion with phase $\sum e_i\gamma_i L_i$, setting $\gamma_i=0$
on $B$. Choose $j$ with $x_j\ne0$. For every $i\ne j$ the
coefficient of the oriented coordinate $E_{ij}^1$ is
$e_ie_j x_j(\gamma_i-\gamma_j)$ by reciprocity.
Only constant frequencies survive. The union bound for a
nonzero relaxed class is therefore
$\exp(o(L))3^{s+O(|S|)+1-m+|B|}=o(1)$,
including all choices of $B$. In particular $J=0$ and
$t=\dim K=m-s+O(|S|)$. The opposite Selmer group maps onto
all inertia labels in $B$ since imposing strict zero conditions
there lowers its dimension by $|B|$ by global duality. Indeed
the dual relaxed group is zero and every old local line maps
isomorphically to inertia. This is the change-of-conditions
formula of \cite[proof of Lemma 5.4]{KS}. Include the anchor
in $B$ to prescribe the other labels after normalization.

Finally no nonzero global $\mu_3$-class supported on $S$ and
$B$ satisfies the equations outside $B$. If a label in $B$
is nonzero, at each split $i\notin B$ the unramified evaluation
uses a separate uniform edge to that label. The union bound is
$\exp(o(L))3^{O(|S|)+2|B|-s}$. The all-zero label case again
uses the one-prime test. These torsion estimates have exponential
savings on the retained boxes.

\subsection{A single pairing for the two ends}\label{sec:atransfer}

Suppose $d=1$. Write $U$ for the $o(L)$ moving split slots,
$\ell_i$ for normalized inertia and $a_{ij}=\ell_i-\ell_j$.
Temporarily restore the anchor. The grade-zero kernel becomes
$K^+=K\oplus\langle\tau\rangle$, where $\tau=\kappa(2n)$
has every label one. The first alternating form on $K^+$
kills $\tau$ since the defining rational torsion point has a
global Kummer lift through $E[3]$. Its restriction to $K$ is $A$.

For $r\in U$ choose from the table an input $u_r$ with zero labels
on $U$ and the anchor, and $D_0u_r=\varepsilon_r$, the unit
unramified defect at $r$ dual to normalized grade-one inertia.
This uses the two surjections above. Identify inputs here
with their global classes, since the equations at $S$ fix
their local variables. For $i<j$ in $U$ set
\[
 V^0_{ij}=K^+\cap\ker\ell_i\cap\ker\ell_j,\qquad
 V_{ij}=V^0_{ij}\oplus\langle u_r:r\in U\setminus\{i,j\}\rangle,
 \qquad W_{ij}(\gamma)=[z_i,z_j,\gamma]_3 .
\]
This defines a linear functional on $V_{ij}$. Indeed $\gamma$
is independent of the choices at $i,j$ and locally zero at
all their candidates. Other slots use the baseline choices.

\begin{lemma}\label{lem:acontract}
Let $P_{ij}$ be the order-one pair coefficient from grade zero.
Pair a defect with a global class by the sum of local invariants,
defect first, using multiplication of the two character lines
in either order. Choose the trivial-line generator to agree
with the Weil pairing in the order $M_1,M_\omega$. Then
\[
 \langle P_{ij}\gamma,x\rangle
       =-\langle P_{ij}x,\gamma\rangle
       =-k_0a_{ij}(x)W_{ij}(\gamma)
       \qquad (x\in K,\ \gamma\in V_{ij}).
\]
In particular $W_{ij}|_{V^0_{ij}}=0$ kills the pair coefficient of $A$.
\end{lemma}
\begin{proof}
Lift $\gamma$ with zero inertia at $i,j$. For this input
the fixed-word double difference is zero
by the cochain calculation above. At the changing row $i$
the first difference in $j$ on a fixed word is $-k_0c_{z_j\gamma}$
at order one, by its differential and zero generator values.
Thus row $i$ gives $-k_0[z_j,\gamma,z_i]_3$ and row $j$
its negative. This proves the first evaluation.
In the reverse pairing these two rows vanish against $\gamma$.
Every other row, including those at $S$, gives the restriction of
$-k_0(x_jc_{z_i z_j}+x_ic_{z_j z_i})$.
Cupping with $\gamma$ and summing gives
$k_0(x_i-x_j)[z_i,z_j,\gamma]_3$ by the defining primitives
and the permutation rule. This retains all small-place terms.

For $y\in K\cap\ker a_{ij}$ one has $y-\ell_i(y)\tau\in V^0_{ij}$.
Since the full form kills $\tau$ at every vertex, vanishing on
$V^0_{ij}$ puts this hyperplane in the radical of the pair
coefficient. Alternation forces rank zero.
\end{proof}

Return to the reduced matrix. Choose $G_0\varepsilon_r=u_r$
and $(G_1Q)_r=\langle Q,u_r\rangle$ in normalized inertia
coordinates. The second prescription extends a left inverse of
$D_1$ on its image, since reciprocity and local Kummer orthogonality
give
\[
 \langle D_1v,u_r\rangle
   =-\operatorname{inv}_r(v_{\rm loc}\cup\varepsilon_r)=v_r.
\]
The anchor contributes zero. On a complement of the image
one may specify the indicated coordinates freely. For a triple $T$
disjoint from a pair $P=\{i,j\}$ put
\[
 (\Phi_{T,P}x)_r=k_0 W_{ij}(u_r)a_{ij}(x)\quad(r\in T).
\]
The lemma identifies the right and left contractions of $P_{ij}$
on $T$ with $\Phi_{T,P}$ and $-\Phi_{T,P}^{t}$ respectively.

Set every $[z_i,z_j,z_k]_3$ to zero on $U$, and distinguish
a slot $\star$. Call the other slots ordinary. In addition set
\[
 B^1_{ijk}=0\quad\hbox{if }\star\in\{i,j,k\},\qquad
 W_{ij}=0\quad\hbox{if }\star\notin\{i,j\}.
\]
For the remaining pairs write $w_{ir}=W_{\star i}(u_r)$,
using that order for both $W_{\star i}$ and $a_{\star i}$.
The contraction formulas above work on any list disjoint
from the pair. In particular for an ordinary pair $P$
they vanish on its complement in $U$.

\begin{lemma}\label{lem:five}
Fix $s_\star=1$. In the first Schur complement on $K$ at
precision $3^{v+1}$, $v\ge1$, the degree in ordinary switches
is at most $5v$. The part of degree $5v$, divided by $3^v$
modulo three, is a polynomial of degree at most two in the
$w_{ir}$ with coefficients from the face $s_\star=0$.
Each occurrence of $w_{ir}$ uses both slots $i,r$.
For $v=1$ its quadratic part is
\begin{equation}\label{eq:afive}
  -\sum_{i,T,j}\Phi_{T,\{\star,j\}}^t B_T^1
                   \Phi_{T,\{\star,i\}}\ s_i s_j\prod_{r\in T}s_r ,
\end{equation}
with $i,T,j$ ordered and pairwise disjoint, $|T|=3$.
\end{lemma}
\begin{proof}
Give a step as many positions as its filtration increase.
Any positive-order part of a fixed splitting, lift or inverse
likewise occupies positions, with degree zero. A term of
\eqref{eq:elim} visible in the stated grade uses at most
$2v+1$ positions in total. The successive single-step
budgets starting at grade zero are $2,3,2,3,\ldots$ by
\eqref{eq:atriple}. A step of length $h\ge2$ has degree
$\le h+2$, less than the sum of its budgets. Order $2v$
cannot end in the required grade, and order $2v-1$ gives at
most $5v-3$. This counts signed integral differences before
reduction. At degree $\ge5v$ we therefore use all $2v+1$
positions, with each contribution read on the associated grades.

The total budget is $5v+2$. Charge also one for every
$\star$ and every repetition of an ordinary slot. We show
that each end consumes one distinct unit of budget.
A composite end step pays from the excess over $h+2$,
at least two if it fills the entire word. A single end
step pays for a missing degree or a star unless it is a
full ordinary pair.

For such a pair examine the adjoining step of length $h$.
Mark an input or output end of that step if it uses only
inertia columns or rows, respectively, in its own support.
After splitting into summands, each unmarked end costs a
degree below $h+2$. Indeed in the word expansion proving
\eqref{eq:adeg} at most $h$ switches come from the action.
Each additional switch needs either a varying generator
value or a selected row, giving the corresponding mark.
In particular a grade-one pair is the sum of a map supported
on its two rows and one using just its two labels.
The adjoining step has budget at least $h+2$, since if
single it has grade one.

If the facing end is marked, the ordinary pair contracts
to zero unless a slot repeats, by the vanishing of
$W_{ij}$. Thus an ordinary pair pays for a missing mark
or a repetition. The two charges are distinct even with
a common middle step, since its marks are on opposite
ends and overlap with both pairs requires two repetitions.

At equality a star can therefore occur only in an outer
pair of length one. Its neighbor is marked towards it and disjoint,
so its entire dependence is the displayed contraction,
using $i$ and the marked slot $r$. Everything else lies on
the common face. For $v=1$ two stars force a full middle
triple, giving \eqref{eq:afive} since $s_\star^2=s_\star$.
\end{proof}

Suppose also $A$ is constant, say $A_\circ$, and put
$H=\ker A_\circ$. For uniform $A_\circ$ the event $\dim H\ge b$
has probability $O(3^{-\binom b2})$ since a fixed $b$-plane in the
radical costs $b(t-b)+\binom b2$ independent entries and there
are $O(3^{b(t-b)})$ such planes. Lift the nonsingular block of
$A_\circ$ on a complement of $H$ to a constant matrix, extended by
zero on $H$. Subtract it from the first Schur complement.
The remainder is divisible by three coefficientwise. Apply
\eqref{eq:elim} again on this regular block, in dual bases,
and divide the resulting matrix on $H$ by three to get $M$.
Thus a term visible modulo $3^v$ uses factors from the
remainder of total valuation at most $v$, separated by the
inverse of the constant block, with both ends restricted to $H$.

\section{From prime sums to prescribed differences}
\subsection{Sampling by a face test}\label{sec:sampling}

Fix the individual data and a good table. Give two candidates
$q_i^0,q_i^1$ to each slot of a set $U$ of $o(L)$ eligible
slots, completely split for cubics. Keep one candidate elsewhere
and impose the table on every edge between distinct slots.
A vertex chooses one candidate per slot. Unfrozen primes
outside $U$ are still averaged.

Use the following symbols $\xi$ on triples in $U$, ordering
positions of equal type by index.
\begin{itemize}
\item For quartics take the R\'edei bit on the three products
$q_i^0q_i^1$.
\item For cubic twists with rational three-torsion take
$[z_i,b_j^1,b_k^1]_3$ in the three orientations and
$[z_i,z_j,z_k]_3$ in increasing order. Also record
$A_\varnothing,A_i\in\operatorname{Alt}(K)$ and
$W_{ij}\in V_{ij}^*$, the constant and linear coefficients of
$A$ and the functionals of Section~\ref{sec:atransfer}.
\end{itemize}

\begin{lemma}\label{lem:sampling}
The records are independent uniform up to relative error
$O(Y^{-c})$ on every atom. After prescribing them, any face
obtained by keeping just the zero candidates in a subset of
slots has the uniform law subject to its own prescriptions
up to $O(Y^{-c})$ in total variation. Its records are those
indexed entirely by retained switches, with the original
$V_{ij}$. In particular arbitrary free records involving
$\star$ may be sampled uniformly and independently of the face
$s_\star=0$ with this error.

For three-torsion henceforth prescribe
$A_\varnothing=A_\circ$, $A_i=W_{ij}|_{V^0_{ij}}=0$ and all
$[z_i,z_j,z_k]_3=0$, leaving $A$ constant by
Lemma~\ref{lem:acontract} and \eqref{eq:atriple}.
All remaining values can be prescribed arbitrarily, as can
all symbols in the other families. Then every fixed vertex
has the uniform law at the table with the same error, conditional
also on $A=A_\circ$ for three-torsion.
\end{lemma}

\begin{proof}
On independent prime sets insert the edge and record indicators
and multiply by any function of modulus at most one of the
candidates on the chosen face. Expand only record indicators
outside the face in additive characters. We also allow the
empty set of candidates as a test, expanding every record.

For any nonzero frequency we find three prime variables,
at least one outside the face, whose mixed difference of the
phase is a nonzero symbol frequency on three new pairs.
Here each difference uses two fresh choices of its variable.
Order the variables with a prime outside the face last.
The test function and all unexpanded records are then a
weight on the first two. Lemma~\ref{lem:directtri} applies.
Coincidences within a slot cost $O(L^{O(1)}\exp(L^3)/Y)$
before conditioning.

If any triple is used, take its three candidates labelled one.
All other triples and all lower records miss at least one
of them. Additivity in \eqref{eq:directsymbol} gives the
required symbol frequency, since the types have distinct
ordered triples of lines after permuting with signs.

For three-torsion call slots outside $U$ and the anchor
exterior. If a frequency on $W_{ij}$ remains, represent it by
$0\ne\gamma\in V_{ij}$. Some exterior label $\ell_k(\gamma)$
is nonzero by support exclusion, since $\gamma$ satisfies all
exterior equations. Take $q_i^1,q_j^1$ and the prime at $k$.
Changing the last adds $\ell_k(\gamma)z_k$ to $\gamma$ in
the fixed table coordinates, so the mixed difference is
$\ell_k(\gamma)[z_i,z_j,z_k]_3$ on the three new pairs.
Indeed $\gamma$ uses only baseline primes away from $i,j$
and is locally zero at their candidates. Every other term
misses a selected variable. This test allows inert exterior
slots.

The exterior labels span $K^*$ affinely. If $x\in K$ has
constant label $a$ there, support exclusion gives $x-a\tau=0$
and the anchor gives $a=0$. Thus for a nonzero frequency on
$A_i$ take $q_i^1$ and two exterior primes $k,l$ so that the
wedge $(\ell_i-\ell_k)\wedge(\ell_i-\ell_l)$ in
\eqref{eq:atriple} is detected. For $A_\varnothing$ alone
take also $i$ exterior.

In the zero frequency expand the edges outside the face.
Every nonzero term has an edge with one endpoint outside.
Freezing the other primes leaves separate weights, so the
bilinear bound of Lemma~\ref{lem:edges} applies. Only the
constant terms remain, multiplying the weighted face count
by the independent probabilities of the extra conditions.
All errors are $O(Y^{-c})$ even after normalization, since
all reciprocal model probabilities are $\exp(L^{O(1)})$.
The empty test gives the atom law, also for the face alone
by the same argument with unchanged exterior slots. Taking the
supremum over test functions gives total variation.

To move any vertex to zero, interchange its switched candidates.
Triples change by the product of the three signs. In the
torsion case the form is constant and a representative in
$V_{ij}$ changes by a sum of $\ell_l(\gamma)z_l$ over
switched $l\ne i,j$. These contribute zero by the triple
prescription, so $W_{ij}$ changes only by the signs at $i,j$.
The new atom is therefore again allowed.
\end{proof}

\section{A shared prime and one cancellation estimate}\label{sec:cancellation}

Here we treat quartics and cubics with rational three-torsion.
Reserve a slot $\star$ for the whole calculation. Use vertices
$s_\star=1$ with all other switches, called ordinary, independent.

\paragraph{Common choices on the face.}
Choose the graded splittings and test columns from the table
and, for three-torsion, $A_\circ$. For each face $s_\star=0$
include \emph{all} possible $q_\star^1$ in $\Sigma$ before any
symbol prescriptions. Fix the words, integral lifts and complement
once, with zero inertia and no rows at unused candidates.
This works also for the fourth roots at $S'$ in
Section~\ref{sec:Qshortdiff}. Ratios with common denominator
$q_\star^0$ are independent modulo fourth powers over $\Q(i)$
by valuation at each numerator. Thus the face matrices are
independent of the extra choice. Only the words require this
enlargement, not the prime sums.

\paragraph{Orders and prescriptions.}
For a component of a character of the retained entries let
$p^v$ be its order on the tested digits. With a single
elimination and column and row labels of weights $a,a'$ put
$d=2v-1$ for $a=a'$ and $d=2v$ otherwise, the last visible
filtration order. With two eliminations put $d=v$. Let $b$ be
the final dimension and let $w$ be two and five respectively.
Thus $b=O(B_{\rm eff})$ and $wd\le\nu s$ in Theorem~\ref{unif},
discarding $\dim H>R$ by the radical bound after
Lemma~\ref{lem:five} and Lemma~\ref{lem:sampling}.

Appendix~\ref{sec:qeven} uses $w=1$ and a group of
auxiliaries, with the same estimates.
For every possible $d$ and starting grade allocate $d$ factors
of $w$ ordinary groups each, all disjoint, with
$N=\lfloor M_*/Q^4\rfloor$ slots per group. This costs
$O(s^2N)=o(M_*)$ slots. Each factor uses one or two independent uniform matrices
of symbols involving $\star$ (a whole right group instead in
Appendix~\ref{sec:qeven}). All unused
symbols are zero.
Choose the matrices first, then a uniform completion and then
a uniform vertex with $s_\star=1$. Lemma~\ref{lem:sampling}
transfers the rank event to this law.

\emph{One elimination.}
The two groups of each factor are called left and right.
For slots $i,j$ on those sides prescribe the symbol on
$\{\star,i,j\}$ by a uniform matrix $\Theta$.
Write $B_j$ for the cubic term from grade $j$ with $s_\star$
removed. Each entry multiplies
$(E_i+E_\star)\wedge(E_j+E_\star)$ on both grades.

A comparison step read at order $u\ge1$ has ordinary degree
at most $2u$ modulo the next filtration step. For $u=1$ every nonzero cubic term involves
$\star$, so the degree-two part on $s_\star=1$ equals its
value on $s_\star=0$ plus $B_j$. For $u\ge2$ use
$u+2\le2u$, with equality possible only at $u=2$, where
the degree-four terms all belong to the face $s_\star=0$.
Hence the phase has degree at most $2d$ by \eqref{eq:elim}.
These bounds apply to signed integral differences before
taking the phase. They require no degree assertion for individual
base-$p$ digits.

\emph{Two eliminations.}
Use five groups, indexed by $i,r,l,t,j$ respectively.
Match the three middle groups in $N$ triples $(r,l,t)$
and prescribe $(B^1_{\{r,l,t\}})_{tr}=1$ by the symbol twisting
at $l$. Set every other triple coordinate to zero.
Use the two independent uniform matrices per factor
\[
      \Theta^L_{ri}=W_{\star i}(u_r),\qquad
      \Theta^R_{tj}=W_{\star j}(u_t)
\]
on the indicated rectangles, setting all other defect values
to zero. Impose the vanishing conditions of
Lemma~\ref{lem:sampling}. Lemma~\ref{lem:five} shows that the
quadratic part in these matrices at degree five for the first
digit after $A_\circ$ is the sum of the terms
\[
 \mathcal B=-k_0^2
   \sum_{i,j,(r,l,t)}
          \Theta^R_{tj}\Theta^L_{ri}\,
              a_{\star j}\wedge a_{\star i}\ s_i s_r s_l s_t s_j .
\]
The two orders in \eqref{eq:afive} give the two orientations
of this wedge, since the middle matrix is alternating.
By the second elimination the phase degree is at most $5d$.

\paragraph{Removing the face terms.}
Choose a pair of greatest visible order $d$ in a nontrivial
character, and take the list for that $d$ and initial grade.
Freeze the switches outside its $wd$ groups. Apply box
Cauchy--Schwarz once per group and Jensen over the completions
and prescriptions. The $2^{wd}$-th power of the absolute
mean is bounded by the mean of the phase exponential after signed
differencing once per group. Each surviving monomial has
one ordinary switch in each group, replaced by the difference
of two independent bits. Its phase has denominator $p$,
since it has the last visible order. A slot is active when
its two bits differ, independently with probability $1/2$.

At equality every factor has full degree on disjoint ordinary
supports. By construction and Lemma~\ref{lem:five}, each
matrix entry uses its two ordinary groups, or its single left
group in Appendix~\ref{sec:qeven}. Thus the
numerator modulo $p$ is separately affine in the matrices,
with all other coefficients from the common face. By
Lemma~\ref{lem:sampling} the matrices are uniform independently
of that face up to $O(Y^{-c})$.

Its absolute exponential mean is at most the bias of the
fully multilinear part. Indeed averaging first in one argument
gives a zero-or-one factor times a phase independent of that
argument. Taking absolute values drops the latter. Repeat on
the surviving terms. The resulting bias is nonnegative and can
only increase on restricting any argument to a subspace, by
averaging in that argument first.

It remains to use each matrix once. In the one-elimination
case the resulting expression for each term of maximum order,
up to a unit and its frequency, comes from
\begin{equation}\label{eq:chain}
 y^t B_{a+d-1} R_{a+d-1} B_{a+d-2}
                   \cdots R_{a+1} B_a x ,
\end{equation}
where $R_j$ is the large-slot block of the inverse in grade
$j$. With two eliminations using all $2d$ matrices forces $d$
factors, since each uses at most two by Lemma~\ref{lem:five}.
Each therefore has valuation one. Use $d$ copies of $\mathcal B$
with
the inverse of $A_\circ$ on the regular block between them
and endpoints on $H$. Sum over all orders in both products.

\paragraph{The active spaces.}
With two groups per factor, choose the right group of factor
$l$ and left group of factor $l+1$ on a nonsingular $N$-minor
of $R_{a+l}$. The disjoint minors of size $\gg M_*$ proved above
allow these choices successively, since we use $o(M_*)$ slots.
Sample the first left group and the last right group from
the remaining slots. The distance bounds and hypergeometric
tails give $\gg N$ nonzero coordinates there for every nonzero
vector in the combined label space, also after adding the
constant one in the quartic case. The union bound costs
$p^{O(b)}=\exp(o(N))$.

After differencing the random matrix in each factor is uniform
on a space containing all wedges between the active left and
right coordinate spaces, restricted to even weight in the
quartic case. Indeed on multiplying by $u_i v_j$ and summing,
the terms in $E_\star$ disappear for even $u,v$.
Except with probability $\exp(-\Omega(N))$, both outside
spaces map onto the dual endpoint space and all designated
inverse pairings have active rank $\gg N$. The first assertion
uses distance and a union bound. For the second, retain at
least $N/3$ rows and choose independent columns on those rows.
Independently retaining at least $N/12$ of the latter suffices.
Imposing even weight loses at most two ranks.

With five groups per factor, each outer group has $\gg N$
active slots and $\gg N$ middle triples are wholly active,
except with probability $\exp(-\Omega(N))$. For the latter use
independence with success probability $1/8$. Absorb nonzero
bit differences in either matrix. The lists of active
$a_{\star i}$ and $a_{\star j}$ span a direct sum across all
factors by independence of the pool labels.

With the same error each span maps onto $H^*$, and on
annihilating $H$ successive spans have inverse pairing of
rank $\gg N$. Indeed conditional on nullity $b$ the radical is
uniform, so the first assertion costs at most $3^{b-\Omega(N)}$.
The inverse on the dual quotient is a uniform symplectic form.
On $o(L)$ independent vectors its upper entries are independent
uniform up to error $3^{-\Omega(L)}$. Send them successively
to random independent vectors in a fixed symplectic space.
Excluding the previous span costs $3^{-\Omega(L)}$ per step,
and otherwise all pairings with earlier vectors are uniform.
A rectangular block with both sides $\gg N$ then has the
required rank by testing dependence on a short row block.
Markov discards first forms of mass $\exp(-\Omega(N))$ to give
the same type of error over the bits conditionally, before
choosing the basis in \eqref{eq:columns}.

\paragraph{A single surviving product.}
For independent uniform vectors and square matrices of size
$D$, the bias of $v^tM_r\cdots M_1u$ is at most $(r+1)p^{-D}$,
by testing when the product on $u$ first becomes zero.

In either construction, use the two outside spaces to lift
the dual basis vectors selecting the chosen column and row.
At every internal junction choose lists of
$D=\lfloor M_*/Q^6\rfloor$ vectors on its two sides which kill
the endpoint space and have identity pairing across the
junction under its specified inverse. Make different junctions
orthogonal in both orders for every inverse used. This is
possible successively. At each choice the lost rank is at most
$O(b+sD)=o(N)$, and a nonsingular minor permits a change of
basis. In the five-group case the inverses here are taken
on the annihilator of $H$.

With one elimination restrict each matrix to the span of the
wedges between its lists, taking the two outside lists of
length one. With two eliminations retain $D$ active middle
triples, set the other rows of both matrices to zero and
restrict each retained row to the corresponding list span.
Thus each forward map is a product of two uniform matrices
with common inner dimension $D$. Only the selected ends can
pair with basis vectors.
Reversal is excluded by $j>i$.
From the first end the only unused factor with a nonzero
contraction is the next one, by orthogonality of different
junctions. Induction forces the forward order. The phase is
therefore one nonzero multiple of a product of the displayed
kind with $d$ or $2d$ independent arguments. A sole
argument gives a nonzero linear form of bias zero.

Consequently the mean of every nonconstant character is
bounded by
\[
 \eta\ \le\
 \left(\exp(-\Omega(N))+O(Y^{-c})+2d\,p^{-D}\right)^{1/2^{wd}}
       \le \exp(-c D/2^{wd}).
\]
The endpoint test kills any other initial grade. By \eqref{uniform},
$D/2^{wd}\gg B_{\rm eff} RQ^2$ and $skb\ll B_{\rm eff} R/Q$. Since $B_{\rm eff}\ge R$,
the term $p^{skb}\eta$ is negligible.
Lemma~\ref{lem:columns} gives \eqref{uniform}. For density one alone one can instead fix $s$,
use two columns, pass to the limit in the height, then let
$s\to\infty$.

\subsection{Cubic twists with two nontrivial characters}\label{sec:silent}
Here we avoid the inverse blocks entirely. We give the argument
at both depths of Theorem~\ref{unif}. At the ordinary depth
keep $R=k Q^2$ and take $\log\log Y=Q^4$ in
Section~\ref{sec:support}. At the longer depth use
\[
       s=s^\dagger=\lfloor c_0 L/Q\rfloor,\qquad
       R=\delta\sqrt L,\qquad \log\log Y=\epsilon L,
\]
with $\epsilon,\delta,c_0>0$ successively sufficiently small,
independently of $k$. We take $c$ in \eqref{eq:strong}
smaller still.
In either case $R^2/L$ is as small as needed. The exponential
moments there give $|S|\ll R^2+\log\log Y$ and
$\omega(u)=zL+O(\sqrt L R)$ outside probability
$O(\exp(-c_1R^2))$, also in integer order with $z=1$.
The one-prime argument of Section~\ref{par:conedata} still
applies since $3^{O(|S|)}$ is absorbed by the exponential
saving. Thus $b\ll\sqrt L R$ by \eqref{eq:cubicmoment}.
At the longer depth all these discarded probabilities are
$\exp(-\Omega(L))$.

\paragraph{Sampling.}
Use $n=\lfloor zL/16\rfloor$ slots $U$ with
$\alpha(\sigma)=\beta(\sigma)=-1$, and two disjoint lists of
$n$ completely split slots, available by concentration.
Give the first $\lfloor n/32\rfloor$ slots of $U$ alphabet
size $A$ and the rest $\lfloor A^{1/4}\rfloor$, where
\[
           A=\left\lfloor\exp\left(
                   \frac{\log\log Y}{20(s+1)}\right)\right\rfloor .
\]
Thus $A\ge n^{100}$ and $(CL A)^{2s+5}=o(\log Y)$.
Indeed at the longer depth take $c_0<\epsilon/10^4$ and use
$sQ\le c_0L$.
Draw distinct candidates $q_i^j$ for the letters $j$ at slot $i$,
starting at zero, with one candidate elsewhere. Impose the
original table on every cross edge. Each vertex has the required
law up to $O(Y^{-c_2})$ by Lemma~\ref{lem:edges}. Indeed with
an arbitrary bounded test on that vertex expand only the extra
edge conditions. A nonzero frequency leaves an edge with one
endpoint off the vertex, so freezing the rest leaves separate
weights. The reciprocal atom cost is $\exp(O((LA)^2))=Y^{o(1)}$.

Freeze all primes except the completely split slots.
Use one group with \emph{all} candidates satisfying the
edges to frozen primes. Choose its complement, generators,
words and prime lifts as in Section~\ref{sec:acompare},
before selecting a tuple or making any further partition.
Use the variables $\one_{\{j\}}$ of a nonzero letter $j$ at
slot $i\in U$ and write
$z_{ij}=e_i\kappa(q_i^j/q_i^0)$.
Index a monomial by a set $I$ of such pairs with distinct slots.
Its coefficient is the mixed difference from the zero letters.
There are neither variables of inertia nor rows at $U$, even
integrally, by the two negative signs.
On the other generators the action is unchanged and the
values assigned to a free cocycle are constant. Indeed
each $z_{ij}$ is zero at $S$ and the active places outside $U$,
and on the old global generators. Thus only action differences
on fixed words occur, giving
\begin{equation}\label{eq:silentorder}
            \operatorname{ord}\Delta_I\ge |I|
            \qquad(I\ne\varnothing).
\end{equation}

\paragraph{Global cocycles for the leading differences.}
Use the algebra
\[
 \mathcal R=\F_3[X_{ij}]/(X_{ij}X_{ij'},\ X_I:|I|>2s),
 \qquad X_I=\prod_{(i,j)\in I}X_{ij},
\]
killing products on one slot also for $j=j'$.
Write $g_0$ for the substitution $X_{ij}\mapsto\omega(g)X_{ij}$.
For each starting grade $a$ use the action
\[
       g\cdot v=\chi_a(g)\prod_{i,j}(1+z_{ij}(g)X_{ij})\,g_0(v).
\]
This is an action by the cocycle identity and $X_{ij}^2=0$.
For any residual source class $r$ on that grade there is a
global cocycle $C^a(r)$ for this action with constant term $r$
and every positive coefficient zero on the free generators and
on the complement.

Lift by total degree. At degree $j$ the obstruction in
$H^2(\Q,M_{\chi_{a+j}})$ is locally zero. The action splits by
monomials at $S$ and the support of $r$. At $U$ the dual line
has no invariants, and elsewhere use unramified lifting.
Restriction to $F$ and Brauer injectivity suffice. Remove extra
inertia by the sections of Section~\ref{par:conedata}, normalize
on the complement and cancel positive-degree values by the
Frattini basis. This is possible also at source primes where
all $z_{ij}$ vanish. At $U$ inertia already has zero value since
its stabilizer sign is positive and both grades are negative.
This determines the cocycle uniquely, ramified for
$r=r_q^{\chi_a}$ only at $S,q$ and the candidates in $U$.

Up to a fixed grading unit, the leading map in
\eqref{eq:silentorder} is the evaluation of $[X_I]C^a(r)$
on the comparison words. To verify this, identify successive
quotients by consecutive powers of $\pi$. The first difference
of each twisting action at $g$ is $z_{ij}(g)$ times a fixed
unit, absorbed by scaling $X_{ij}$. In the product rule for
the cocycle on a word $gg'$ the switches in $I$ must split
disjointly between the action at $g$ and the value at $g'$.
Each repeated switch would raise the order. The sign on a
value of degree $j$ is $\chi_a\omega^j$. This is precisely
the cocycle rule above, with the same generator values.
All subtracted local terms are constant.

\paragraph{An enlarged edge table.}
For each pair of distinct completely split slots take in
one orientation the two entries in $\mathcal R$
\[
     C^a(r_q^{\chi_a})(\operatorname{Frob}_l),
                   \qquad a=0,1 .
\]
Take the orientation from the first list to the second
between the two lists. All other evaluations needed in
\eqref{eq:silentorder} depend on at most one unfrozen prime.
Record them individually, including the restrictions at $S$.
The reverse entries are then determined. In degree $d'=|I|$
pair with the reversed cocycle starting at $b=1-a-d'\bmod 2$,
substituting $-X_{ij}$ for $X_{ij}$ in the latter. Taking the
$X_I$ coefficient of the product is equivariant into $\mu_3$
since the twisting factors cancel. Reciprocity for the cup
therefore identifies the two coefficients up to the factor
$(-1)^{d'}$ and a known sum at $S$. Indeed the inertia values
at $q,l$ are in degree zero alone. At $U$ both restrictions
vanish by the stabilizer signs, or inductively by local
$H^1=0$ and complement normalization.

The positive coefficients in this table are jointly uniform
up to relative error $O(Y^{-c_1})$ on every atom after the
individual records and original table are fixed, outside
an exceptional set of the same order. To see this put
\[
          F'=F\big(\sqrt[3]{q_i^j/q_i^0}:i\in U,\ j>0\big).
\]
Every remaining prime splits completely in $F'$ since each
ratio has trivial cubic residue there by the table.
On $G_{F'}$ the displayed cocycles are homomorphisms.
Count their constant terms only once, as old edges.
Any nonzero frequency in a single edge, allowing all its
old and new entries, distinguishes two sources $q\ne q'$ on $G_{F'}$. Indeed inertia at $q$
vanishes on the other source. The chosen complement acts diagonally on constant
terms, separating $\alpha,\beta,1,\omega$. On either new
line conjugating by inertia at $q_i^j$, $j>0$, and subtracting
acts as multiplication by $c_{ij}X_{ij}$, $c_{ij}\ne0$.
Iteration spans every monomial.

Apply the second moment of Lemma~\ref{lem:edges} over prime
ideals of $F'$ with the fixed lift at $l$.
Here $[F':\Q]\le4\cdot3^{nA}$ and each difference character
needs at most a cyclic cubic extension over $F'$. Its log
discriminant is $\exp(O(LA))$ by the local different bound
at $O(LA)$ primes through $2T$. The huge candidate set adds
no ramification by the support property proved above. Thus
\cite[Theorem 1.1]{LO} under \cite{ERH} costs
$\sqrt{H_l}\exp(O(LA))$ and the diagonal costs at most
$H_l[F':\Q]$ per source.

All additional records together use
$O(L^5(CL A)^{2s})=o(\log Y)$ field coordinates.
After freezing, partition each remaining slot by its incident
edges to the frozen vertices and its individual records.
Discard sets smaller than $H_lY^{-1/16}$ at total cost
$Y^{-1/16+o(1)}$ in the initial product, also after dividing
by the original enlarged graph probability. On retained sets
Fourier inversion on the remaining edges gives the asserted
joint uniformity, since all atom costs are $Y^{o(1)}$.

\paragraph{The highest coefficients.}
Write $M$ for the eliminated matrix of \eqref{eq:elim}.
For $1\le h\le2s$, take its image modulo maps of order
$h+1$. This finite additive group has log order
$O((h+1)b^2)$. By \eqref{eq:silentorder} the image has degree
at most $h$ in the letter indicators, and degree-$h$
coefficients take values in the order-$h$ graded piece.

Condition on the enlarged table through degree $h-1$. At
degree $h$ every product in \eqref{eq:elim} with at least
two factors $Z$ is known. Indeed to have order $h$ the
factors must partition the $h$ slots into nonempty parts,
with order equal to the size of each part. Constant $Z$
costs a step and the other maps contribute only their graded
parts, fixed by the original table.

For $|I|=h$ let $\xi_I$ be the $X_I$ entries between the two
split lists, conditioning also on the other entries at degree $h$.
Only the direct term uses $\xi_I$. Thus at vertex $v$ we have
\begin{equation}\label{eq:adaptedphase}
 M(v)\pmod{\text{order }h+1}
   = P(v)+\sum_{I(v)=1}(D_I+T_I\xi_I),\qquad \deg P<h ,
\end{equation}
with $D_I,T_I$ fixed by the conditioning and $T_I$ linear. The $\xi_I$ are
independent uniform up to the stated error. No independence
of $P$ is asserted.

For any ordered homogeneous basis of $K_0\oplus K_1$, every
nonzero frequency on the strictly triangular entries of the
order-$h$ piece, using weights $a,b$ with $a+b+h$ odd,
pulls back nontrivially by every $T_I$. Indeed on the two
split lists a pair contributes the outer product of its labels
plus a reversed term, up to fixed grading units, absorbing
$e_qe_l$ in the labels. The source supplies inertia and the
projection pairs the unramified discrepancy with opposite
inertia. In one chosen starting grade select an ordered pair
of nonzero frequency. The two injective combined label maps
give dual linear combinations on the lists selecting its first
and second vector respectively. They kill all other products,
since the reverse pair is absent by triangularity.

\paragraph{Cancellation with unequal alphabets.}
An indicator monomial specifies one nonzero letter in each
of a set of slots. Include the empty monomial.

\begin{lemma}\label{lem:alphabet}
Take $m=\lfloor n/32\rfloor$, $\ell=n-m$ and independent
uniform letters $v=(y,z)$ on $m,\ell$ slots of alphabet
sizes $A,B=\lfloor A^{1/4}\rfloor$ respectively, starting at
zero. Suppose $1\le h=o(n)$ and $A\ge n^{100}$.

For each degree-$h$ indicator monomial $I$ take an independent
uniform variable $\xi_I$ in a finite abelian group.
Let $U$ be a finite abelian group with $\log|U|\le n^4$.
For every vertex $v$ and $u\in U$, fix a complex
weight $w_v(u)$ of modulus at most one and nontrivial
characters $\lambda_{v,I}(u)$ on the groups of the $\xi_I$.
Then
\[
 \E_\xi\sup_{\deg P<h}
 \left|\E_v w_v(P(v))\prod_{I(v)=1}
        \lambda_{v,I}(P(v))(\xi_I)\right|
                     \le \exp(-\Omega(n\log A)),
\]
where $P$ ranges over indicator polynomials with coefficients
in $U$.
\end{lemma}

\begin{proof}
Put $r=h-1$. A mean above $A^{-m/16}$ gives a set $S$ of
at least $A^{7m/8}$ prefixes $y$ on each of which the absolute
$z$-mean exceeds $A^{-m/8}$. We extract many independent
tests with few possible lower terms.

Choose a set $J$ of prefix positions and restrict each
outside position to $B$ letters. Maximize
$|D|A^{-13|J|/16}$, where $D$ is the projection onto $J$
of the remaining points of $S$. Taking all positions first
shows $|J|\ge m/3$. In each direction $i\in J$ the fibers
of size $u\le A^{2/3}$ contain altogether $O(A^{-1/16}|D|)$
points. Indeed moving $i$ outside and taking a random $B$-set
hits each such fiber with probability at least $Bu/(2A)$,
while the new projection has size at most $A^{-13/16}|D|$.

Delete points with a zero in $J$, then repeatedly delete
nonempty fibers of current size below $\sqrt A$.
In each direction the originally small fibers cost the bound
just proved. Each originally larger fiber loses at most
$1+\sqrt A$ points to deletion in its own direction,
including the initial zeros. Thus the total loss is
$O(m A^{-1/16}|D|)$ and a nonempty set remains.

Keep $r$ positions of $J$ and fix the others through a surviving
point. For each of the resulting $t$ points choose one extension
in $S$ respecting the outside restrictions. Each prefix is
distinguished by the indicators on the kept positions.
Projection away from any
$d$ of these positions leaves at most $t A^{-d/2}$ distinct
values, since each missing coordinate can successively be
filled in at least $\sqrt A$ ways.

On this list the part of $P$ independent of $z$ takes at
most $|U|^t$ possible restrictions. Any other monomial missing
$d$ of the kept positions uses at most $d$ further slots, each
taking at most $B$ letters. Hence the number of restrictions
including that part is at most
\[
         |U|^{\,t\left(1+\sum_{d=1}^r
              \binom rd A^{-d/2}(2nB)^d\right)}
         \le \exp(2tn^4).
\]
This counts the indicator functions themselves over any
coefficient group.

Fix such a list and a restriction. Take the $2a$-th power
of each absolute $z$-mean, $a=n^5$, multiply and average
over $\xi$. If a nonzero letter appears just once in a $z$
slot among the $2a$ samples for one prefix, use its indicator
times the indicators on the $r$ kept positions of that prefix.
Its variable occurs just once in the entire product, with a
nontrivial character, so the contribution vanishes. Without a
singleton at most $a$ nonzero letters occur in each slot, at
probability at most
\[
       B^{-2a}\sum_{j=0}^a\binom{B-1}j(j+1)^{2a}
                      \le B^{-a/2}.
\]
The chance that all $t$ means are large is therefore at most
$A^{mat/4}B^{-\ell at/2}$. Sum over at most $A^{mt}$ lists
and the indicated restrictions, then over $t\ge1$. This proves
the claim, also for $r=0$ with one prefix.
\end{proof}

\paragraph{Tests depending on lower digits.}
Fix the original table. In \eqref{eq:adaptedphase} allow a
weight of modulus at most one and a nonzero triangular
frequency in any homogeneous basis, all chosen as functions
of the lower digits of $M$, that is, its reduction modulo
order $h$. Evaluate the corresponding order-$h$ digits using
fixed representatives of the lower digits. Changing representatives
can be absorbed into the weight. These choices are functions
of $P(v)$ alone. Indeed the whole top sum lies in order $h$.
In particular any lifts of the basis used to take these digits
may be chosen from lower data. Only their first grades act on
the top sum.

Apply Lemma~\ref{lem:alphabet} with coefficient group the
matrix quotient in \eqref{eq:adaptedphase}, of log size
$O((h+1)b^2)\le n^4$. The contribution from $P$ itself
and the fixed $D_I$ goes into the weight. The preceding
nonvanishing gives the characters in the lemma for every
choice of lower digits, extending arbitrarily off the admissible
ones. Averaging the vertex mean thus costs
$\eta=\exp(-\Omega(L\log A))$.
The supremum absorbs all dependence of lower coefficients on
the exposed terms. Total variation errors are added after this
bounded test.

For \eqref{uniform}, apply this estimate in
Lemma~\ref{lem:columns} and Appendix~\ref{sec:law}. A nonzero
character in \eqref{eq:columns} has last visible order
$h=\max(2(\max(a,b)+j-1)+1-a-b)\le2s$ over entries of
weights $a,b$ and conductor $3^j>1$.

\paragraph{Successive forms at the longer depth.}\label{par:successive}
For $s=s^\dagger$ we prove Theorem~\ref{T:joint} directly, using
Proposition~\ref{P:exact} and the lattice model \eqref{eq:model}.
At each order $h$ compare the joint history through $B_h$
with the history through $h-1$ followed by a fresh uniform form.

By Proposition~\ref{P:exact} the earlier forms, the spaces
$H_{a,h}$ and a choice of surviving lifts of their bases are
determined by $M$ modulo order $h$. In these bases the new
form has independent coordinates in the model, alternating
within grades for odd $h$ and rectangular across grades for
even $h$. In arithmetic use the digits of the proposition.
Any nonzero frequency on those coordinates is a triangular
test of the preceding kind, by extending the bases and ordering
the grades appropriately. This uses only the fixed grading
units. The history and forms have intrinsic table labels, so
the vertex law applies to their joint tests.

For a test bounded by one, expand in the new form alone.
The constant term is exactly the expectation after the fresh
step. Each remaining Fourier coefficient is a function of
the history, of modulus at most one. If the possible forms
have at most $N$ coordinates, enumerate the nonzero frequencies
in each history and pad the lists with zero weights. Thus the
total variation cost of the step is $O(3^N\eta)$.

At $h=1$ keep $R,Y$ and the original table, using $s=1$
only in the alphabet size and enlarged records, so that
$\log A\asymp\epsilon L$. Here
$N\le b^2\ll\delta^2L^2$, absorbed by $\eta$ for small
$\delta$. Thus the first radicals have total dimension at most
$R$ except with probability $\exp(-\Omega(L))$ in both laws,
by the uniform alternating radical count and this first
comparison. Stop on that exceptional history.
At every remaining step use the depth $s^\dagger$ alphabet.
Then $N\le R^2=O(L)$ and $\eta\le\exp(-\Omega(LQ))$.
Iterating by contraction of total variation under a common
transition and restoring discarded tables gives total error
$\exp(-\Omega(L))$, at most $3^{-4cL}$ for small $c$.
Since $s^\dagger\ge2s_*$ and $k^2s_*\le cL$,
the model column count of Lemma~\ref{lem:columns} now gives
\eqref{eq:strong}, also at every smaller precision.

\section{Counting by conductor}\label{sec:ded}
At every varying prime outside the fixed $S_0$ the conductor
exponent is two. Indeed a good curve acquires a nontrivial
tame scalar twist on each CM eigenline of an auxiliary Tate
module, with no inertia invariants. Thus after fixing local
classes $\delta$ on $S_0$ we have $N(E)=C(\delta)u^2$.
With the exponents at $S_0$ and the sign fixed, counting by
conductor amounts to taking $T=\sqrt{X/C(\delta)}$ in
Theorem~\ref{unif}, $z=2$ or $3$ respectively, independent
uniform exponents, and conditioning on the prescribed unit classes. For quartics a positive
fraction of the exponents are two except with negligible
probability, so we use the fourth row there.

To see that this conditioning costs only a bounded factor, let
$A$ be the product of the fixed local unit groups modulo the
corresponding powers. Prime residues in $A$ are uniform on the
large intervals up to negligible error, by the Chinese remainder
theorem. Even conditional on a typical support, the product of
the assigned powers is asymptotically uniform. In fact for
each nontrivial character of $A$, a positive proportion of
the primes have nonidentity character value, and averaging
the exponent there costs a factor $1/2$ or $1/3$ in absolute
value, respectively. The assertion follows by Fourier inversion,
with negligible exceptional probability.

For cubics the root number is
$\epsilon_d(\delta)\chi_{-3}(u)$ by
\cite[Proposition 6.1]{ABS}. The quadratic sign at a large
prime is independent of its unit data of exponent three.
For quartics, at an odd prime of exponent two the parity
contribution is $\chi_4(p)=(-1/p)$, and at odd exponents it
is one. Indeed by the isogeny ratio and finiteness the rank
modulo two is $\sum_v(\dim W_{1,v}-1)$.
The rational kernels have the same size. The two point
cokernel sizes multiply to $2^{r+2}$, and the ratio of the
two finite $\Sha$-kernel sizes is a square by adjointness
under the perfect pairings. This proves the parity assertion
using local duality and the local calculation in
Section~\ref{sec:Qshortres}. At an exponent-two prime, replacing
its residue by its negative at two and keeping all other
specified residues fixed preserves the local classes and
reverses the sign. Such a large slot exists outside a negligible
exception. This proves sign balance, hence Theorem~\ref{main}.

\begin{corollary}[A uniform conductor]\label{fiber}
Choose a distinct conductor $N\le X$ uniformly among the
values in the given family. Within that conductor the fraction
satisfying full BSD tends to one in probability. The expected
fraction of rank at least $k$ satisfies \eqref{rate}.
In the quartic family the fraction of rank one tends to $1/2$
in probability. For $x^3+y^3=n$ it has limiting masses
\[
 \frac{1}{4+3\sqrt3}
 \left(\frac{3\sqrt3}{2},\,4,\,\frac{3\sqrt3}{2}\right)
                  \quad\text{at}\quad 0,\ \tfrac12,\ 1 .
\]
\end{corollary}
\begin{proof}
Use $z=1$. For each attainable $C$, almost every support
realizes every local specification giving $C$, with
asymptotically equal counts by the preceding Fourier argument.
The part $C$ is recovered from $N$ at the fixed primes.
Thus its limiting weight is proportional to $C^{-1/2}$ by
the squarefree count, and the expected exceptional proportion
is bounded by the $z=1$ estimate summed over the finitely
many specifications. It remains to compute signs for the last
two assertions.

\paragraph{Quartic fibers.}
Separate the exponents at fixed odd primes. For
$D=2^eD_{\rm odd}$, $v=D_{\rm odd}\bmod16$ signed,
$u=\prod_{p\mid D_{\rm odd}}p$ and $\chi_4=(-1/\cdot)$, let
$d_e(v)$ be the dyadic descent dimension on $G_{-4D}$. Then
\[
 N(G_D)=2^{f_e(v)}u^2,\qquad
 w(G_D)=\chi_4(u)\,\chi_4(v)\,(-1)^{d_e(v)} .                 \tag{Q1}\label{qsign}
\]
The vectors use increasing odd residues modulo sixteen.
\[
\begin{array}{c|c|c}
 e& f_e(v) & d_e(v)\\ \midrule
 0&(5,6,5,6,5,6,5,6)&(2,2,1,3,1,2,2,3)\\
 1&8&1\\
 2&f_0(-v)&3-d_0(-v)\\
 3&8&2
\end{array}
\]

At two translate $x$ by one for odd $D$. Then $a_6=1-D$
gives type II at $3\bmod4$ and $v_2(b_8)=2$ gives type III
at $1\bmod4$. For $e=1$ use the original model with
$v_2(b_8)=2$, type III. The discriminant valuations six and
nine give $f_e$ by \cite{Tate}. The isogenous parameter $-4D$
handles $e=2,3$.

Descent uses $x$ on $y^2=x(x^2+4D)$ and $D$ at $(0,0)$.
For $D$ odd, odd $x$ gives the class $5$, and $x=5$ works. Negative valuations give squares and valuations at least two reduce to nonpositive ones under $x\mapsto 4D/x$. For $x=2w$, $w$ odd, the class of $2\sqrt{-D}$ occurs for $D\equiv7\pmod 8$, and there is no solution for $D\equiv3\pmod8$. For $D\equiv1\pmod4$ one needs $w(w^2+D)\equiv2\pmod{16}$, possible exactly for residues $1,13$. Together with the dimensions of the generated unit classes this gives row zero. At $e=1$ the only classes are $1,D$ by valuations. Local duality supplies the remaining two rows.

For the sign formula use the parity calculation above. The
infinite contribution to the sum is $-\one_{\{D>0\}}$.
The odd-prime product is $\chi_4(u)\chi_4(|D_{\rm odd}|)$,
which gives \eqref{qsign}. For each conductor exponent at two
exactly half the allowed $(e,v)$ have each value of
$\chi_4(v)(-1)^{d_e(v)}$, even with $e$ fixed. The variable
$\chi_4(u)$ is common to the fiber. This gives the asserted
half.

\paragraph{The Fermat cubic.}
For $F_n:x^3+y^3=n$ set $u=\prod_{p\ne3,\,p\mid n}p$,
separating the exponent at two. Write $N=3^fu^2$,
$w=\epsilon\chi_{-3}(u)$ and take the unit part at three.
\[
\begin{array}{c|c|c|c|c}
 v_3(n)&\text{unit modulo }9&\#\text{ classes}& f&\epsilon\\ \hline
 0&\pm1&1&3&+1\\
 0&\pm2&1&2&-1\\
 0&\pm4&1&3&-1\\
 1&\text{all}&3&5&+1\\
 2&\text{all}&3&5&-1
\end{array}
\]
The signs are the Birch--Stephens formula as recorded in
Das--Jha, (0.1)
(\href{https://arxiv.org/abs/2508.05361}{arXiv:2508.05361}).
Use the isogenous $y^2=x^3+16n^2$. At two we have good
reduction via $y^2+y=x^3+(n^2-1)/4$ for odd $n$ and a tame
cubic twist otherwise. At three the discriminant valuations
$3,7,11$ give minimality. For units translate by $-1$. Then
$a_6=16n^2-1$ has valuation one except at $\pm2\bmod9$,
where $v_3(b_8)=2$, giving types II and III respectively
by \cite{Tate}. Otherwise $v_3(b_6)=2,4$ gives IV and
$\mathrm{IV}^*$ respectively, the auxiliary cubic being $t^3$
modulo three in the latter case. Apply Ogg's formula.

The layers $9u^2,27u^2,243u^2$ therefore have weights
$3\sqrt3,3,1$. In the last two the fraction with negative sign
tends to $1/2$. In the first it is zero or one according to
the common sign, fair over supports.

\end{proof}

\section{Two rational cubes}\label{sec:cubes}
Write $R(n)=1$ if $n=x^3+y^3$ with $x,y\in\Q_{>0}$, and
$R(n)=0$ otherwise. All density statements in this section
are unchanged if arbitrary rational summands are allowed.
Put $\rho_*=(\log_2 3)/5$ and $L=\log\log X$.

\begin{theorem}\label{T:cubes}
For a uniform integer $1\le n\le X$ the limiting law is
\[
\begin{array}{c|cc}
          &R(n^2)=0&R(n^2)=1\\\midrule
 R(n)=0&9/26&2/13\\
 R(n)=1&2/13&9/26
\end{array}
\qquad
 R(n)\mathbin{\oplus} R(n^2)=\one_{3\nmid v_3(n)}
\]
where $\oplus$ is addition modulo two. Each table entry has
error at most $L^{-\rho_*+o(1)}$, and the identity holds
outside an exceptional set of at most this proportion.
Each entry of the table changes by at most this error if one
also requires full BSD for $F_n$ and $F_{n^2}$.
In every row or column involving a representation we may require
infinitely many positive representations.

More generally in each of the following orders the diagonal
entries are $(1-\delta)/2$ and the off-diagonal entries
$\delta/2$ in the limit.
\[
\begin{array}{lc}
\toprule
 \text{Sampling rule}&\delta\\\midrule
 \text{Integers, also restricted to cube-free integers}&4/13\\
 \text{Cube-free parameters ordered by the conductor of } F_n&2/(4+\sqrt3)\\
 \text{Distinct conductors, then uniform within the conductor}&1/(4+3\sqrt3)\\
 \text{Squarefree integers}&1/4\\ \bottomrule
\end{array}
\]
\end{theorem}

\begin{proof}
The isomorphism from $x^3+y^3=n$ to $F_n:Y^2=X^3-432n^2$
has coordinates $X=12n/(x+y)$ and $Y=36n(x-y)/(x+y)$.
Unless $n$ or $n/2$ is a cube, $F_n(\Q)$ has trivial torsion.
At good $p\equiv5\bmod36$ the reduction has order $p+1$ by
bijectivity of cubing. Torsion thus has order dividing six
(for each $\ell\ge5$ impose also $p\equiv1\bmod\ell$).
Now use $X^3=432n^2$ for two-torsion and
$3X(X^3-1728n^2)=0$ for three-torsion. Since the real curve
is a circle, multiples of a non-torsion point are dense, giving
infinitely many positive representations. Torsion exceptions for
$n,n^2$ cost $O(X^{1/3})$ integers or boundedly many cube-free
parameters.

Hence representation agrees with the negative sign up to the
stated error by Theorem~\ref{main} and the isogeny to $C_{16,n}$.
For conductors apply Theorem~\ref{unif} also after inverting
all varying exponents before local conditioning, using
Appendix~\ref{sec:moments} for within-conductor draws.

Let $\chi=\chi_{-3}$, $a=v_3(n)$, $m=n/3^a$. Denote by
$\epsilon_j(m)$ the last column of the Fermat table in
Section~\ref{sec:ded} for $j=a\bmod3$. Removing cubes and
comparing the prime factors of $m$ gives
\begin{equation}\label{eq:localword}
 w(F_n)=
 \underbrace{\epsilon_{a\bmod3}(m)\chi(m)}_{\text{at three}}\,
 \prod_{p\equiv2\bmod3}
       (-1)^{\one_{\{v_p(n)\bmod6\,\in\,\{2,3,4\}\}}}.
\end{equation}
Indeed at an inert prime the exponents in the sign and in
$\chi(m)$ have parities $\one_{3\nmid v_p(n)}$ and $v_p(n)$.
In the original support formula, squaring preserves every
factor away from three and interchanges the last two rows
there. This proves the exclusive-or rule.

For integers the unit at three is uniform and changing its sign
flips \eqref{eq:localword} without changing $a$. Independence
of the prime data follows by the Chinese remainder theorem
with a summable error since the product needs only prime squares.
More precisely, keep $p\le y=c\log X$ and their valuations below
$\lceil 2\log y/\log p\rceil$, recording two more digits at three.
The modulus is $\exp(O(y))\le\sqrt X$ for small fixed $c$.
Discarding larger valuations and larger prime squares costs
$O(1/y+1/\sqrt X)$ under either uniform integers or the product
of local Haar measures. The same truncation permits squarefree
and cube-free restrictions. The relative weights of
$a\bmod3=0,1,2$ are $9,3,1$ for integers and cube-free integers,
and $3,1,0$ for squarefree integers. For the two conductor
laws the common inert sign is fair by Section~\ref{sec:ded}.
The weights of the five rows there are proportional to
$1,\sqrt3,1,1,1$ when counting curves. For distinct conductors
only the layer of weight one among $3\sqrt3,3,1$ gives different
bits. This proves the table.
\end{proof}

For a density-one set of integers $n$, exactly one or two of
$n,3n,9n$ have positive representations. Each count has
limiting probability one half. Indeed their common prime factors
away from three give the same sign, and the valuations run
through all three rows of the valuation coordinate.

\subsection{The sign of every two-point correlation}
Let $C(h)$ be the limiting mean of
$(1-2R(n))(1-2R(n+h))$ for an integer $h>0$.

\begin{corollary}\label{C:correlation}
The density of simultaneous representations of $n$ and $n+h$
is $(1+C(h))/4$. This exceeds $1/4$ precisely for
$h\equiv0,\pm1,\pm2\bmod9$ and is smaller for the other four
residues. In particular
\[
                 C(1)=\frac19\prod_{p\equiv2\bmod3}
                                  \left(1-\frac{4p}{p^3+1}\right).
\]
\end{corollary}
\begin{proof}
By \eqref{eq:localword} and truncation, $C(h)$ is a product of
local correlations. Write $\tau_j=-1$ for $j\bmod6\in\{2,3,4\}$
and $\tau_j=1$ otherwise. For an inert prime with $t=v_p(h)$
the factor is
\[
     1-4(1-1/p)\sum_{\substack{j>t\\\tau_j\ne\tau_t}}p^{-j}.
\]
Indeed unequal valuations have smaller one $t$. This factor is
positive, since for $t=0$ it is $1-4p/(p^3+1)$ and for $t\ge1$
the mass subtracted is strictly less than $4p^{-t-1}\le1$.
The infinite product is positive as well.

Let $g(x)$ be the factor at three in \eqref{eq:localword}.
For $3\nmid h$, on residues $r\bmod9$ use the means
\[
 \bigl(\E[g(x)\mid x\equiv r\bmod9]\bigr)_{r=0}^8
                   =(0,1,1,1,-1,1,-1,-1,-1).
\]
Only the zero residue is nonconstant and both arguments cannot
lie there. Taking the circular autocorrelation gives $1/9$ at
$\pm1,\pm2$ and $-1/3$ at $\pm4$. For $3\mid h$, $9\nmid h$,
the mean product on units is $-1/3$ by the same list.
On multiples of three divide both arguments by three.
The new sign on units is $\chi_{-3}$, and on nonunits has
mean zero by oddness. The conditional product mean is again
$-1/3$. For $9\mid h$ the signs agree on all units, so the
factor is at least $1/3$. This proves the assertion using
the fair marginals.
\end{proof}

\subsection{Consecutive integers}
Formula \eqref{eq:localword} gives much more than the marginal
densities. Evaluate its right side on
$\xi\in\widehat{\Z}=\prod_p\Z_p$ with product Haar measure,
and write $B(\xi)$ for its negative-sign bit. Only finitely
many primes contribute almost surely. Let
$\delta(w)$ be the probability of a word $w$ on
$B(\xi),\ldots,B(\xi+k-1)$. We can also take words of pairs,
using as second bit at $x$ the first bit plus
$\one_{3\nmid v_3(x)}$ modulo two.

\begin{theorem}\label{T:words}
Every binary word of length $k$ has positive natural density in
$R(n),R(n+1),\ldots$. For words of pairs
$(R(n+i),R((n+i)^2))_{0\le i<k}$ the exact criterion for
positive density is that their exclusive-or word occur as
$(\one_{3\nmid v_3(x+i)})_{0\le i<k}$ for some $x\in\Z_3$
with all $x+i\ne0$. In either model the density is $\delta(w)$.
The total variation error for uniform starts $n\le X$ is
$\ll kL^{-\rho_*+o(1)}$ for $1\le k\le X$.

For single-bit words, as $k\to\infty$,
\begin{equation}\label{eq:wordcost}
 -\log\min_{w\in\{0,1\}^k}\delta(w)
     =\tfrac k2(\log k+2\log\log k)+O(k).
\end{equation}
Each constant word attains this estimate up to $O(k)$.

More precisely, let $G_w$ require the prescribed representations,
minimal ranks and full BSD at all tested curves. For any admissible
word of single bits or pairs of length $k=o(L/\log L)$, with
$k_a$ entries equal to $a$ counting both coordinates if present,
\begin{equation}\label{eq:relativeword}
 \left|\frac{\PP(G_w)}{\delta(w)}-1\right|
    \le \big(k_0 L^{-\rho_*}+k_1 L^{-3\rho_*}\big)L^{o(1)} .
\end{equation}
Thus every admissible pattern of length $\le L^{\rho_*-\varepsilon}$
occurs by $X$ with these guarantees. For a run of representations
the length can be $L^{3\rho_*-\varepsilon}$.
\end{theorem}
\begin{proof}
Apply the same truncation once to the whole block, with a
union bound over its $k$ shifts and both powers. The truncated
vector is one function of the starting residue. The rank
exceptions for parameters through $2X$ cost
$\ll kL^{-\rho_*+o(1)}$, proving the total variation statement
and necessity. The same cost covers any failure of minimal
rank or full BSD in the block.

Retain three and the primes $p\le k$ in \eqref{eq:localword},
assuming $k\ge3$. Let $d$ be the minimum Hamming distance
between the resulting first bits and the requested first
bits, subject to the given exclusive-or word when present.
For every admissible word we claim
\begin{equation}\label{eq:distanceword}
             -\log\delta(w)=d(\log k+2\log\log k)+O(k).
\end{equation}
For the lower bound on density choose minimizing data. Fix
each residue modulo $p^{\lceil\log k/\log p\rceil+1}$,
at cost $\exp(-O(k))$ by the prime number theorem. At each
prime at most one shift can have valuation reaching the
cutoff. At three we may keep its exact valuation modulo three
and unit modulo nine by choosing the next possible valuation
in that class and specifying two more digits. Thus with the
same cost the exclusive-or word is unchanged and the distance
is at most $d+\pi(k)$, regardless of unspecified digits.

Each larger inert prime changes at most one position.
Take a pool of $2k$ inert primes in $(k,Ck\log k]$.
Assign the $j\le d+\pi(k)$ remaining mismatches to distinct
pool primes. At its assigned position require valuation exactly
two, of probability $(1-1/p)/p^2$. At every other prime
above $k$ require no square hit in the block.
The product of these last probabilities is bounded below by
an absolute constant since $\sum_{p>k} k/p^2=O(1)$.
The assignments are disjoint events and number at least $k^j$.
This gives the required lower bound and also proves positivity
for any fixed $k$ by the same construction with a suitable pool.

Conversely at least $d$ different primes above $k$ must give
square hits. Markov's inequality at $z=k(\log k)^2$ bounds
the probability by
$z^{-d}\prod_{p>k}(1+zk/p^2)\le z^{-d}\exp(O(k))$.
For $A=k\log k$ the log product above $A$ is $O(A/\log A)$
by partial summation. Below $A$ use
$\sum_{p\le A}\log(A/p)=\int_2^A\pi(t)\,dt/t=O(A/\log A)$.
This proves \eqref{eq:distanceword}.

For single bits $d\le k/2$ by averaging at three.
For a constant word the reverse bound $d\ge k/2-O(k/\log k)$
holds uniformly in the local data. To see it, truncate at
$y=c\log k$ with the valuation cutoffs in the proof of
Theorem~\ref{T:cubes}. On an unresolved residue assign the
local factor one. The resulting word is periodic of period
at most $\sqrt k$, with mean sign $O(1/y)$ by the symmetry
at three. For every start at most
\[
       \sum_{p\le y}(k/y^2+1)+\sum_{y<p\le k}(k/p^2+1)
                          \ll k/\log k
\]
positions can change. This proves \eqref{eq:wordcost}.

\emph{Keeping relative errors.}
For $m\le2X$ consider either $F_m$ or $F_{m^2}$. We can remove
one set of measure $O(e^{-cL})$ so that on any residue class
modulo $D\le e^{L^2}$ the remaining measure of rank exceptions
with sign $(-1)^a$ is at most
\begin{equation}\label{eq:cylinder}
         D^{-1} L^{-(1+2a)\rho_*+o(1)}.
\end{equation}
Here and below measures are normalized by the ambient interval.
To see this, record every large prime also modulo $D$.
In the rational torsion case we need only $\gg L$ large
primes of each splitting type and $|S|\le\epsilon L$
for sufficiently small fixed $\epsilon$. Indeed the one-prime
test and the two union bounds of Section~\ref{sec:aresidual}
still save $e^{-cL}$ and give $\dim K\gg L$. These requirements,
the repeated-power cutoff and the box conditions fail with
probability $O(e^{-cL})$ by Section~\ref{sec:support}, using
a small constant times $\sqrt L$ for its concentration parameter.
The extra records cost at most $e^{L^2}$ strings, so the thin
sets of Section~\ref{sec:edges} remain negligible even after
a union over $D$. All other table tests are unchanged.
On each retained table the form is uniform up to negligible
error. Only its radical enters the final column count.
Use the original precision with thresholds two and three,
respectively, and parity. Summing over the prescribed residue,
which is fixed on each refined table, proves \eqref{eq:cylinder}.

Put $y=L^{3/2}$. Reveal the local data of a profinite start
through $y$. At $p>y$ reveal just the primes for which some
shift is divisible by $p^2$ and the data there. At each revealed
prime specify the residue modulo $p^{2+m_p}$ where
$m_p=\max_{0\le i<k}v_p(\xi+i)$. Write $D$ for the product of
these moduli. Then
\[
       \log\E D^{1/8}\ll y\log(2k)+
                   k\sum_{p>y}p^{-3/2}=o(L^2)
\]
by $\PP(m_p\ge j)\le k p^{-j}$. Thus $D>e^{L^2}$ costs
$O(e^{-cL})$ also for integers, by the same joint truncation
through $c\log X$ as before. Each exact record has probability
$D^{-1}\prod_{p>y,\ p\nmid D}(1-k/p^2)$, uniformly
$(1+O(k/y))/D$. Dropping the conditions at unrevealed primes
leaves one residue class. For records giving the requested sign
word, the sum of $D^{-1}$ is therefore at most
$(1+O(k/y))\delta(w)$. Apply \eqref{eq:cylinder} to each shift.
The arithmetic sign word itself has mass $\delta(w)+O(e^{-cL})$
by joint truncation. Torsion exceptions are smaller still, and
$\delta(w)\ge\exp(-O(k\log(2k)))$ by \eqref{eq:distanceword}.
This proves \eqref{eq:relativeword}.
\end{proof}

Five successive integers and their squares are simultaneously
represented with positive density, since $25,\ldots,29$ have
zero exclusive-or word. Six pairs have density zero since one
of two consecutive multiples of three has valuation one.

\begin{corollary}[Simultaneous representations]\label{C:runs}
Let $k$ be large, $D_k=\log k+2\log\log k$.
For each $0\le i<k$ choose $e_i=1$ or $2$ and a positive
rational $a_i$ supported on primes $\le k$. If
$\log X\ge k(D_k+C)$ with $C$ an absolute constant, then at least
\[
                    X\exp(-kD_k/2-O(k))
\]
starts $1\le n\le X$ give infinitely many representations of
\emph{each} $a_i(n+i)^{e_i}$ by two positive rational cubes,
uniformly in all the choices. In particular one may take
$k=\lfloor\log X/(\log\log X+\log\log\log X+C')\rfloor$
for a suitable constant $C'$.
\end{corollary}
\begin{proof}
Up to cubes write the targets as $(b_i(n+i))^{e_i}$ with
$b_i$ positive integral and supported on the same primes.
A negative sign suffices by \cite{Dec}. Fix $n\equiv1$ modulo
$p^{\lceil\log k/\log p\rceil+2}$ for $p\le k$ other than three.
At three choose $n$ modulo $3^{a+2}$ with
$a=\lceil2\log k/\log3\rceil$, avoiding $3^a\mid n+i$.
For each position the sign from primes through $k$ is fair
on $3^a\nmid n+i$ by unit negation at three, also for squares
by the exclusive-or rule. The exclusions cost $O(1/k)$ in
total. Thus some choice leaves $j\le k/2+O(1)$ errors.
The combined modulus $M$ has $\log M=O(k)$.

Assign the errors distinct inert primes $q_i$ from a pool of
$2k$ in $[k\log k,C_1k\log k]$, imposing $q_i^2\mid n+i$.
Each assignment gives a progression of modulus
$m=M\prod_i q_i^2$ with
$\log m\le k\log(k\log k)+O(k)$. Put $P=e^k$.
Each progression gives $(1-o(1))X/m$ starts with exactly
the prescribed square hits for $k<p\le P$, all of valuation two.
Indeed higher powers at assigned primes cost
$\ll\sum_i(X/(mq_i)+1)=o(X/m)$. No assigned prime hits
another shift. Unassigned primes cost
$\ll k((X/m)\sum_{p>k}p^{-2}+P)=o(X/m)$.
The surviving sets are disjoint. Summing over at least $k^j$
assignments gives at least $X\exp(-kD_k/2-O(k))$ starts.

For a larger prime $p$ consider $p^2\mid n+i$. For each
assignment with $mp^2\le X$ the usual progression bound
$2X/(mp^2)$ suffices, summing to a negligible fraction.
For $mp^2>X$ count \emph{all assignments together}.
In a fixed order of the mismatches retain just the shortest
prefix of assigned primes for which
$M p^2\prod_{\rm prefix}q_l^2>X$.
For each prefix the Chinese remainder theorem leaves at most
one start. If its length is $a\ge1$, then
$(k\log k)^{2(a-1)}\le X/p^2$ by minimality.
Summing $(2k)^a$ over these lengths and allowing the empty
prefix gives $O(1+k^2\sqrt X/p)$ possibilities.
Summing over the shifts and $p\le\sqrt{2X}$ costs
$O(k^3\sqrt X\log X)$, negligible by increasing $C$.
Each assigned prime now flips exactly its own sign by
\eqref{eq:localword}.
\end{proof}

\appendix
\section{Exponential moments}\label{sec:moments}
The growing range in Theorem~\ref{unif} also controls an
exponential parameter increasing with the height. In this
appendix $S=S_0$ is fixed.

\begin{proposition}\label{growingmoments}
For either conductor law of Theorem~\ref{main} and
Corollary~\ref{fiber}, there exists $\lambda_0>0$ such that
uniformly for $|t|\le\lambda_0\log L$,
\[
          \E|e^{tr}-e^{tr_0}|\le e^{2|t|}L^{-\rho+o(1)}.
\]
For $d,-3d$ both nonsquare the bound improves to
$\exp(-cL/\log L)$. In the second law draw one curve uniformly within the chosen
conductor. For fixed $t$ the within-conductor mean differs from
$1+(e^t-1)\PP(r=1\mid N)$ by $o(1)$ in $L^1$.
\end{proposition}

\begin{lemma}\label{analytic}
In the support law with any fixed $z>0$ and iid exponents
in $\{1,\dots,m-1\}$, $m=3$ or $4$ respectively, for $R\ge1$
\[
                 \PP\{r(E)\ge R\}\ll\exp(-c R\log(2R))
\]
for some $c>0$. The constants may depend on the fixed data.
\end{lemma}

\begin{proof}
Write $a=\prod_{p\mid u}p^{e_p}$ outside $S$ and absorb fixed factors into the base curve. As $N(E)\ll T^2$, the explicit formula with a triangular cutoff, as in \cite{HB}, gives for $x\ge2$
\[
 r(E)\le C(1+\log T/\log x)+
 \left|\sum_{p\le x,\ p\notin S}
       \big(b_p\psi_p(a)+\overline{b_p\psi_p(a)}\big)\right|,
 \qquad |b_p|\le C\frac{\log p}{\sqrt p\log x}.
\]
Indeed the triangular test has nonnegative transform, so
\cite{Dec} allows discarding all noncentral zeros. The higher prime powers contribute $O(1)$ by Hasse and
$\sum_{p\le x}(\log p)/p\ll\log x$. The trace vanishes at inert
and support primes. At split primes twisting multiplies the CM
eigenvalues by inverse order-$m$ residue characters
$\psi_p,\bar\psi_p$, extended by zero. Taking $x=\log T$ gives
$r\ll\log T/\log\log T$.

Take the $2k$th moment of the real prime sum for
$x=T^{\eta/k}$, $k\ll\log T/\log\log T$, $\eta>0$ small.
Majorize the cutoff by smooth $g(u/T)$ equal to one through
one and vanishing above two. A singleton prime in the expansion
forces the product character $\chi\bmod q$ to have exact order
$m$, with $q\le x^{2k}$ the product of distinct moduli.

Write $\nu_e$ for the exponent probabilities. The Dirichlet series for the weighted expectation of $\chi(a)$ over supports is
\[
 \prod_{l\notin S}\Big(1+zl^{-s}\sum_e\nu_e\chi(l)^e\Big)
 =H(s)\prod_e L(s,\chi^e)^{z\nu_e}.
\]
Cancellation of linear terms gives $H\ll1$ on $\Re s\ge15/16$.
Use Euler logarithms continued there by \cite{ERH} since
every $\chi^e$ is nonprincipal. Periodicity gives
$|L(s,\chi^e)|\ll q(1+|s|)$. Mellin inversion shifted to
$15/16$ gives $O(T^{15/16}q^z)$ by rapid decay. Since
$\sum|b_p|\ll\sqrt x$, the normalized singleton contribution is
$\ll T^{-1/16+(2z+1)\eta+o(1)}=o(1)$ for $(2z+1)\eta<1/32$.

Bound the rest absolutely by
$O(\E(\sum 2|b_p|Y_p)^{2k})$ for independent $Y_p$ taking
$2,-1$ with probabilities $1/3,2/3$. Indeed they are centered
with all moments of order at least two at least one, and
$W_z(2T)\ll W_z(T)$. The subgaussian bound gives $(C_1 k)^k$
since $\sum|b_p|^2\ll1$. For large $R$ in the pointwise range
use $k=\lfloor\gamma R\rfloor$ with $\gamma>0$ so small that
the constant term in the explicit formula is $\le R/2$.
Apply Markov's inequality.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{growingmoments}]
Both the preceding lemma and Theorem~\ref{unif} apply under
the conductor laws up to fixed factors. For a within-conductor
draw, convolving uniform exponent choices in a fixed finite
unit group $A$ gives every attainable value probability at
least $(m-1)^{-|A|}$. At a step of unchanged support size all
translates have the same support and the least positive mass
cannot decrease. Otherwise it drops by at most a factor $m-1$,
and the size can increase at most $|A|$ times. Thus this law is
dominated by a fixed multiple of the sum of the $z=1$ laws
over the finitely many local choices and cutoffs. For the
curve law use $z=m-1$ and positive-probability conditioning.

Split the sum over ranks at a large constant $k_0$ and at
$L^{1/8}$. For $2\le k\le k_0$ use \eqref{rate} with weight
$2e^{k|t|}$. The term $k=2$ dominates if $\lambda_0<\rho/2$.
Up to $L^{1/8}$ use $\exp(-c_1 k^2\log L)$, taking $k_0$ large
enough. Above this use Lemma~\ref{analytic}, taking also
$\lambda_0<c/16$. Both remaining sums are $O(L^{-2})$.
For the stronger assertion split at $\sqrt L$. Below it
$\PP(r\ge2)\le\exp(-\Omega(L/\log L))$ absorbs the weight.
Above it use Cauchy--Schwarz with this same probability,
since Lemma~\ref{analytic} bounds the second moment of
the weight there for $\lambda_0$ sufficiently small.
The ranks zero and one contribute nothing by parity.
For the last assertion condition on $N$ and use
$\PP(r\ge2)=o(1)$ to replace the negative sign by rank one.
This also proves the moment assertion of Theorem~\ref{main}.
\end{proof}

\section{Exactness of the comparison at finite depth}\label{sec:exact}
We now recover the Selmer groups at every depth, using an
odd-exponent anchor in the main quartic comparison. Use
$p=3$ for cubics and $p=2$ for quartics. Signed squares use
the ordinary variant in Appendix~\ref{sec:qsquare}.

Write $C_0=E,C_1=E'$ periodically, and
$\psi_0=\hat\phi,\ \psi_1=\phi$ in either family. Put
\[
 \gamma=\psi_a\cdots\psi_{a+d-1}: C_{a+d}\longrightarrow C_a,
 \qquad N=\Lambda_a/\Lambda_{a+d}=C_{a+d}[\gamma].
\]
The last identification is the Tate module sequence of the
isogeny, with the lattices embedded by the preceding compositions.
Write $\mathcal S_{a,d}$ for the $\gamma$-Selmer group modulo
the Kummer image of $C_a(\Q)[p^\infty]$. Set
$K_a=\mathcal S_{a,1}$ and
$H_{a,d}=\im(\mathcal S_{a,d}\to K_a)$ by truncation.

On $A=A_0\oplus A_1$, $A_a=\Sha(C_a/\Q)[p^\infty]$,
put $\Theta|_{A_{a+1}}=\psi_a$. It is self-adjoint for the
orthogonal sum of Cassels--Tate pairings, exchanges grades and
satisfies $\Theta^2=p$. Let $f_a$ be the dimension of the
cokernel of $\psi_a$ on free point lattices, so $f_0+f_1=r$.
The reduced Kummer sequence gives
\begin{equation}\label{eq:strings}
 \dim H_{a,d}=f_a+
 \dim_{\F_p}\big(A_{1-a}[\Theta]\cap\Theta^{d-1}A\big),
 \qquad
 |\mathcal S_{a,d}|=|H_{a,d}|\cdot|\mathcal S_{a+1,d-1}|.
\end{equation}
Use the trivial group at depth zero. Indeed on point terms
projection to the first stage is onto, with kernel the shorter
point quotient via $\psi_a$. On primary groups it is
$\Theta^{d-1}$ on $A_{a+d}[\Theta^d]$.

For $u,v$ in the first-grade images at depth $d$ choose
depth-$d$ lifts with primary classes $\bar u,\bar v$. Put
\[
 B_d(u,v)=\langle\Theta^{d-1}\bar u,\bar v\rangle
      \in\tfrac1p\Z/\Z\simeq\F_p .
\]
Self-adjointness makes this well-defined on $H_{0,d}\oplus H_{1,d}$.
Its radical is the next image by $A[\Theta^d]^\perp=\Theta^d A$.
It is alternating even at two, since on a homogeneous vector the
power is either scalar or changes grade.

\begin{proposition}\label{P:exact}
For the source and target $V,W$ of $\Delta$ one has compatibly
with truncation
\[
 \frac{\{x\in\mathcal F^a V:\Delta x\in\mathcal F^{a+d} W\}}
      {\mathcal F^{a+d} V}
 \ \simeq\ \mathcal S_{a,d}.
\]
For lifts $x,y$ of weights $a,a'$ surviving to depth $d$ in the
eliminated comparison $F$, with first grades $u,v$ and $a+a'+d$
odd, the digit of $y^tFx$ at valuation $(a+a'+d-1)/2$ is
$B_d(u,v)$ up to a fixed grading unit.
\end{proposition}
\begin{proof}
Local Kummer representatives lift integrally by lifting the
point and correcting coboundary, with kernel the deeper lattice
by saturation. Normalize on $\Gamma$ by averaging. Without an
anchor there are no complement invariants in any grade.

At an anchor (the distinguished generator at two) $A_*-1$
maps each $\Lambda_j$ onto $\Lambda_{j+1}$, where $A_*$
is its action. Hence rational $p$-power torsion modulo
$\Lambda_a$ consists precisely of the complement invariants
in $\Lambda_{a-1}/\Lambda_a$. For an uncentered anchor value
lifted to $u\in\Lambda_a$ with the required symmetry, subtract
the coboundary of $(A_*-1)^{-1}u$. This vector is complement-fixed
by the inertia sign and its correction represents such a torsion
point under Kummer. Any two normalized representatives differ
by a coboundary from $\Lambda_{a-1}$ vanishing on the anchor.
Its vector therefore lies in $\Lambda_{a+d-1}$, so the
coboundary vanishes modulo $\Lambda_{a+d}$ on the pro-$p$
part and already on the complement. The full local restrictions
and free generator values thus inject reduced classes compatibly
into the displayed solutions.

Assume exactness at depth $d$, starting with the residual maps.
The free one-step lift of the resulting cocycle $f$ is global,
before imposing the next local equations. Put $q=a+d$. The obstruction to
lifting $f$ takes values in $H^2(\Q,C_{q+1}[\psi_q])$.
It vanishes locally by the Kummer condition, hence globally
by the Brauer local-global injection, after restriction to
the field $F$ of Section~\ref{par:conedata} and corestriction for cubics. One can lift the
representative itself by correcting a coboundary. At any
extraneous ramified prime the new inertia value belongs to
the kernel line. Kill it by an elementary class at that prime,
as in the double-difference calculation. Normalize again on
the complement by a kernel-valued coboundary. The difference
of this lift from the prescribed free lift is a residual
cocycle, which descends by the Frattini basis. Thus the free
lift is itself global.

By \cite[Definition 3.2 and \S6.1]{MS} applied on adding
$\psi_{a+d}$, the leading discrepancy paired with $v$ is
\[
 \langle\bar u,\widehat\alpha\bar v\rangle_{C_{a+d}}
 =\langle\alpha\bar u,\bar v\rangle_{C_{a+1}}=B_d(u,v),
 \qquad
 \alpha=\psi_{a+1}\cdots\psi_{a+d-1}.
\]
Indeed projection of the second lift to its first grade uses
$\widehat\alpha$ by parity. The global lift allows zero auxiliary
cochain. Its discrepancies from local Kummer lifts cupped with
$v$ give precisely the residual row functional. At unused
primes both classes are unramified. At a deleted row the omitted
character and the test are unramified, or at two the omitted
character $5$ pairs trivially with the normalized unit.
Using the isogeny kernel pairings with defect first fixes the
grading units independently of higher data. Eliminating the
matched rows by \eqref{eq:elim} gives the stated digit.

Thus the first grades of solutions at depth $d+1$ lie in the
radical, hence in $H_{a,d+1}$. The solutions with first grade
zero are those of weight $a+1$ at depth $d$. By \eqref{eq:strings}
the injection is therefore onto, completing the induction.
\end{proof}

\section{The two primary groups}\label{sec:primary}
Appendices~\ref{sec:qeven} and~\ref{sec:qsquare}
treat the remaining quartic exponents. Put
\[
 n_j(A)=\dim_{\F_p}p^{j-1}A[p^j],\quad
 \tau=\dim K_0-\dim K_1 .
\]
Here the kernels use the anchor convention of the proof,
with $K_0=K,K_1=J$ in the cubic orientation used there.
Interchanging isogenous curves interchanges these indices.
The statistic $n_j$ counts cyclic factors of order
at least $p^j$, and $x_+=\max(x,0)$.

Write $h_{a,d}=\dim H_{a,d}$ and $u_d=h_{0,d}+h_{1,d}$.

\begin{proposition}\label{P:primarydeep}
For every $j\ge1$ and either grade,
\begin{equation}\label{eq:profile}
       r+n_j(A_a)=h_{a,2j}+h_{1-a,2j-1}.
\end{equation}
For $1\le h\le s$ in Theorem~\ref{unif}, also through $s_*$ in \eqref{eq:strong},
\[
 \PP\left(r+\max_a n_{h+1}(A_a)\ge k\right)
      \le\PP(u_{2h+1}\ge k)\ll(k+1)p^{-h\binom k2}.
\]
For cubics with both characters nontrivial the bound
with an added $O(e^{-c'L})$ holds for every $k\ge2$ and
$1\le h\le s^\dagger$ of Section~\ref{sec:silent}.
Whenever $K_{1-a}=0$, putting $t=|\tau|$, we have
\begin{equation}\label{eq:shift}
            A_a\simeq p A_{1-a},\qquad
            n_1(A_{1-a})=t-r.
\end{equation}
In all the measures of Theorem~\ref{unif}, including prescribed
exponents, for $1\le T_0\le\log L$ we have
\begin{equation}\label{eq:logtail}
 \PP\!\left\{\max_{a=0,1}
 \left|\log_p\#A_a-\big((-1)^{a+1}\tau\big)_+\right|>T_0\right\}
                     \ll \exp(-c T_0).
\end{equation}
The same estimate holds with $n_1(A_a)$ in place of $\log_p\#A_a$.
For cubics with both characters nontrivial the range extends to
$T_0\le c_1 L/\log L$ for some $c_1>0$.
\end{proposition}

\begin{proof}
At depth $2j$ we have
$\log_p|\mathcal S_{a,2j}|=jr+\log_p\#A_a[p^j]$.
Differencing in $j$ and applying \eqref{eq:strings} twice gives
\eqref{eq:profile}. The images decrease with depth, proving the
first inequality. If $K_{1-a}=0$, then $H_{a,2j}=H_{a,2j+1}$
since $B_{2j}$ only pairs opposite grades. Thus
$n_j(A_a)=n_{j+1}(A_{1-a})$ and $r+n_1(A_{1-a})=t$,
giving \eqref{eq:shift}.

By Appendix~\ref{sec:exact}, independent first grades surviving to depth $2h+1$ give exactly
the columns tested in Section~\ref{sec:columns} at precision $h$.
For \eqref{eq:strong} apply the count in the model, using
the comparison in Section~\ref{sec:silent}.
For rational three-torsion, $K_1=0$ off a negligible set.
First pay $O(3^{-\binom k2})$ for an initial radical of dimension
at least $k$ by Lemma~\ref{lem:sampling}. Splitting off the regular
block and dividing by three leaves the ordinary count at precision
$h-1$ on this radical, costing $O(3^{-(h-1)\binom k2})$ uniformly
on retained forms by Section~\ref{sec:cancellation}. This even gives the bound through $h=s+1$ in this case.

For \eqref{eq:logtail} put $b_a=\dim K_a$. By \eqref{eq:profile},
$n_1(A_a)=b_{1-a}+h_{a,2}-r$. For $2\le k\le2\log L$ the tail
$\PP(h_{a,2}\ge k)\ll(k+1)p^{-\binom k2}$ follows from the
order-one column test within grade $a$, or directly from
the first uniform form in the torsion case.
The smaller $b_a$ has tail $O(\exp(-c k))$ in this range.
For quartics this follows from the signed first moments.
For cubics with both characters nontrivial use
\eqref{eq:cubicmoment}. In the longer range the same radical and
rank tails follow by applying the model bounds, with an
additive $O(e^{-c'L})$ by Section~\ref{sec:silent}.
For rational three-torsion the smaller kernel vanishes outside
a negligible set. Together with the rank estimate and
$b_{1-a}=((-1)^{a+1}\tau)_++\min(b_0,b_1)$ this proves the
assertion for $n_1$. 
Finally sum $n_{h+1}(A_a)$ over $h\ge1$ by columns
of its decreasing diagram. Let $l_k$ count the terms at least
$k$. Then $l_1=l_2$ by the perfect alternating pairing.
If the sum exceeds $T_0$, some $k\ge2$ has
$l_k\ge\lceil c_7 T_0/k^{3/2}\rceil$, for a sufficiently
small absolute $c_7>0$, by summability. It suffices to test
up to the first $k$ with threshold one. All these thresholds
are at most $s$ in \eqref{uniform} for $T_0\le\log L$, since
$k=O(1+(\log L)^{2/3})$ and $c_7$ can be decreased. In the longer cubic range use
the model column count at all these precisions, which are
at most $s^\dagger$ for small $c_1$, transferring the union
with a single total variation error.
The total cost is
$\ll\sum_{k\ge2}(k+1)\exp(-c' T_0\sqrt{k})+e^{-c_6 L}
\ll\exp(-c''T_0)$.
Splitting the error budget among the terms proves
\eqref{eq:logtail}.
\end{proof}

\begin{corollary}\label{C:gaussian}
In the support laws with independent uniform exponents, and
in both conductor laws, exactly one residual kernel is nonzero
with probability tending to one, and
\[
 \big(\log_p\#A_0,\log_p\#A_1\big)
      =\big((-\tau)_+,\tau_+\big)+O_{\PP}(1).
\]
The same holds for $(n_1(A_0),n_1(A_1))$. For cubics put
$\lambda_d=\one_{d\text{ square}}-\one_{-3d\text{ square}}$.
Then, with $Z$ standard normal, one has respectively
\[
 \frac{\tau-\lambda_d zL/2}{\sqrt{zL/2}}\Rightarrow Z,\qquad
 \frac{\tau}{\sqrt{zL/6}}\Rightarrow Z .
\]
Take $z=2,3$ for curve counting and $z=1$ for distinct conductors.
These normal limits are independent of the limiting rank bit.
In a uniformly sampled quartic conductor the empirical law of
the two log orders divided by $\sqrt{L/6}$ and of the rank
converges weakly in probability to $((-Z)_+,Z_+,B)$,
where $B$ is an independent fair bit.
\end{corollary}
\begin{proof}
We first establish the normal limits using only prime data.
In the cubic case, counting input and output dimensions in
grade zero gives
\[
 \tau=\sum_{q\mid u}\tfrac12(\chi_d(q)-\chi_{-3d}(q))+O(1).
\]
For this dimension count take every support prime outside
$S_0$ as a large row or column. The fixed places and the anchor
cost $O(1)$. On the retained intervals the summands have mean
$\lambda_d/2$ and second moment $1/2$, independently of
fixed local cube data by coprimality of two and three.
The normalized count $(\omega(u)-zL)/\sqrt{zL}$ tends to
$Z$ by the ratio $W_{z\exp(t/\sqrt{zL})}(T)/W_z(T)$ and the
locally uniform Selberg--Delange formula.
Conditional on the intervals the centered sum divided by
$\sqrt{zL}$ has limiting variance $1/2-\lambda_d^2/4$ by
the ordinary central limit theorem, uniformly for
$\omega(u)\sim zL$. The count contributes the independent
variance $\lambda_d^2/4$. The small slots cost $o(\sqrt L)$.
One omitted large slot randomizes the sign at negligible
normalized cost.

For quartics take one or two independent exponent draws on
the same support. Condition on exponents and fixed-place
residues. In each draw the sum for $\tau$ in
Section~\ref{sec:Qshortres} has $(z/6+o(1))L$ terms.
For each draw choose a prime $p_i\equiv1\bmod4$ of odd
exponent in that draw and even exponent in the other if present.
Such slots exist with probability tending to one.
The Legendre bit on $\{p_i,q\}$ for each contributing $q$
occurs in just that term of just that draw. Thus the sums
are independent fair random walks up to negligible table error.
This proves both normal limits and independence of the signs.

In particular $|\tau|>(\log L)^5$ with probability tending
to one. The signed first moments, with $|S|\ll(\log L)^4$
at fixed threshold, then give vanishing on the smaller side.
Now apply Proposition~\ref{P:primarydeep} and the rank bound.
To pass to a fixed conductor type use the bounded conditioning
of Appendix~\ref{sec:moments} and the asymptotically uniform
local data of Section~\ref{sec:ded}. For quartics the two draws
in that conductor have asymptotically independent fair signs by
\eqref{qsign}, even given the support outside an exceptional set
of probability tending to zero. Hence the variance of each
conditional mean of a bounded continuous test function tends
to zero by the two-draw result. A countable convergence-determining
family proves the final assertion.
\end{proof}

\section{Moving primes of exponent two}\label{sec:qeven}
Here take $B_*=A$ in Section~\ref{sec:Qshortres} and put
$S'=S\cup P\cup(J\setminus A)$. In particular $|A|\gg M_*$.
Write $\gamma_0=D,\gamma_1=-D$ as squareclasses. These are
independent since $D\notin\pm\Q^{\times2}$. Take squarefree representatives.

\paragraph{Changing the anchor.}
Use the comparison of Section~\ref{sec:Qshortmatrix} with
the local cocycle lattices at $S'$ and labels at $A$. At a
prime of $A$ inertia acts as $-1$, and the entire local group
acts trivially modulo $2$ since $D$ is a local square.
Thus \eqref{eq:Qshortlocal} still applies. Its inverse now
loses two steps, compensated by the numerator.

At $\ell$ impose zero evaluation on the original generator $g$
and omit the Frobenius equation. For $\ell=2$ take $g$ detecting
$2$ alone in the basis $-1,2,5$ and omit the added generator
detecting $5$ alone. Indeed the action difference
$\rho(\sigma)-1$ from grade $a$ to $a+1$ is the character
of $\gamma_a$, by the two Galois actions on
$\Lambda_a/2\Lambda_a=C_a[2]$. Both take value one at $g$.
Consequently $\rho(g)-1$ carries each $\Lambda_j$ onto
$\Lambda_{j+1}$. Global coboundaries from $\Lambda_{-1}$
are integral and locally Kummer, so this normalization is
surjective on evaluations in every grade and kills rational
coboundaries. In the residual pairing the omitted character
at two is $5$, which pairs trivially with units and detects
the opposite torsion class. This gives exactly the residual
kernel and cokernel argument as before, including redundancy
of the omitted equation. The support test gives
$\rank R_a[I',I]\ge |I|-b$. These statements use the same
graded dimension count, deleting one input and one equation
in each grade at the anchor.

\paragraph{Quadratic differences.}
Fix the actual primes in $J\setminus A$ and keep the table.
On replacement in slot $i$ of $A$, write $h_i=q_i^0q_i^1$.
The twist is now quadratic, by the character $\chi_i$ of $h_i$.
It is trivial at $S'$ and at every other moving prime, by
the table. The action thus gains two steps per difference.
The argument with free words gives at order $u\ge1$ at most
$\lfloor u/2\rfloor+2$ switches, strictly fewer than $2u$
unless $u=1$. At order one from grade $a$ the quadratic term is
\[
   \sum_{i<j}\xi^a_{ij}(E_i\wedge E_j)s_i s_j,\qquad
   (-1)^{\xi^a_{ij}}=[\gamma_a,h_i,h_j],
\]
where $E_i$ is the coordinate covector and $s_i$ a switch bit.
Indeed the first difference on a fixed word in grade $a$ is
$x_i\chi_i$. One grade higher its coboundary is
$x_i\chi_{\gamma_a}\cup\chi_i$, since the action difference
between vertices gains two steps. Take the defining cochain
$c_i$ with this cup as differential for $x_i=1$, vanishing
on the generators, as in Section~\ref{sec:Qshortdiff}.
Any change of the higher lift of $x_i$ adds a multiple of
$\chi_i$, zero locally in slot $j$. Selecting the Frobenius
row of $j$ gives $x_i$ times the sum of the two Frobenius bits
of $c_i$. This is the displayed symbol. At each bad place
two inputs are locally trivial, since $\gamma_a$ is square
at $A$ and the other two inputs are locally square on the
supports of the others. The reversed entry agrees by reciprocity.
The local cocycle at $j$ is independent of switch $i$.

At order two the cubic term on both grades is exactly that
of Section~\ref{sec:Qshortdiff}, with bit
$[h_i,h_j,h_l]_2$. Indeed the action difference divided by
two induces $\chi_i$ on each grade. The fixed-word double
difference therefore starts at order two, with precisely
the same cup differential and zero generator values as
$x_jc_{\chi_i\chi_j}+x_ic_{\chi_j\chi_i}$ there. A fixed-word triple difference starts at
order four, and each local term depends only on its own
switch. Selecting the third row gives the asserted formula.

\paragraph{One ordinary group per factor.}
Sample both pair bits and the triple bits together by
Lemma~\ref{lem:sampling}. A triple frequency is tested as
there. For a remaining nonzero pair frequency take its two
candidates labelled one, putting a candidate outside the
tested face last. All other pairs miss a variable.
The mixed ratio is given by $[a,h_i,h_j]$ on the new pairs
for $0\ne a\in\langle D,-1\rangle$ by additivity. Apply the
fixed-argument part of Lemma~\ref{lem:directtri}.

Use the left and right groups of Section~\ref{sec:cancellation},
but fix \emph{every right switch} at one and take as common
face the one with all right switches zero. Only the left
groups are ordinary. Prescribe the pair bits between the
two sides at the required grade by an independent uniform
matrix $\Theta$ for each factor. Set every other pair bit
and all triple bits to zero.

At order $u$ there are now at most $u$ ordinary switches.
For $u=1$ the linear part is its value on the common face
plus the wedges $E_i\wedge E_j$ with coefficients
$\Theta_{ij}$, each using the left switch $i$. For $u=2$
use the vanishing of all cubic terms. For $u\ge3$ use
$\lfloor u/2\rfloor+2\le u$. Thus every term at equality
for $u\ge2$ is on the common face. The same words can be
used for all right choices at once, since the quadratic
characters are trivial at $S'$.

Consequently the proof of Section~\ref{sec:cancellation}
uses just $d$ differences. At equality each matrix occurs
at most once because it uses its own left group. The right
coordinates are all active and neither side requires an
even-weight restriction. This gives the same surviving
product and the bound $\exp(-c D/2^d)$.

\section{Signed square parameters}\label{sec:qsquare}
For the quartic support law restricted to $D\in\pm\Q^{\times2}$
we can take $B=R$ and $\lambda=2$. In this appendix all
probability bounds are for intersections, without dividing
by the mass of the restriction. For $D<0$ first pass to
$G_{-4D}$. Thus we may use
$E_t:\ y^2=x(x-t)(x+t),\ t>0$
with $t$ squarefree. This conversion can change only the
exponent at two in the squarefree support.

\paragraph{The two coordinates.}
Use the single filtration $2^j T_2 E_t$ with
$V=E_t[2]\simeq\F_2^2$, in Kummer coordinates $(x,x-t)$.
Use all large slots, including one anchor, and write $n$ for
their number minus one. The local construction of
Section~\ref{sec:Qshortmatrix} applies with each step now an
ordinary digit. The action is trivial modulo two and inertia at
a large prime acts as $-1$, so any inertia value is allowed.
Set the anchor value to zero and omit its Frobenius equation.
The two torsion points at $0,t$ have Kummer classes
$(-1,-t),(t,2)$, respectively. Their valuations at every large
prime span $V$, so this normalization removes exactly the
torsion contribution. The two omitted bits follow by reciprocity
against these points.

At $S$ the local subspaces are self-annihilating under the
Weil pairing, with total dimension $2|S|$. The sum of the
large Frobenius rows and the added local rows gives a square
comparison as before. Fix the residue classes at $S$ and
modulo $16$. For any predetermined set of $\gg L$ non-anchor
slots we may suppose the Legendre evaluations there injective
on classes supported on $S$, by Section~\ref{sec:Qshortres}.
Thus the $S$ conditions alone leave $2^{2n}$ candidates
by the same localization argument, in each coordinate using
both valuations and reciprocity. Here and below we impose
detection on just a fixed finite list of such sets.

For a candidate write $x_p\in V$ for its large labels and
$d$ for its pair of classes supported on $S$. Set
$\alpha_p=[-1/p]$, $\beta_p=[2/p]$ and
\[
 A_p=\begin{pmatrix}0&\alpha_p\\ \beta_p&\alpha_p\end{pmatrix}.
\]
The unit defects at the $n$ non-anchor places are
\begin{equation}\label{eq:Vdefects}
      (M x)_p+(H x)_p+A_p x_p+[d/p],
 \qquad H+H^t=\alpha\alpha^t+\operatorname{diag}(\alpha),
\end{equation}
with $H$ fixed and $M$ uniform symmetric on $\F_2^n$.
Indeed dividing by the two local torsion classes gives the
matrix $A_p$ and the scalar unit bit of $t/p$. The off-diagonal
entries are Legendre bits, with the indicated reciprocity law.
The anchor edges give independent diagonals. Use
Lemma~\ref{lem:edges} throughout.

\paragraph{A residual count.}
Let $K$ be the normalized residual kernel and $b=\dim K$.
We claim, for $1\le u\ll R$,
\begin{equation}\label{eq:Vbound}
                       \PP(b\ge u)\ll 2^{-\binom u2}.
\end{equation}
In this count $R^2=o(n)$ and each of the four pairs
$(\alpha_p,\beta_p)$ occurs at least $n/5$ times, with
negligible exceptions. For $u$ independent candidates assemble
the labels as the rows of an $n$-by-$2u$ matrix $X$ and write
the equations as $MX=Y$. The right hand side consists of
the other terms of \eqref{eq:Vdefects}. For a row span $W$
of dimension $j$ the probability is at most
$2^{-nj+\binom j2}$, by testing $j$ independent columns.
Each row of $Y$ must belong to $W$.

First let $W$ be proper of codimension $r$. Write $A,B$ for
the two matrices with $(\alpha,\beta)=(1,0),(0,1)$ acting
diagonally on all copies, and $r_C=\dim(W+CW)-j$.
The matrices $1,A,B,AB$ span $\operatorname{End}(V)$.
The submodule generated by $W$ must be all of $V^u$. Otherwise
it is $V\otimes W'$ for a proper subspace $W'$ of $\F_2^u$
by the matrix units, contradicting independence of the candidates
since detection makes their labels injective on $K$. Hence
$r\le r_A+r_B+r_{AB}\le 2(r_A+r_B)$.
Fixing the projection of the small parts modulo $W$ costs at
most $2^{r|S|}$ choices. The conditions $Y_p\in W$ then leave
at most $2^{jn-rn/10}$ label matrices, since the codimension
at each place of type $C$ is $r_C$ inside $W$.

To include the remaining small parts without a loss growing
with $u$, let $B_0\subset V^n$ be the label projection of
the $S$-admissible space for one candidate. Its fibers have size
$2^f$ and its codimension is $f\le2|S|$, since that space
has size $2^{2n}$. Intersect the just counted affine constraints
with $B_0^u$. At most $3rf$ of the $uf$ defining equations
can be redundant. Indeed the normals of the affine constraints
have all rows in
$W^\perp + A^t W^\perp+B^t W^\perp$,
of dimension at most $3r$. Hence such a normal is determined
by at most $3r$ scalar columns, and in $(B_0^\perp)^u$
each such column ranges over a space of dimension at most
$f$. Including $2^{uf}$ small-part lifts thus costs at most
$2^{3rf}$ net. Multiplying by the symmetric column probability
and summing over $2^{O(u^2)}$ subspaces gives $2^{-\Omega(n)}$.

For full column rank the consistency condition $X^tY=Y^tX$
supplies at least $3\binom u2$ effective tests. For each pair
of candidates $i<j$ use three linear functionals on its
off-diagonal $2$-by-$2$ block of $X^tY+Y^tX$, represented by
matrices in a complement of the alternating line. Under
independent uniform $S$-admissible candidates these tests
are jointly uniform up to relative error $2^{-\Omega(n)}$.
Indeed select a pair with nonzero frequency $C$ in this
complement and freeze the other candidates. The phase is
bilinear up to separate linear terms. By \eqref{eq:Vdefects}
its local blocks are
$\alpha_p C+A_p^t C+C A_p$,
apart from the rank-at-most-two contribution of
$\alpha\alpha^t$ and the small terms. The displayed block
cannot vanish for all four types, since the common kernel
consists of the alternating line. This follows by substitution
or from $A_p^t J+J A_p=\alpha_p J$ for the alternating
matrix $J$ and the scalar commutant. Restricting variations
of the two candidates to zero small parts and zero localization
at $S$ loses only $O(|S|)$ dimensions on each side. On each
coset the bilinear rank is therefore $\gg n$. Orthogonality
gives the assertion after Fourier inversion, since $u^2=o(n)$.

In fact all remaining compatibility equations are automatic.
For a global pair $(a,b')$ as above the Hilbert symbol
$(a/t,-b'/t)_v$ is trivial on local Kummer images by Steinberg
applied to $x/t,1-x/t$, including exceptional points by continuity.
At large $p$ subtract the torsion vector matching $x_p$ to obtain
unit defects $e_p$, including the anchor with $x_p=0$. The
Hilbert exponent is $(x_p+(1,1)^t)^t J e_p$. Pairing with the two
global torsion classes gives $\sum e_p=0$ by reciprocity, since
their valuations are the same basis everywhere on the large set.
All other places give zero, so Hilbert reciprocity gives
$\sum x_p^t J e_p=0$. This is the missing diagonal-block equation.
Polarizing gives the alternating-line equation on every other block.

Full column rank fails on an exponentially small fraction even
before testing $M$, by the raw label count. On independent
columns the symmetric extension exists exactly under compatibility.
Thus conditional on the good individual data the injection moment is
\[
 \E\prod_{j=0}^{u-1}(2^b-2^j)
 =2^{2nu-3\binom u2}2^{-2nu+\binom{2u}2}+2^{-\Omega(n)}
 =2^{u(u+1)/2}+2^{-\Omega(n)}.
\]
Here $u^2=o(n)$ absorbs the table error and the preceding
rank losses. Divide by $|\operatorname{GL}_u(\F_2)|\gg2^{u^2}$
to obtain \eqref{eq:Vbound}, hence $b\le R$ outside negligible mass.

\paragraph{The endpoint and inverse spaces.}
The $2b$ scalar projections of a basis of $K$ span a space
of dimension $2b$ and distance $\gg n$ from both constants.
Indeed test one or two independent members of $K$. Proper row
spans have already been excluded. A prescribed nonzero linear
combination of the scalar columns equal to a given vector
costs at most
$2^{2un-n+2u|S|}2^{-2un+\binom{2u}2}$ for $u=1,2$ by the
raw label count, now sufficient for the union over two small
Hamming balls. This includes the zero vector as a possible
value. Any relation on the $2b$ scalar projections involves
at most two members of $K$ after collecting the two coordinates.

For $I$ of size $\lfloor n/4\rfloor$ and $I'$ its complement,
the support test of Section~\ref{sec:Qshortres} still holds.
For a nonzero label of scalar column rank $j=1,2$ supported
on $I$, the independent rectangular block $M[I',I]$ gives
the bound $O(2^{2|S|+j|I|-j|I'|})$, including the choices.
Use detection on $I'$ for zero labels. The residual cokernel
is dual to $K$ by the same reciprocity argument, using the
alternating pairing of $V$ in each large row. The inverse block
$R_0$ thus satisfies
$\rank R_0[I',I]\ge 2|I|-b$.

\paragraph{The higher comparison.}
Write $F$ for the eliminated matrix, divisible by two.
Use Lemma~\ref{lem:columns} on $F/2$. A term of order $2^v$
in a character sees filtration order $d=v$. Quadratic twisting
changes the action by a scalar sign, which gains one ordinary
digit per difference. The mixed cubic term of
Section~\ref{sec:Qshortdiff} now acts in each coordinate,
since $(\rho_z-\rho_0)/2$ in a single switch modulo two
is the quadratic character times the identity. Thus the
coefficient on a triple is the same wedge tensored with
$1_V$. The local term depends only on its own switch. Use
the shared prime of Section~\ref{sec:cancellation} and the
same R\'edei prescriptions. After deleting the face terms we
have the same products with wedges tensored by $1_V$ and the
ordinary inverse $R_0$. We explain the only change in
isolating a product.

At each junction take $N$ column slots and at most $2N$ row
slots on which the $2N$ scalar columns are independent. Indeed
after deleting previously used slots the rank estimate loses
$o(n)$, so a scalar column basis still contains $\gg n$ whole
pairs. Retain a nonsingular scalar minor on the selected
columns. For any $0\ne a\in V$ the corresponding block on
columns of color $a$ has rank $N$. With probability
$1-\exp(-\Omega(N))$ its active part has rank $\gg N$ for
each $a$. First retain a positive fraction of independent
scalar rows, grouped at most two per slot, then a positive
fraction of independent columns. Restricting both slot spaces
to even weight costs bounded rank. The outer groups map onto
the dual of all $2b$ scalar projections by the distance bound.

Start the product in any nonzero direction $a\in V$ by choosing
an outer covector giving that value on the selected endpoint
and zero on the others. At a junction the slot pairing
$C(u,v)=(u^t\otimes1_V)R_0(v\otimes1_V)$
is matrix-valued. Choose successively $16D$ pairs with
$C(u,v)a\ne0$, killing all scalar endpoint projections and
making different pairs orthogonal in both orders, including
all earlier junctions. The lost rank is $O(b+sD)=o(N)$,
so the active rank bound suffices. Retain $D$ pairs with the
same matrix $C$ and continue in direction $Ca$. At the last
outer end choose a value pairing to one with the final
direction, using the alternating pairing. The restrictions to
wedges between the lists now give the same single scalar
product and bias bound as before. Hence \eqref{uniform} holds
with $2d\le2s$ and $B=R$.

\paragraph{The primary groups in the two extensions.}
Proposition~\ref{P:exact} already includes the even pool.

For Section~\ref{sec:qsquare} orient the pair with
$C_0=E_t$ and $C_1=G_{-4t^2}$. In the definition of $\tau$
take $K_a$ to be the corresponding isogeny Selmer groups
modulo the full rational torsion contributions. Torsion
is killed by two by inertia at a large prime. In particular
the contributions have dimensions $2,0$, respectively,
since $C_0[2]$ is rational and maps onto $C_1[2](\Q)$.
The difference of the \emph{unreduced} dimensions equals
$\sum_v(\dim W_{0,v}-1)$ over the places in $S$ and the
large primes. Indeed the global squareclasses supported
there form a self-annihilating subspace, and the local
spaces are mutual annihilators. Thus
$\tau=\#\{q\mid t:q\equiv3\bmod4\}+O(1)$.
If the original ordering is opposite, interchange the indices
and negate $\tau$.

Except with negligible probability $K_1=0$. Indeed the
local spaces of side one at large primes $3\bmod4$ are zero
and those at $1\bmod4$ are the lines generated by $t$.
All large primes impose unit equations. A nonzero large
label is nonconstant, so the symmetric perturbation modulo
constants gives a cost at most
$2^{|S|+m_++1-m}$ including the choices, with $m$ large
primes of which $m_+$ are $1\bmod4$. Use detection for zero
labels. Thus \eqref{eq:shift} applies.

The first projection identifies the normalized two-Selmer group
with $H_{0,2}$ since $K_1=0$ by the isogeny sequence. Its dimension
is $b=r+n_1(A_0)$. In Appendix~\ref{sec:exact} use $[2^j]$
and both coordinates, with Brauer injectivity and the two
torsion generators at the anchor. The action there is $-1$, so
division by $-2$ in the coboundary normalization removes exactly
the full two-torsion contribution. The resulting form is
$\langle 2^{j-1}\bar u,\bar v\rangle$ for depth-$j$ lifts. Thus $H_{0,2j}$ is the image on
$H_{0,2}$ of the solutions for $F/2$ modulo $2^{j-1}$.
It equals $H_{0,2j+1}$ by \eqref{eq:profile} and \eqref{eq:shift}.
Multiplying
\eqref{eq:Vbound} for $b\ge k$ by the conditional column bound
at precision $j-1$ gives
\[
        \PP\{r+n_j(A_0)\ge k\}\ll 2^{-j\binom k2}
                       \qquad(1\le j\le s+1).
\]
This proves the remaining assertions of Proposition~\ref{P:primarydeep}
by the same summation.

\section{A joint law with both isogenies}\label{sec:law}
Use the orientation of Appendices~\ref{sec:exact} and~\ref{sec:primary}.
We keep the subspaces $H_{a,d}$ themselves, identified by
the prime table, and the higher descent forms $B_d$.
\paragraph{The model.}
Start with the same table and $H_{a,1}=K_a$. To pass from
depth $d$ to $d+1$, use fresh uniform forms on the current spaces.
For odd $d$ take the radicals of independent alternating forms on
the two spaces. For even $d$ take the two kernels of a bilinear
form between them.

For signed squares orient as in Appendix~\ref{sec:qsquare}.
Here $K_1=0$ and the first radical in $K_0$ is prescribed by the
table. It is the normalized full two-Selmer space projected by the
first squareclass coordinate by \eqref{eq:strings}.
Allow arbitrary output on exceptional tables.

\begin{theorem}\label{T:joint}
At the depth in \eqref{uniform}, for any admissible $k$, the joint laws
of the table, both flags through depth $2s+1$ and the forms
$B_d$ for $2\le d\le2s$ have total variation distance
$O(\exp(-cR^2))$ in arithmetic and in this model.
On each retained table, including $A_\circ$ for rational
three-torsion, the error is even relative for each such atom
with $\dim H_{a,2}\le R$ on both sides. In the two ordinary
reductions below one may go two steps further.
With $s=s(2)$, the joint laws including the entire flags, all $B_d$ for
$d\ge2$, the rank and both primary groups with their Cassels--Tate pairings and both
isogenies, up to simultaneous isometry, have distance $O(p^{-s})$.
On restriction to negative root number the absolute error is
$O(p^{-3s})$. The table includes individual records and intervals.
This includes both conductor laws and fixed attainable local
classes for curve counting. For cubics with both characters nontrivial,
the truncated comparison holds through $2s^\dagger+1$ with
$s^\dagger=\lfloor c_0 L/Q\rfloor$ as in Section~\ref{sec:silent},
including $B_1$, with total variation error $\exp(-\Omega(L))$.
Here $c$ in \eqref{eq:strong} can be chosen so that
$s^\dagger\ge 2s_*$ and this error is $O(3^{-4cL})$.
The full comparison including $B_1$ then has error
$\exp(-\Omega(L/\log L))$.
\end{theorem}

\paragraph{Reading the groups from the flags.}
Take a longest homogeneous string
$x,\Theta x,\ldots,\Theta^{m-1}x\ne0$, and a homogeneous $y$
pairing nontrivially with its last term. Each string is totally
isotropic, since even powers are scalars and odd powers exchange
grades. The strings pair
perfectly since the last nonzero power on either generator
pairs nontrivially with the other. Scaling $y$ normalizes the sole parameter, its pairing
with $x$ for odd $m$ or with $\Theta x$ for even $m$, of order
$p^{\lceil m/2\rceil}$. Split off this pair orthogonally and
iterate on the graded $\Theta$-stable complement. The intersection
in \eqref{eq:strings} counts strings of length at least $d$
ending in grade $1-a$. Successive differences give the complete
isometry type and the stable dimensions give the point indices.
Odd lengths pair within grades, even lengths across grades, precisely
the losses allowed by the model. For signed squares the initial
codimension is even by \eqref{eq:shift} and paired divisors.

\paragraph{A lattice realization.}
Lift $K_0,K_1$ of dimensions $b_0,b_1$ to free lattices $P_0,P_1$.
Use $X^0=P_0\oplus P_1,\ X^1=pP_0\oplus P_1$ and
$Y^0=(X^0)^*,\ Y^1=P_0^*\oplus pP_1^*$, extending by
multiplication by $p$ every two steps. A Haar alternating form $T$
of order at least one has matrices on the two lattices
\begin{equation}\label{eq:model}
 T_0=\begin{pmatrix}U&pV\\-pV^t&pW\end{pmatrix},\qquad
 T_1=\begin{pmatrix}pU&pV\\-pV^t&W\end{pmatrix},
\end{equation}
with $U,W$ independent Haar alternating and $V$ independent Haar.
Condition on the prescribed first radical for signed squares.

The model flags are the first-grade images of
$\{x\in X^a:Tx\in Y^{a+d}\}$. Indeed the leading form at
order $d$ has precisely the law in the rule above, by the minimum
valuations $\lfloor(d+a+a')/2\rfloor$ for weights $a,a'$.
Split off a homogeneous regular complement of the radical.
The cross terms have order at least $d+1$, so the Schur correction
has order at least $d+2$. Conditional on the other blocks this
translates the remaining Haar form of order at least $d+1$.
Lifting by the solved block preserves the first-grade labels.
The stable total dimension is $(b_0+b_1)\bmod2$ almost surely,
since any larger total has positive probability of dropping
within two steps at each trial.

Equivalently take $A_a=(\coker T_a)_{\rm tors}$ with linking
form $([T_a x],[y])\mapsto -x^ty\bmod\Z_p$ for rational $x$
and integral representatives. This is perfect alternating by
lattice duality on the quotient by the kernel. Take $\psi_0$
on targets to be inclusion $Y^1\to Y^0$, and $\psi_1$ multiplication
by $p$ in the other direction. They are adjoint by
$T_0\operatorname{diag}(p,1)=\operatorname{diag}(1,p)T_1$.
Formula~\eqref{eq:strings} follows by mapping a depth-$d$
solution $x$ to $[Tx]\in Y^{a+d}/TX^{a+d}$. This gives precisely
the $\Theta^d$-kernel in grade $a+d$, with point term supplied by
$\ker T\cap X^a$ modulo $\ker T\cap X^{a+d}$. In these
coordinates the linking form on level $i$ divides the ambient
pairing by $p^i$. Thus for lifts $x,y$ of weights $a,a'$ with
$a+a'+d$ odd, $B_d$ is the digit of $y^tTx$ at valuation
$(a+a'+d-1)/2$.

\begin{proof}[Proof of Theorem~\ref{T:joint}]
Use the same lattices for the eliminated comparison $F$ and
work in the sampled cubes of Section~\ref{sec:cancellation}.

\paragraph{One test for a flag.}
Fix a target consisting of the two flags through depth $2s+1$
and their forms at steps $2,\dots,2s$, each radical giving
the next space. Write $h_a=\dim H_{a,2}$ for the actual first
nullities. Initially suppose they equal the target dimensions
$m_a\le R$.

Choose homogeneous bases of the two target spaces at depth two
adapted to all later spaces. For basis element $i$ of weight
$a_i$ let $d_i$ be its last depth in the target flag.
Order by decreasing $d_i$, breaking ties by grade. Enumerate all lifts
$x_i\in X^{a_i}/X^{a_i+d_i}$ of these basis elements.
Require survival $Fx_i\in Y^{a_i+d_i}$, and for equal
$d_i=d_j\le2s$ test the terminal digit against the prescribed
form by Proposition~\ref{P:exact} whenever $a_i+a_j+d_i$ is odd. Test only $i<j$.
Indeed existence of such lifts gives containment of all
target spaces in the actual ones. At depth two there is equality
by the assumed dimensions. Inductively the tested entries give
the form on a complement of its prescribed radical, which is
already contained in the actual radical. Thus the entire form
and its radical agree.

Normalize the successful lift count by
\[
       \prod_i p^{\sum_{l=1}^{d_i-1}
                 \dim H^{\rm target}_{a_i+l,d_i-l}} .
\]
The resulting statistic $J$ is exactly the target indicator
when $h_a=m_a$. Indeed for the actual target this counts all
lifts, filtering the solutions with zero first grade by their
successive leading terms. The last grade is free.

We may add any list of membership tests in the first radicals
$H_{a,2}$. Extend the chosen basis by the independent additional
vectors modulo the target spaces at depth two.
Append these with $d_i=2$ and no terminal tests.
Complete to an adapted lattice basis,
giving the rest $d_i=1$. All survival requirements reduce to
\[
     x_j^tFx_i=0\pmod {p^{\lfloor(a_i+d_i+a_j)/2\rfloor}},
                \qquad i<j .
\]
Indeed proceed by increasing order $d<d_i$. In any omitted
test $d_j\ge d_i$, so both have survived to this order and
the reversed test or alternation gives the missing digit.
Including terminal tests costs at most $s$ digits per entry
after removing $p^{\max(a_i,a_j)}$. The model digits are
jointly uniform in any adapted basis, so Fourier inversion
compares these probabilities with absolute error at most
$\eta$, since the fixed units simply scale whole alternating blocks or
the cross form and hence preserve the model law. The character
estimate applies to any number of columns before counting tuples.

\paragraph{A sieve for the first radicals.}
Here abbreviate $B_{\rm eff}$ by $B$. Let $D$ be the next even integer above $R$. Set $z_a=p^{h_a-m_a}$,
\[
 P(z)=\prod_{i=1}^{D}\frac{p^{2i}-z}{p^{2i}-1},\qquad
 P_+=P(z_0)P(z_1),\qquad
 P_-=P_+\left(1-\frac{z_0+z_1-2}{p^{2D+2}-1}\right).
\]
On $J>0$ each $z_a$ is an even power of $p$ with nonnegative
exponent by containment and alternation. Thus $JP_-,JP_+$ bound
the indicator below and above. Their expectations compare with
absolute error at most
$\eta p^{O(sBR+BD)}$
since the coefficient norms in $\ell^1$ are bounded, there
are at most $p^{O(sBR)}$ lift tuples, and monomials in $p^{h_a}$
count $p^{O(BD)}$ possible tuples for the additional tests.

In the model $\E(J\mid B_1)$ is constant on inclusion of the
two target depth-two spaces in the first radicals and zero
otherwise. Indeed in each lifted basis the only first digits
tested are precisely this inclusion. The remaining digits are
independent of the entire first form. Conditional on inclusion,
$h_a-m_a$ are independent nullities of uniform alternating
forms on the two even-dimensional quotients. Their zero
probabilities are bounded below and their tails at $u$ are
$\ll p^{-\binom u2}$ by counting $u$-planes. Since
$|P(p^u)|\ll p^{Du-D(D+1)}$ for $u>2D$, the expectations of
both bounds in the model equal its target probability up to
relative error $O(p^{-D^2})$.

Every admissible target has model probability at least
$p^{-O(BR+sR^2)}$ by the same inclusion count and the subsequent
uniform forms. Thus $\eta\le\exp(-cBRQ^2)$ and
$s=O(Q)$ make the comparison error negligible even relatively.
This persists on returning to the table by
Lemma~\ref{lem:sampling}, whose error $O(Y^{-c})$ is smaller.
When exterior primes are frozen, discard tables with conditional
thin-set mass above $\exp(-L^2)$, at negligible cost by
Section~\ref{sec:edges} and Markov.
The model mass outside $m_a\le R$ is negligible by the radical
bound. Summing proves the truncated assertion.

\paragraph{Two ordinary reductions.}
For rational three-torsion keep $A_\circ$ in both laws,
uniform by Lemma~\ref{lem:sampling} up to negligible error.
Use the second Schur complement divided by three as $M$ on
its radical $H_{0,2}$. For signed squares use $M=F/2$ of the
full comparison in Appendix~\ref{sec:qsquare}, again on $H_{0,2}$.
In both cases the model $M$ is Haar alternating by splitting
off the first regular block.

Here $K_1=0$, so $H_{0,2j}=H_{0,2j+1}$ for $j\ge1$.
The common space is the image in $H_{0,2}$ of solutions of
$Mx=0\bmod p^{j-1}$ by reducing the $[p^j]$ comparison to $[p]$.
Its next form $B_{2j+1}$ is the digit at valuation $j-1$ of
$y^tMx$, up to the same convention. For the Schur complement
solve the regular block exactly on both lifts. For full
two-torsion use the ordinary form of Appendix~\ref{sec:qsquare}.
Indeed the lifts project by $\psi_0$ from depth $2j+1$ to $2j$,
and
\[
 \langle p^{j-1}\psi_0\bar u,\psi_0\bar v\rangle
                 =\langle p^j\bar u,\bar v\rangle .
\]
Thus use the same flag test with ordinary steps starting on
$H_{0,2}$. The $s$ digits give the forms through $B_{2s+1}$
and spaces through depth $2s+3$. The entire basis has size
$O(R)$ on the retained tables, so no sieve is needed.
The same lift count gives the relative bound directly.
This proves the truncated assertion after restoring the
discarded tables.
The longer cubic comparison, including the first forms, was
proved in Section~\ref{sec:silent} using the lattice model
above and Proposition~\ref{P:exact}.

\paragraph{Completion.}
If the last total dimension is at most one, both flags have
stabilized by \eqref{eq:strings} and pairing of strings. In
the lattice model total dimension at least $u$ there supplies
$u$ independent graded columns surviving through order $2s$.
The count in Section~\ref{sec:columns} gives probability
$O_u(p^{-s\binom u2})$. With a prescribed first radical use
the ordinary count at precision $s-1$ on that radical, with
the same bound for fixed $u$. Take $u=2$ or, on odd parity,
$u=3$. Parity is the initial total dimension modulo two by
\eqref{eq:strings}, hence gives the sign by \cite{Dec}.
This proves the full comparison. For the conductor laws apply
Appendix~\ref{sec:moments} on each cutoff. The bounded change of
measure is table-measurable off the discarded boundary boxes,
since local class counts depend only on the individual residues.
\end{proof}

\paragraph{A single transition.}
If $K_{1-a}=0$, start at $d_0=t=|\tau|$. In the model
$d_j=h_{a,2j}=h_{a,2j+1}=r+n_j(A_a)$ for $j\ge1$ by
\eqref{eq:profile}. Each step takes the nullity of a uniform
alternating form. Write $q=1/p$, $(x;z)_n=\prod_{i=0}^{n-1}(1-xz^i)$.
Choosing the radical and counting symplectic bases gives the transition
\[
 P_{lj}=q^{\binom j2}
    \frac{(q;q)_l}{(q;q)_j(q^2;q^2)_{(l-j)/2}}
 \qquad(0\le j\le l,\ j\equiv l\bmod2).
\]
Here we average over the first form. For signed squares this requires
forgetting some of the table, as explained below.
On either parity the first transition from $t$ tends in total
variation to $q^{\binom j2}(q;q^2)_\infty/(q;q)_j$ exponentially
fast, by the product for $j\le t/2$ and the radical bound otherwise.
All later transitions are unchanged. Thus in
Corollary~\ref{C:gaussian} the limiting law of the smaller group
$A_a$ given the rank bit is independent of the limiting normal
variable, since $t\to\infty$ in probability.

\paragraph{Forgetting the Legendre edges for signed squares.}
In the signed-square support law the same transition applies
from $t=\tau$ even at the first step, jointly with the intervals
and individual records, if only the dimensions are retained.
More precisely the error in total variation through $d_{s+1}$
is $O(\exp(-cR^2))$.

Indeed $\tau$ is fixed by these records and is $\gg L$ off a
negligible set by Appendix~\ref{sec:qsquare}. Write $b'$ for
the nullity of a uniform alternating form in dimension $t$.
For $I_u(Z)=\prod_{i<u}(Z-2^i)$, with $i$ starting at zero,
counting independent columns gives
\[
  \E I_u(2^{b'})=2^{u(u+1)/2}\prod_{i<u}(1-2^{i-t}).
\]
The conditional moments of $b$ in Appendix~\ref{sec:qsquare}
therefore agree with these to $2^{-\Omega(L)}$ through degree
$O(R)$. This holds also for ordinary powers by
$ZI_u=I_{u+1}+2^uI_u$ and $R^2=o(L)$.
Both nullities have parity $t$ by the pairings and
\eqref{eq:profile}, including before discarding $K_1\ne0$.

For $m\le R$ of this parity use the one-variable sieve above
with $J=I_m(2^b)/I_m(2^m)$ and $z=2^{b-m}$.
Thus $JP(z)$ bounds $\one_{\{b=m\}}$ above, and multiplying
it by $1-(z-1)/(2^{2D+2}-1)$ gives a lower bound.
The coefficients cost at most $2^{O(R^2)}$.
In the model weighting by $J$ amounts to conditioning a fixed
$m$-plane into the radical, up to a constant. The excess nullity
is the nullity on the even-dimensional quotient. Hence the same
sieve estimate gives relative error $O(2^{-D^2})$ at each such
$m$, since its model mass is $\gg 2^{-\binom m2}$.
The tail bound \eqref{eq:Vbound} and the ordinary reduction in
Theorem~\ref{T:joint} prove the assertion.

For an all-signed-square support law, the same calculation as
for the cubic torsion case of Corollary~\ref{C:gaussian} gives
$(\tau-zL/2)/\sqrt{zL/2}\Rightarrow Z$, independently of
the limiting rank bit. Here the summand is $\one_{q\equiv3\bmod4}$
and negating one large prime residue modulo $16$ reverses
the sign by \eqref{qsign}.

\begin{corollary}[Sharp tails for large elementary divisors]\label{C:deepmass}
Use any of the laws of Corollary~\ref{C:gaussian}. Take admissible $m\ge2$,
$1\le h\le s(m)$ with $hm\to\infty$. Put $e=m\bmod2$. In \eqref{eq:strong} one may also use $s_*(m)$ for $s(m)$.
The result extends to any quartic support law in which the number
$j$ of exponents two satisfies $(m+Q^4)^2=o(j)$ in probability.
This includes every positive proportion of twos and signed squares.
For signed squares and for rational three-torsion up to isogeny,
one may replace $s(m)$ by $s(m)+1$ throughout.
Write $D_h=\max_a n_{h+1}(A_a)$. Put $G_m=1$ except for
cubics with both characters nontrivial, where
$G_m=\PP\{\sqrt{zL/2}\,|Z|\ge m\}$ with $Z$ standard normal.
Then
\[
 \PP\{w=(-1)^m,\ r+D_h\ge m\}
 \sim \frac{G_m}{2}\, p^{-h\binom m2}
            \prod_{i=1}^{m}\frac{1-p^{1-2i}}{1-p^{-i}} .
\]
The same equivalent holds for
$\{w=(-1)^m,\ D_h\ge m-e\}$ and for
$\{r=e,\ D_h=m-e,\ \text{full BSD holds}\}$.
Thus even at the last allowed depth the low rank and full formula
hold with conditional probability tending to one.
Moreover order $A^+,A^-$ by decreasing size, breaking ties
arbitrarily. Conditional on any of these events the law of
$(p^h A^+,p^h A^-)$ is at total variation distance $o(1)$ from
\[
   \big((\coker pM)_{\rm tors},(\coker M)_{\rm tors}\big),
   \qquad M\ \text{Haar alternating of size }m\text{ over }\Z_p.
\]
\end{corollary}

\begin{proof}
Use Theorem~\ref{T:joint} with $k=m$. Its truncated error is
$o(q^{h\binom m2})$. On the stated parity replace $r+D_h$
by its upper bound $u_{2h+1}$, equal to it when one $K_a$
vanishes by \eqref{eq:shift}. The cost on the other tables is
$o(q^{h\binom m2})$. Indeed Lemma~\ref{lem:columns} in the model
needs at most $1+\min(m,b_0,b_1)$ splits. On these tables this
factor has vanishing integral. Indeed the smaller dimension has tail
$O(p^{-j})$ outside negligible mass by the signed first moments
and \eqref{eq:cubicmoment} with fixed parameter $k=2$.
Thus the factor is uniformly integrable since $m=O(\sqrt L)$,
and these tables have vanishing probability by
Corollary~\ref{C:gaussian}.
On signed squares use the preceding first-step comparison, with
$K_1=0$ up to negligible error.

For the extra quartic laws, $t-m\to\infty$ in probability
and the signs are asymptotically fair. Indeed use the boxes
with $k=2$. Off signed squares, the sum for $\tau$ has
$(1/2+o_{\PP}(1))j$ independent fair steps up to $O(Q^4)$
and negligible table error. If $P$ is empty use independence
of $-1,D_S$; otherwise use the anchor edges.
The maximal atom is $O(j^{-1/2})$ by the binomial bound.
The signed first moments then give vanishing on the smaller
side as before. On signed squares $t\gg L$ off negligible mass.
In either case reversing the residue modulo $16$ of one large
slot of exponent two preserves the local parameter at two
and reverses the sign by \eqref{qsign}.

On the remaining tables $u_{2h+1}=d_h$.
The bounded function
\[
 F_m(m+2n)=\frac{(q;q)_{m+2n}}
 {(q;q)_m(q^2;q^2)_n(q^{2m+1};q^2)_n},
 \qquad F_m(j)=0\quad(j<m)
\]
satisfies $P F_m=q^{\binom m2}F_m$ on this parity class.
Indeed substitution reduces to
\[
 \sum_{i=0}^n \genfrac{[}{]}{0pt}{}{n}{i}_{z}\, x^i z^{i(i-1)}
                 (xz^i;z)_{n-i}=1
 \qquad (x=q^{2m+1},\ z=q^2),
\]
where the bracket is the Gaussian binomial polynomial.
Expanding the product, every coefficient of degree $j>0$
contains the factor $(1;z)_j=0$ by the finite $z$-binomial theorem.

Since $F_m(m)=1$ and $\PP(d_h\ge m+2)\ll q^{h\binom{m+2}2}$
by the ordinary column count, the probability on this table is
$q^{h\binom m2}F_m(t)+O(q^{h\binom{m+2}2})$. The constants are uniform in $m$.
For $t-m\to\infty$, $F_m(t)$ approaches the product
in the statement uniformly by convergence of the products.
Every fixed window $|t-m|\le C$ has vanishing mass.
The probability of $t\ge m$ on the required parity is
$G_m/2+o(1)$ by Corollary~\ref{C:gaussian} and the preceding
binomial estimate. Here
$m=o(\sqrt L)$ outside the longer cubic comparison, and
$G_m$ is bounded away from zero throughout.

To continue even at the last depth put
$l=\lfloor(\log_2 Q)/10\rfloor$. In \eqref{uniform} compare
$l$ additional steps by precisely the same proof. Indeed
$2^{\nu l}\le\sqrt Q$, so the character saving in
Section~\ref{sec:cancellation} still has exponent
$\gg B_{\rm eff} RQ^{3/2}$, sufficient for the flag test.
The number of coordinates in Section~\ref{sec:silent} remains
$o(\log Y)$.

In \eqref{eq:strong} the extra steps already follow from
Theorem~\ref{T:joint}, since $s_*(m)+l\le s^\dagger$ and
$3^{-4cL}=o(3^{-h\binom m2})$ by $m^2s_*(m)\le cL$.

Conditional on $d_h\ge m$ we thus have $d_h=m$ with probability
$1-o(1)$ and the next $l$ transitions agree with the model up
to $o(1)$ in total variation. The chance that $d_{h+l}>e$ in
the model is $O(p^{-l})$ by the ordinary bound starting at $m$.
Otherwise $r=e$, hence full BSD holds by \cite{Low}, and
$D_h=m-e$. This proves both remaining equivalents by containment.
Finally the elementary divisor counts of the two displayed
groups at levels $j\ge1$ are respectively $d_{h+j-1}-e$ and
$d_{h+j}-e$ by \eqref{eq:shift}. Once the chain reaches $e$
these counts are determined. Continuing the chain from $m$
by the ordinary Haar model gives exactly the two stated
cokernels, proving the conditional law.
\end{proof}

\begin{corollary}\label{C:cubemass}
In every sampling rule of Theorem~\ref{T:cubes} write $\mu_{ab}$
for the limiting mass at $(a,b)$ and
$B_n=3\Sha(F_n/\Q)[3^\infty]$. Then
\[
 \PP\{R(n)=a,\ R(n^2)=b,\ B_n=0\}
    =\mu_{ab}\prod_{i>a}(1-3^{1-2i})
      +O(L^{-\rho_*+o(1)}).
\]
For $B_{n^2}$ replace $a$ by $b$ in the product.
In fact the limiting conditional law of $B_n$ depends only
on $a$ and has the same total variation error. For integers this
law holds for either tested coordinate conditional on any admissible
word of \emph{sign bits} of length $k=o(L/\log L)$ as in
Theorem~\ref{T:words}, uniformly with the same error.
\end{corollary}
\begin{proof}
In the torsion orientation $C_0=C_{16,n}$ and $C_1=F_n$,
so $B_n=A_0$ up to isomorphism by \eqref{eq:shift} off a
negligible set. The two sign bits are table data by
\eqref{eq:localword} and agree with the representation bits
up to the stated error. In \eqref{eq:model} the initial size
$t=b_0$ has parity $a$ on this sign event and is $\gg L$.

By the transition above $B_n=0$ exactly when $d_1=a$
in the model. Apply Theorem~\ref{T:joint},
inverting all cubic exponents on the same support for the
other assertion. The original local conditions and weights
are still table-measurable. The squarefree and cube-free
restrictions concern only the repeated-prime part in
Section~\ref{sec:support} off a negligible set. For the two
conductor masses the squarefree counts with weights $1,2$
have relative error $O(1/\log X)$ by Selberg--Delange.

For a sign word, use the refined tables of \eqref{eq:cylinder}
at the chosen shift. They fix the tested sign, have $t\gg L$
and give the same comparison uniformly. Sum the upper bound
for any event and its complement over the enlarged residue
classes there. Relative to $\delta(w)$ the excess mass, including
the common exceptional set, is
$O(k/L^{3/2}+e^{-cL}/\delta(w))=O(L^{-1/2})$.
\end{proof}

\section{Weighted quadratic twists}\label{sec:weighted}
Both types of variation apply to quadratic twists. The rank
bounds and full BSD are invariant under rational isogeny.

\begin{theorem}\label{T:weighted}
Let $E/\Q$ admit no rational cyclic isogeny of degree four.
Draw $d$ by the squarefree support law of Theorem~\ref{unif}
with fixed $z>0$. For fixed $k\ge2$,
\[
     \PP\{\rank E^{(d)}(\Q)\ge k\}\le L^{-\binom k2/4+o(1)}.
\]
Thus minimal rank and full BSD hold with density one, also
under fixed positive-density local conditions.

If $E[2]$ is irreducible, then for all $k\ge2$ and $s\ge1$
with $s\log L\le cL$ and $k^2s\le cL$ the bound improves to
$O(2^{-(s+1)\binom k2})$. Here $c>0$ is sufficiently small.
In this case sample the actual root number with rank bit $e$.
Use the alternating transition of Appendix~\ref{sec:law} at
$p=2$, starting with its limiting first nullity on parity $e$.
For successive nullities $d_1,d_2,\dots$ take rank $e$ and
the finite abelian two-group with $n_j=d_j-e$.
The joint law of the root number, rank and
$\Sha(E^{(d)}/\Q)[2^\infty]$ differs from this model in
total variation by $\exp(-\Omega(L/\log L))$.
\end{theorem}

\begin{proof}
A rational point of order two gives a model
$y^2=x(x^2+Ax+B)$. Put $\delta=A^2-4B$. On the quotient
the other roots are $A\pm2\sqrt B$. Thus a rational cyclic
four-isogeny through this point exists exactly when $B$
is square. The hypothesis includes $j=0$. Indeed $x^3+c$
has discriminant $-27c^2$ and in the reducible case the curve
is a quadratic twist of $y^2=x^3-1$, with $A=B=3$ after
translation.

\paragraph{One rational point of order two.}
Here $B,\delta$ are both nonsquares. Suppose first that their
classes are independent.
In Section~\ref{sec:Qshortres} take $P$ empty and in
Appendix~\ref{sec:qeven} use $(\gamma_0,\gamma_1)=(\delta,B)$.
The quotient has coefficients $-2A,\delta$. The torsion classes
are $B,\delta$. At a large prime their two signs give the four
types. A nonsquare unit gives the unramified class. A square
$\delta$ or $B$ gives the ramified class $d(-A+\sqrt\delta)/2$
on the first side or $d(A+2\sqrt B)$ on the second, by the
other roots. Enlarge $S_0$ at the fixed factors. Thus two
positive signs give the moving pool, two negative signs the
unramified type. At $F_a$ only $\gamma_a$ is square.
On the moving pool record the fixed unit bits, using either
root. The two diagonal bits may differ by a fixed shift, but
their varying part is the same sum of slot bits, randomized by
one edge to the unramified type.

Include in $S_0$ a good odd prime $\ell$ with both signs negative.
Both images are unramified even if $\ell\mid d$. Normalize at
its Frobenius $g$, which detects both torsion classes. By the
same character test, the classes supported on $S$ and square
on $F_a$ form precisely the opposite torsion line
$\langle\gamma_a\rangle$ off negligible mass. Thus the count
and inverse estimates are unchanged. For equal labels the
two full sets alone give the exponential saving for distance.

Use $\Lambda_{2i}=2^i T_2 E^{(d)}$ and
$\Lambda_{2i+1}=2^i\hat\phi T_2 E'^{(d)}$. The first action
differences are $\gamma_a$ by the two division fields. Thus
$\rho(g)-1$ carries each lattice onto the next. Replace one
old Frattini generator from $S$ by $g$, possible since
$\gamma_0(g)\ne0$ additively. Retain all local variables at
$S$, set the global value at $g$ to zero and omit the inertia
row at $\ell$. Its defect pairs with the opposite torsion
class and annihilates the normalized classes. This is the
normalization of Appendix~\ref{sec:qeven}. At moving primes
inertia acts by $-1$ and the switching characters vanish at $g$.
The pair symbols now use $\langle\delta,B\rangle$ in place of
$\langle D,-1\rangle$, giving the fourth-row bound.

Now suppose $B,\delta$ have the same class $\gamma$. It is positive, since
$B<0$ would force $\delta>0$. Thus the characters of $\gamma$
and $-1$ are independent. Use the same Frobenius anchor as
for independent $B,\delta$. Both grades have the same moving
pool of primes split in $\Q(\sqrt\gamma)$, with unramified
lines on its complement. In particular $\tau=O(1)$ since all
support primes outside $S_0$ contribute zero.

The normalized classes on $S$ are still detected on the moving
pool outside $I$ by the character test. The same symmetric
matrix works in both grades, with diagonals differing by
$[-1/q]$ by orthogonality of the two ramified lines under
the Hilbert symbol. Thus the equal-label test of
Section~\ref{sec:Qshortres} fixes the label at every moving
prime $3\bmod 4$, a positive proportion. This supplies the
same exponential saving. All other residual estimates apply
unchanged, giving $b\ll R^2$ and the combined distance bound.

In Appendix~\ref{sec:qeven} the two pair bits now coincide.
Sample the sole pair bit $[\gamma,h_i,h_j]_2$ and the triple
bits by the same proof. The prescribed rectangle acts in
both grades, just as in the odd-pool proof. The combined
label map at the ends still isolates the chosen ordered
pair, independently of grade, and the disjoint inverse
minors are available in each grade. Thus the same one-group
estimate gives \eqref{uniform} with table parameters
$(p,B,\lambda)=(2,R^2,2)$.

\paragraph{Full rational two-torsion.}
The last row of Theorem~\ref{unif} applies here. Use Appendix~\ref{sec:qsquare} with
$y^2=x(x-ds)(x-dt)$ for fixed rational $s,t$ and coordinates
$(x,x-ds)$. Enlarge $S_0$ at the fixed factors.
The torsion classes become $(st,-ds),(ds,s(s-t))$.
Thus in \eqref{eq:Vdefects} the local matrix, up to the scalar
$[s/p]$, is
\[
   A_p=\begin{pmatrix}0&[st/p]\\ [s(s-t)/p]&[-1/p]\end{pmatrix}.
\]
Its trace is unchanged. Every occurring type has positive fixed
density among the slots. The algebra generated by these matrices
is $\operatorname{End}(V)$. Indeed none of the three lines is
invariant, since none of $st,s(s-t),t(t-s)$ is a rational square.
These are exactly the square tests for a rational cyclic
four-isogeny, by applying the two-isogeny at each root and testing
the other two points of order two on the quotient. The type of
complex conjugation gives a rank-one projector. Its trace is one
and at most one of the two off-diagonal bits is one, since only
the middle root has negative product of differences. Its two
complementary projectors and irreducibility give all matrix units.

The residual count is therefore unchanged up to constants.
Indeed if $W$ has codimension $r$ there, $r\ll\sum_C r_C$ over
the occurring types, by writing the matrix units as linear
combinations of bounded products and using $r_{AB}\le r_A+r_B$.
The normals are now contained rowwise in
$W^\perp+\sum_C C^tW^\perp$, still of dimension $O(r)$.
The same scalar commutant proves the cross-test rank bound.
The resulting upper bound on the injection moments suffices
for \eqref{eq:Vbound} and the endpoint and inverse estimates.
No equality of moments is needed. The higher comparison uses only the scalar quadratic
variation and the two independent inertia labels. It applies
unchanged, proving the claim.

\paragraph{The $S_3$ representation.}
Put $V=E[2]$, $F=\Q(V)$ and $\Gamma=S_3$.
At a large slot $q$ fix a prime above it, Frobenius
$\sigma_q\in\Gamma$ and $W_q=V^{\sigma_q}$.
Take $S_0$ containing the bad primes, two and infinity,
killing the $S_0$-class group of $F$. As in
Section~\ref{par:conedata}, choose sections
$r_q:W_q\to H^1(\Q,V)$ of inertia unramified off $S_0,q$.
Indeed $H^{>0}(\Gamma,V)=0$ by the normal subgroup of order
three. Also $V$ is projective since it is free on a Sylow
two-subgroup. Thus applying $\operatorname{Hom}_\Gamma(V,-)$
to the valuation surjection over $F$ gives the sections,
using self-duality of $V$. At $q$ the local Kummer image
maps isomorphically to $W_q$ by inertia. The points of
order two already give these labels since inertia acts by
$-1$ on the Tate module. The quotient is therefore the
unramified space $V_{\sigma_q}=W_q^*$.

Record the sections at $S$, their local data at their own
slot, the evaluations of $H^1_S(\Q,V)$, the Frobenius type
and the local squareclasses of the primes at $S$.
Record Legendre bits and, in one orientation, the matrices
$r_q(\cdot)(\operatorname{Frob}_l): W_q\longrightarrow W_l^*$.
The diagonal tests are then fixed, since the local twist at
$q$ uses just the unit part of $d$ modulo squares. Reciprocity
gives the reversed matrices up to known translations by the
Weil pairing. Lemma~\ref{lem:edges} again gives uniform entries.
Indeed project to coinvariants over $F^{\langle\sigma_l\rangle}$.
Conjugates of inertia at $q$ span the matrix entries because
$\F_2[\Gamma]$ maps onto $\operatorname{End}V$, and summing over
the subgroup of order three separates the Legendre bit.

Use the longer boxes and sampling of Section~\ref{sec:silent}
with $R=C_0 k\sqrt s$, taking $n=\lfloor zL/32\rfloor$.
In particular $\log\log Y=\epsilon L$ and the larger alphabet
has log size $\asymp\epsilon L/(s+1)$. Take $\epsilon$ small,
$C_0$ large and then $c$ small so that $A\ge n^{100}$.
The old classes have dimension $O(|S|)$ by Kummer theory.
Each nonzero one is detected on $\gg L$ split slots by
Chebotarev as in Section~\ref{par:conedata}. Indeed its
restriction over $F$ is nonzero, and $|S|/L$ can be taken
sufficiently small.

\paragraph{The first alternating matrix.}
Put $W=\bigoplus W_q$. At $S$ localization embeds the old
space as its own annihilator by the class group choice and
global duality. Its dimension is the sum of the local quotient
dimensions. Adding the sections makes the quotient tests
surjective, since an annihilator gives an old class vanishing
on all large slots by reciprocity.

Hence the admissible labels form $X\le W$ of codimension $f$,
the old kernel dimension. The remaining defects lie in $W^*$.
Detection and reciprocity identify the old kernel with
$X^\perp$. Thus the two-Selmer group is the kernel of a form
$X\to X^*$. It is symmetric by reciprocity since both Kummer
images and unramified classes are isotropic.

In the edge model this form is a fixed translate of the
restriction of a uniform alternating form on $W$. The matrices
supply every cross block. For each split $q$ use a Legendre edge
to one slot with $W_l=0$. A nonsquare change of twisting unit
changes Frobenius on a half of a two-torsion point $x$ by
a sign, shifting the Kummer value by $x$. This adds the Weil
form on the two-dimensional diagonal block. In dimension one
$W_q\to V_{\sigma_q}$ is zero by unipotence.

The fixed part is alternating as well. Every assignment occurs
by Lemma~\ref{lem:edges}, and restriction is onto. Nullity
has fixed parity by \cite{Dec}, Cassels--Tate duality and
$E[2](\Q)=0$. Indeed the sign is fixed by the twists at $S$
and the residues modulo four elsewhere by the good-prime twist
formula. With a nonzero diagonal functional take a basis in
which it is $(1,0,\dots)$. Varying just the first off-diagonal
entry would give both ranks one and two, since
$\dim X\gg L$ by $f=O(|S|)$.

Thus $b$, the Selmer dimension, exceeds $R$ with probability
$O(2^{-\binom{\lceil R\rceil}2})$ by the radical count.
The label maps on two disjoint lists of $n$ split slots chosen
from the individual data are injective on this Selmer space
except with probability $O(2^{1+f-2n})$ each. Indeed each
nonzero vector lies in the radical with probability
$2^{1-\dim X}$. The edge error is negligible. Choose the
constants so all losses are $O(2^{-2k^2s})$.

\paragraph{A comparison using relations.}
Vary $n$ slots with $\sigma_q$ of order three and
impose the original table as in Section~\ref{sec:silent}.
Their $W_q$ and local cohomology vanish. Freeze all but
the split slots. Include all split candidates satisfying the
edges to the frozen primes in $\Sigma$.
Use the extension of $\Gamma$ by the maximal pro-two group
over $F$ unramified off $\Sigma$. All point cocycles factor
through it. Present it by a free profinite group on finitely
many generators, possible by Kummer theory. Include separate
free generators for the chosen inertias, even when redundant.
Fix the presentation and all choices below before choosing
any tuple of split candidates. Normalize the
cocycle to vanish on one generator lifting a three-cycle,
whose action minus one is invertible.

Use the old coordinates and the inertia labels for all
candidates as linear coordinates on normalized residual
cocycles. Lift these coordinate functionals on generator
values integrally, using only the matching inertia generator
for each label. Complete
to a square system by evaluations on relations, choosing
independent rows modulo two. This works since the residual
cocycles are precisely the common kernel of those evaluations.
Solve for the free generator values, setting the labels of
unused candidates to zero. Compare on local words at $S$
and the selected slots, using integral functionals annihilating
the local Kummer cocycles and reducing to the residual quotient
tests. These lifts exist by saturation as in
Section~\ref{sec:Qshortmatrix}. Indeed evaluation on a generating
set embeds local cocycles as a saturated submodule, and local
Kummer cocycles reduce onto the residual ones. The local
actions here are fixed throughout the switches.

The resulting matrix is square with residual kernel the
two-Selmer group and cokernel its dual by the same annihilator
argument as in Section~\ref{sec:Qshortmatrix}. Localization is
injective by the class group choice and $H^1(\Gamma,V)=0$.

\paragraph{Ordinary descent.}
The local-global kernel in $H^2(\Q,V)$ vanishes by
Poitou--Tate duality. Indeed a locally trivial class in
$H^1$ vanishes over $F$ by Chebotarev, hence vanishes.
The comparison is exact at every ordinary digit. To see this,
assume it recovers the $2^j$-Selmer group. A solution at that
depth lifts globally by the obstruction just considered,
since its local Kummer representatives lift. Remove any inertia
outside $S$ and the actual support by the sections. Normalize
again and adjust by a residual cocycle to match any prescribed
lift of the coordinates, retaining zero unused labels. Uniqueness
in the square relation system identifies this global lift with
the free solution. Its local discrepancies from Kummer lifts
are residual cocycles, tested exactly by the next digit of the
rows. The moving places have zero residual $H^1$, and at unused
places one has unramifiedness. This proves the induction.

Let $M$ be the eliminated map divided by two. Write $H_j$
for the first images of solutions of $Mx=0\bmod 2^{j-1}$.
Thus $\dim H_j=r+n_j(\Sha[2^\infty])$ with $H_1$ the
two-Selmer group. Exactly as in Appendix~\ref{sec:exact},
pairing the above discrepancies with a second class gives
the alternating form
\[
           B_j(\bar x,\bar y)=2^{1-j}y^tMx\bmod 2
\]
on $H_j$ with radical $H_{j+1}$, using lifts solving through
the preceding digits. Here the isogeny at each stage is $[2]$.

\paragraph{The leading coefficients.}
Each switch gains one ordinary digit since the action changes
by a quadratic character. This persists in the inverse of the
relation system by the product rule. Over
$\mathcal R=\F_2[X_{ij}]/(X_{ij}X_{ij'},X_I:|I|>s)$
the leading cocycle has action
$\bar\rho(g)\prod_{i,j}(1+z_{ij}(g)X_{ij})$,
where $z_{ij}$ is the quadratic character of $q_i^j/q_i^0$. Its positive
coefficients have zero prescribed coordinates. This follows
by taking leading differences in the equations just solved.

It is global. Lift successively by degree as in
Section~\ref{sec:silent}. Local obstructions vanish since the
$z_{ij}$ vanish at the fixed places and active slots, and at the
moving slots $H^2=0$. Use the same local-global injection.
Remove extra inertia by the sections, normalize and subtract
a residual cocycle to obtain the prescribed coordinates.
Uniqueness in the relation system proves the assertion. Hence a
lift from $q$ is unramified outside $S,q$ and the moving slots.

The enlarged edge argument of Section~\ref{sec:silent} now
applies over $F(\sqrt{q_i^j/q_i^0}:i\in U,\ j>0)$. For split $q,l$
use matrices with coefficients in $\mathcal R$. Pair with
the Weil form and take the $X_I$ coefficient to recover
reversed edges. The scalar twisting factors square to one
and the moving places have zero $H^1$ by induction.
Conjugates of inertia give all constant matrices as above
(lift $\Gamma$ in the kernels of all $z_{ij}$ by adjusting
with the respective moving inertias),
and successive inertia differences multiply by $X_{ij}$.
Thus the new entries are jointly uniform to the same accuracy,
with $O(L^5(CLA)^s)=o(\log Y)$ coordinates.

\paragraph{Successive forms.}
Apply \eqref{eq:adaptedphase} at each $h\le s$ to $M\bmod 2^h$.
With the lower records and the other top entries fixed,
each degree-$h$ coefficient is $2^{h-1}$ times a translate
of a uniform alternating matrix on $H_1$, independently up to
the table error. Indeed the cross matrices from the two lists
contribute a map plus its transpose. Both label projections
are injective. Restriction to $H_h$ is onto, and the basis
lifts for $B_h$ use only $M\bmod 2^{h-1}$.

The successive comparison of Section~\ref{sec:silent} now
applies verbatim, with $\log|U|=O(sb^2)\le n^4$ in
Lemma~\ref{lem:alphabet}. Replacing each $B_h$ by a fresh
alternating form jointly with its history has total cost
\[
 s\,2^{\binom b2}\exp(-\Omega(L^2/s))=O(2^{-2k^2s}),
\]
since $b^2\ll k^2s=O(L)$ and $s\log L\le cL$. This absorbs
all discarded mass. Including the form on $X$ gives $s+1$
ordinary transitions. Apply Lemma~\ref{lem:columns} in the
Haar model. For $k=2$ and maximal $s$ the final nullity is
at most one outside probability $O(2^{-s})$, fixing the
rank and all later digits. Since $\dim X\gg L$ has parity
$e$, the first transition differs from its limit by
$\exp(-\Omega(L))$ by Appendix~\ref{sec:law}.
\paragraph{An irreducible cyclic representation.}
Identify $V$ with $\F_4$, with $\Gamma=\F_4^\times$ acting
by scalars and Weil pairing $\operatorname{Tr}(\bar x y)$.
Write $*$ for conjugate transpose and measure the rank of $D$ below over $\F_4$.
Choose the sections and residual coordinate functionals
$\F_4$-linearly, also on generator values. This is possible
by averaging over $\Gamma$ and extending a basis. All large slots are split or moving.
For $m$ split slots write $W=\F_4^m$. Use the same $X\le W$
of codimension $f=O(|S|)$ over $\F_2$, with orthogonality
for the trace pairing.

The edge matrices now range over scalars in $\F_4$ by the
same inertia argument, independently of the Legendre bits.
Their adjoints are conjugate scalars. Thus in the edge model
the kernel $K\le X$ consists of the solutions
\[
       Mx=Y(x)\bmod X^\perp,\qquad
       Y(x)=Hx+D\bar x+P(x),
\]
where $M$ is uniform Hermitian, $H$ is fixed $\F_4$-linear,
$D$ diagonal and $P$ of binary rank $O(|S|)$ from the old
classes. Indeed one needs just a linear choice of the old
part satisfying the conditions at $S$. The random diagonal
is supplied as before. Only the local matching maps can
contribute to $D$. On the untwisted curve at a split $q$
these maps are $(\rho(\operatorname{Frob}_q)-1)/2\bmod2$
up to scalar addition, by halving the
two-torsion point. The sign from twisting adds only a scalar.

We have $\rank D\gg L$ except on exponentially small mass.
Include the Frobenius class on $E[4]$ in the individual records.
The class of complex conjugation occurs at $\gg L$ slots by
Chebotarev and concentration. It gives split slots since the
cubic field is totally real. As conjugation acts trivially
modulo two, its two projectors on the Tate module are integral
of rank one. Hence the matching map before scalar addition has
binary rank one there and cannot be a scalar.

On either prescribed split list the labels of a binary basis
of $K$ are independent over $\F_4$, outside mass $2^{-\Omega(L)}$.
Indeed for $j$ independent columns over $\F_4$ a prescribed
image by $M$ costs $2^{-2mj+j^2}$ if compatible, by completing
a basis. A nonzero kernel vector vanishing on the list, or two
$\F_4$-independent ones satisfying $x=\zeta y$ there for fixed
$\zeta\in\F_4\setminus\F_2$, therefore cost
$2^{-2n+O(f+1)}$ including choices and errors in $X^\perp$.
For $x=\zeta y$ globally, subtracting the equations confines
$D\bar y$ to the sum of $X^\perp$, $\zeta X^\perp$ and the two
corresponding copies of $\im P$, of dimension $O(|S|)$. This saves
$2\rank D-O(|S|)$ bits in counting $y$, and one column
suffices. Every binary basis relation over $\F_4$ reduces
to these tests. Write $\mathcal G$ for this good event.

To recover the first nullity law, note that by
symmetry $\lambda(x)=\operatorname{Tr}(x^*Y(x))$ is a linear functional
on $X$, of rank $a\le1$. Let $J_u$ count ordered tuples of
$u$ elements of $K$ independent over $\F_4$. For $u\le c_1\sqrt L$
with $c_1$ small we claim
\[
  \E[J_u\one_{\mathcal G}]
       = 2^{u(u+1)/2-au}+2^{-\Omega(L)} .
\]
First ignore $\mathcal G$. Choose columns $x_i\in\ker\lambda$
and $v_i\in X^\perp$ independently, giving
$2^{(2m-a)u}$ choices. The columns $x_i$ are independent
outside fraction $2^{-\Omega(L)}$. Put $y_i=Y(x_i)+v_i$.
For independent columns compatibility is exactly that
$(x_i^* y_j)$ be Hermitian. The diagonals already lie in
$\F_2$ and $x_i^*y_j+y_i^*x_j$ lies in $\F_2$ by symmetry.
These $\binom u2$ remaining bits are jointly uniform up to
relative error $2^{-\Omega(L)}$. For a nonzero frequency
select one contributing pair and freeze the other columns
and all $v_i$. Applying $\operatorname{Tr}(\zeta\,\cdot)$ to the bit,
its bilinear part is
\[
 \operatorname{Tr}\!\left(x_i^*\big(\zeta(H+H^*)x_j+D\bar x_j\big)\right)
\]
up to rank $O(|S|)$. The map in parentheses has binary rank
at least $\rank D$, since its commutator with $\zeta$ is
$x\mapsto D\bar x$. Restriction to $\ker\lambda$ costs
at most $2(f+1)$ ranks. Orthogonality and Fourier inversion
give the estimate. Multiplying by the column probability
proves the formula before restriction. Finally $\E J_j\le
2^{j^2}$ by the raw column count and
$\E J_u^2\le 2^{O(u^2)}$ by extracting a basis of the two lists
together and counting the coefficients. Cauchy--Schwarz
therefore allows restriction to $\mathcal G$.

On $\mathcal G$ the $J_u$ are the injection counts
$I_u(2^b)$ of Appendix~\ref{sec:law}. If $a=1$ the first
two means tend to $1,2$. On odd parity $I_1\ge1$ would
force $b=1$ with high probability, contradicting the second
mean. On even parity $I_2-2I_1\ge0$ would force $b\le2$
with high probability, contradicting the fourth mean.
In both cases use the bounded second moments just proved.
Parity is fixed by the previous sign argument.
Thus $a=0$. The same one-variable sieve as for signed squares
gives the first nullity law from any starting size $\asymp L$
of the specified parity, with error $O(2^{-2k^2s})$, decreasing
$c$ so that the required moment orders are at most $c_1\sqrt L$.

Finally the formal leading cocycles are $\F_4$-linear in the
source by uniqueness. The new edge variables likewise range
over independent scalars by the same inertia differences.
The two lists give matrices of full column rank over $\F_4$
on $\mathcal G$. Their cross products with the scalar arrays
therefore give arbitrary matrices over $\F_4$, hence arbitrary
binary matrices after trace. Adding the transpose still gives
all alternating forms. The rest of the successive-form proof
is unchanged.
\end{proof}

\paragraph{Acknowledgements.}
The author used OpenAI's GPT-6.3 Astra for research and writing.

\end{document}